\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=26mm,headheight=16pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,microtype,xcolor,fancyhdr,graphicx,needspace}
\definecolor{inkblue}{HTML}{183B56}
\usepackage[colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue]{hyperref}
\hypersetup{pdftitle={Volume Bounds and Simplex Symmetry in the Four-Dimensional Blaschke-Lebesgue Problem},
pdfauthor={}}
\fancypagestyle{plain}{%
  \fancyhf{}%
  \fancyfoot[C]{\small\thepage}%
}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\theoremstyle{definition}

\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\dd}{\mathop{}\!\mathrm d}

\newcommand{\Vol}{\operatorname{Vol}_4}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\sph}{\mathbb S^3}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\diag}{\operatorname{diag}}

\newcommand{\HH}{H_4}
\newcommand{\lead}[1]{\par\smallskip\noindent\textit{#1}\enspace}
\title{Volume Bounds and Simplex Symmetry\\
in the Four-Dimensional Blaschke--Lebesgue Problem}
\date{}
\makeatletter
\renewcommand{\maketitle}{%
  \thispagestyle{plain}%
  \begingroup
    \centering\large\bfseries
    \MakeUppercase{\@title}\par
  \endgroup
  \vspace{1.1\baselineskip}}
\makeatother

\hypersetup{bookmarksdepth=2}
\begin{document}
\maketitle
\begingroup
\renewcommand{\thefootnote}{}
\begin{NoHyper}
\footnotetext{%
  \setlength{\parindent}{1.5em}%
  \setlength{\parskip}{1pt}%
  \textit{Date.} December 17, 2026. Preprint, version 1.\par
  \par
  \textit{Origin and curation.} Hangang Wang formulated the questions,
  developed key arguments and directed the research. OpenAI's ChatGPT
  and Codex assisted with mathematical arguments, lengthy calculations,
  literature review and computational checks. They also helped draft
  portions of the manuscript and polish the English.\par
  \textit{Verification.} The author has reviewed the manuscript as a whole
  and checked parts of the arguments and computations.
  Readers should check the arguments and computations they use.
  The 55-, 26- and 28-interval calculations were rerun.
  Appendix~\ref{app:arithmetic} describes the arithmetic assumptions
  and the verification files included in the source archive.%
}
\end{NoHyper}
\endgroup

\begin{abstract}
For every convex body of constant width one in four dimensions we obtain
\[
       \Vol(K)>0.669704\,\pi^2/32>0.2065535482 .
\]
A differential inequality for the support function controls the volume
up to circumradius \(0.63139\). Above that radius, five contacts of the
enclosing ball give a sufficiently large inscribed set.
For the rotational and full symmetry groups of the regular four-simplex
the minimum volumes satisfy
\[
             0.22081<m_{A_5}\le m_{S_5}<0.2218351131.
\]
The lower estimate uses a joint bound on three harmonic degrees and
a two-plane chamber cover. For the upper estimate we cut a parameter
ball by a continuous family of planes and bound a first variation.
We also prove a local comparison with the full-symmetry minimum
and reduce two comparisons with prescribed arcs to a single pair
of regions on the sphere. We compare the subgroup averages along
two chains. We obtain an explicit two-step descent. For each fixed left
endpoint, increasing the right endpoint of the cut interval strictly
decreases the volume. Without
symmetry, containment of a regular simplex of edge one implies
$\Vol(K)>0.21730$. At any full-symmetry minimum every affine step
to a width-one body other than a translate has strictly positive
initial variation. The numerical bounds are computer-assisted.
\end{abstract}

\section{Introduction and main results}\label{sec:main-results}

A convex body is a compact convex subset of Euclidean space with nonempty
interior. It has constant width $w$ if its orthogonal projection onto
each line has length $w$. The Blaschke--Lebesgue problem asks for the
minimum volume at a prescribed width and for a characterization of the
minimizers. The planar problem was solved by Blaschke and Lebesgue
\cite{blaschke,lebesgue}. For general convexity and constant-width
background see \cite{bonnesen-fenchel,martini,schneider}.
Higher-dimensional lower bounds include Schramm's estimate \cite{schramm}.

In three dimensions, Liu \cite[Theorem~1.1]{Liu2026} announces a proof
that the global volume minimizers at width one are precisely the two
Meissner tetrahedra, up to congruence.

Imposing tetrahedral symmetry changes the answer. The preprint
curated by Andriy Prymak adapts Liu's measure on diameters to show
that $U_3$ uniquely minimizes volume, up to congruence, among bodies
of constant width two invariant under the rotation group $A_4$ of a
regular tetrahedron \cite[Theorem~1]{Prymak2026}. The rotations suffice
without imposing full $S_4$ symmetry. Scaling to width one gives
$U_3/2$, whose volume exceeds that of either Meissner body. Thus the
unrestricted minimum is strictly below the $A_4$ minimum
\cite[Corollary~2]{Prymak2026}, independently of Liu's classification.

The Meissner--Schilling construction \cite{meissner,meissner-schilling}
rounds one edge from each opposite pair of a Reuleaux tetrahedron.
The three intact edges meet at a vertex or bound a face. Both bodies
retain a threefold rotation group $C_3$ but lack $A_4$ symmetry
\cite{kawohl-weber}.

In four dimensions, the body $U_4$ of Arman, Bondarenko, Prymak
and Radchenko \cite{abpr} admits a strict volume descent even under
full simplex symmetry \cite[Section~4]{wang-descent-v2}.
For the volume of its width-one normalization $U_4^{(1)}$
see \cite[eq.~(1.4)]{wang-comparison-v2}. Other constructions include
general-dimensional methods \cite{abnpr,lachand-oudet}, the peabody
family and its four-dimensional realization \cite{arelio-peabodies,arelio-4d},
and the body of Mercado-Flores, Raggi and Rold\'an-Pensado \cite{mercado-4d}.

At width one, a three-dimensional volume lower bound $m$ gives the
four-dimensional surface area bound $S\ge(3\pi/2)m$ by Cauchy's
projection formula. The area-to-volume estimate in
\cite[Section~5]{wang-descent-v2} gives, with $b=3m/4$,
\[
   \Vol(K)\ge \tfrac1{32}(b+\sqrt{b^2+24\pi b/5})^2.
\]
Jiang's $m=1651/4000$ \cite[Theorem~1.1]{jiang} gives
$\Vol(K)>0.19409618$ \cite[Corollary~5.5]{wang-descent-v2}.
The bound exceeds $0.19498250$ with Zhong's $m=259/625$
\cite{Zhong2026}, or $0.19792055$ assuming Liu's claimed
three-dimensional minimum \cite[Theorem~1.1]{Liu2026}.
See also \cite[Theorem~1.2]{wang-descent-v3}. The main theorems
below use none of these three-dimensional volume bounds.

We work at width one in $\R^4$. Write $V=\Vol(K)$,
$S=\mathcal H^3(\partial K)=S_3(K)$ and $\omega=\mathcal H^3(\sph)=2\pi^2$,
where $\mathcal H^3$ is three-dimensional Hausdorff measure and
$\sph$ is the unit sphere. The smallest enclosing ball has radius
$R=R_c(K)$. Its center, the circumcenter, is our origin in radial
coordinates. A \emph{circumcontact} is a point of $K$ on the enclosing
sphere. The diameter bound and Jung's theorem give
$1/2\le R\le\sqrt{2/5}$ (Lemma~\ref{lem:balanced}).

Identify $\R^4$ with $H_4=\{x\in\R^5:\sum_{i=1}^5 x_i=0\}$.
Coordinate permutations act orthogonally on $H_4$. For $G\le S_5$,
write $m_G$ for the minimum volume of a $G$-invariant body of constant
width one. The unrestricted minimum is $V_4^*=m_{\{e\}}$.
At width $w>0$ these minima scale by $w^4$.

For a $G$-invariant body $K$, each $g\in G$ is an isometry preserving
the unique smallest enclosing ball of $K$. Its center $c$ therefore
satisfies $gc=c$, so $g(K-c)=K-c$. A centered minimizing sequence
has a Hausdorff-convergent subsequence by Jung's bound and Blaschke
selection \cite[Theorems~2.5.2 and~2.8.4]{martini}. Each $g$ preserves
Hausdorff distance, so the limit is $G$-invariant. Continuity of width
and volume shows that the limit attains $m_G$.

Write $\E_u$ for averaging against $\dd\sigma(u)/\omega$ on $\sph$.
For the positively homogeneous support function
$h(u)=\max_{x\in K}x\cdot u$, we also write $V(h)=V(K)$.

\begin{theorem}[Unrestricted minimum]\label{thm:main}
We have
\[
     V_4^*>0.669704\,\pi^2/32>0.2065535482 .
\]
Moreover, a body of volume at most \(0.207\) must have
\(0.63048<R<0.63168\).
\end{theorem}

\begin{theorem}[Simplex symmetry]\label{thm:simplex-threshold}
For the orientation-preserving group \(A_5\) and the full group
\(S_5\) of the regular four-simplex,
\[
             0.22081<m_{A_5}\le m_{S_5}<0.2218351131 .
\]
\end{theorem}

\begin{theorem}[Simplex containment]\label{thm:fixed-simplex}
If a width-one body in $\R^4$ contains a regular four-simplex of
edge one, then $\Vol(K)>0.21730$. No invariance or prescribed arcs
are required.
\end{theorem}

\begin{theorem}[Strict first variation]\label{thm:strict-global}
If $X$ attains $m_{S_5}$ and $Y$ is any width-one body other
than a translate of $X$, then
\[
 \left.\frac{\dd}{\dd t}V((1-t)X+tY)\right|_{t=0^+}>0 .
\]
The same statement holds if the five standard unit-edge simplex
vertices are prescribed in both the minimization and the competition.
\end{theorem}

\Needspace{8\baselineskip}
\paragraph{The unrestricted and symmetric lower bounds.}
The two estimates for Theorem~\ref{thm:main} meet at \(R=0.63139\)
(Figure~\ref{fig:circumradius-proof}). Up to this radius we integrate
the determinant of the support Hessian, retaining the cubic term and
adding divergences of Newton tensors. A quadratic inequality with a
free linear function handles the first spherical harmonic without
moving the circumcenter. The remaining test is positivity of six
matrices on a square. Near the Jung radius, five contacts of a balanced
simplex give certified lengths of inscribed rays.
Section~\ref{app:improved-lower} proves both estimates.

For Theorem~\ref{thm:simplex-threshold}, the $A_5$- and $S_5$-invariant
subspaces of spherical harmonics coincide and have dimension one in
each of degrees $3,5,7$ (Appendix~\ref{app:simplex-small}).
A joint estimate on these three spaces and a radial inequality
suffice up to $R=0.58$. A second calculation reaches $0.584$ at a
lower target. For larger $R$ we use the fact that coordinate reversal
is even to bound contact directions via the diameter constraint.
An outer cover and its unit-ball dual give an inner volume estimate
(Section~\ref{subsec:main-simplex}). Appendix~\ref{app:simplex-threshold}
gives the finite comparisons, with the sharper constant coming from
the two-plane cover in Appendix~\ref{app:two-plane}.

\paragraph{An upper bound and two symmetry questions.}
Proposition~\ref{prop:plane-cut} gives a body of volume more than
\(7.96\cdot10^{-7}\) below that of \(U_4^{(1)}\). Its curvature matrix
has an eigenvalue \(0\) or \(1\) almost everywhere.
Theorem~\ref{th:fan} gives a further strict descent and
Theorem~\ref{th:endpoint} improves the bound again.
All three constructions preserve ten arcs through the vertices
of the inscribed regular simplex.

For the chain $A_4\le A_5\le S_5$ in four dimensions we take
$A_4=\{\sigma\in A_5:\sigma(5)=5\}$. This subgroup fixes the axis
through the fifth vertex and acts on its orthogonal complement as
the tetrahedral rotation group of the three-dimensional problem.
Prescribing the ten arcs $E$ gives three minima $m_G(E)$.
Theorem~\ref{thm:patch} reduces them to local choices and gives, in
particular, $m_{S_5}(E)-m_{A_4}(E)<4.582\cdot10^{-7}$.

For the full class of $A_5$-invariant width-one bodies, without
prescribed arcs, Theorem~\ref{thm:local} gives a local comparison
with $m_{S_5}$ when the alternating part is small and its normalized
shape is close to a fixed compact family. Section~\ref{sec:choice}
uses conflicts between points at distance greater than one to give a
comparison without a smallness assumption. Both $m_{A_4}<m_{A_5}$
and $m_{A_5}=m_{S_5}$ remain open. Section~\ref{sec:joint} compares
two subgroup chains through $A_5$.

\paragraph{Containment and first variation.}
Appendix~\ref{app:fixed-simplex} proves Theorem~\ref{thm:fixed-simplex}
by integrating on ten pairs of triangular prisms, with only the vertices
prescribed. In Theorem~\ref{thm:strict-global}, $X$ is $S_5$-invariant
but no symmetry is assumed of $Y$. A positive initial derivative
alone does not compare endpoint volumes. Section~\ref{sec:reach} relates
affine descent to nonincreasing paths. Appendix~\ref{app:local}
derives curvature saturation at a symmetric minimum, proves
Theorem~\ref{thm:strict-global} and gives an area-measure criterion
for $m_{A_5}=m_{S_5}$. Proposition~\ref{prop:recover} recovers each
minimizing body from its diameter measure and tests additional
symmetries on its support.

\paragraph{Two extensions of tetrahedral symmetry.}
The arrows in Figure~\ref{fig:subgroup-bounds} enlarge the group
and restrict the admissible class. One branch extends $A_4$ to $A_5$.
On the other branch the octahedral rotation group $O$ fixes the same
axis as $A_4$ and adds a quarter-turn on its orthogonal complement.
The quarter-turn reverses the cubic moment in Proposition~\ref{prop:tetra},
forcing it to vanish. Writing $m_O$ for the corresponding minimum,
we obtain from that proposition and Theorem~\ref{thm:simplex-threshold}
\[
      m_{S_5}<0.2218351131<0.221964<m_O .
\]
Thus $m_O-m_{A_4}>0.0001288869$. Whether $m_{A_4}<m_{A_5}$ remains
open. Appendix~\ref{app:background} discusses Meissner
polyhedra and polynomial coordinates for the symmetry problem.

\clearpage
\begin{figure}[!ht]
 \centering
 \includegraphics[width=\linewidth]{figures/circumradius_proof.pdf}
 \caption{Opposite support points and the two circumradius tests.
 The section in (a) contains the circumcenter and a diameter.
 In (b) the lower strip enlarges the interval from \(0.629\) to the
 Jung radius, whose endpoint is displayed to five decimal places.
 The two tests cover the whole radius range for the first bound in
 Theorem~\ref{thm:main}. At the higher target \(0.207\) they leave
 the indicated open interval.}
 \label{fig:circumradius-proof}
\end{figure}

\begingroup
\normalsize\setcounter{tocdepth}{1}\setlength{\parskip}{0pt}
\makeatletter
\renewcommand*{\l@section}{\vskip 1.5pt\@dottedtocline{1}{0pt}{2.2em}}
\makeatother
\tableofcontents
\endgroup
\clearpage

\section{Enclosing-ball geometry and the area-to-volume inequality}

\subsection{Width one and opposite support points}
\label{sec:geometry}

For \(u\in\sph\), the supporting planes perpendicular to \(u\) are \(x\cdot u=h(u)\) and
\(x\cdot u=-h(-u)\), so width one means \(h(u)+h(-u)=1\)
\cite[Section~2.4 and Theorem~11.5.1]{martini}.
Given distinct \(x,y\in K\), take \(u=(x-y)/\abs{x-y}\) to obtain
\(\abs{x-y}\le h(u)+h(-u)=1\). A pair of points supporting opposite
directions has separation at least one, since its difference has a
component of length one. Thus \(K\) has diameter one.

We call contacts \emph{balanced} if their convex hull contains the
circumcenter. The weights of a balanced set allow the diameter bound to
be used in individual directions as well as in Jung's inequality.

\begin{lemma}\label{lem:balanced}
Translate the circumcenter to \(0\) and write \(R=R_c(K)\). There are affinely independent contacts
\(a_1,\dots,a_k\in K\cap R\sph\) and weights \(\lambda_i>0\), with
\(k\le5\), such that \(\sum_i\lambda_i=1\) and
\(\sum_i\lambda_i a_i=0\). One has \(1/4\le R^2\le2/5\).
If \(R^2>3/8\), then \(k=5\) and \(\lambda_i\le1-2R^2\).
\end{lemma}
\begin{proof}
A minimum centre exists since the maximum distance to \(K\) is
continuous and tends to infinity with the centre's norm. If the
contact points did not enclose \(0\) in their convex hull, a strict
separating direction \(d\) would satisfy \(a\cdot d>0\) uniformly
on the contact set. On a neighbourhood of that set, moving the
centre to \(\varepsilon d\) decreases all squared distances
by \(-2\varepsilon x\cdot d+\varepsilon^2<0\). The rest of \(K\)
has, by compactness, a positive distance margin from the circumsphere
and remains strictly inside for small \(\varepsilon>0\). This
contradicts minimality. Carath\'eodory's theorem
\cite[Theorem~2.8.2]{martini} gives at most five contacts. A minimal choice
is affinely independent with positive weights.

Expanding the weighted squared distances and using the balance gives
\[
 2R^2=\sum_{i,j}\lambda_i\lambda_j\abs{a_i-a_j}^2
 \le 1-\sum_i\lambda_i^2\le 1-\frac1k.
\]
Diameter one gives \(R\ge\tfrac12\). The other inequalities give the
four-dimensional Jung bound \(R^2\le2/5\)
\cite[Theorems~2.8.4 and~3.4.2]{martini} and require \(k=5\) when \(R^2>3/8\).
For each fixed \(i\), the same expansion gives
\(\sum_j\lambda_j\abs{a_i-a_j}^2=2R^2\le1-\lambda_i\).
\end{proof}

Since \(h(u)\le R\), width one yields \(h(u)\ge1-R\). The
intersection of all support half-spaces therefore gives
\begin{equation}\label{eq:balls}
      (1-R)B^4\subset K\subset RB^4,
\end{equation}
where \(B^4\) is the closed unit ball. See also \cite[Theorem~3.4.1]{martini}.
Fix \(x\in\partial K\) and any
outer unit normal \(\nu\) at \(x\). If \(y\) supports the direction
\(-\nu\), then \((x-y)\cdot\nu=1\). Writing
\(x-y=\nu+z\) with \(z\perp\nu\), the diameter constraint yields
\(1+\abs{z}^2\le1\). Consequently
\begin{equation}\label{eq:opposite}
   y=x-\nu\in K,\qquad
   2x\cdot\nu=1+\abs{x}^2-\abs{y}^2\ge1-R^2+\abs{x}^2 .
\end{equation}
This is the opposite-point refinement from
\cite[Section~5.2]{wang-descent-v2} of the inball estimate
\cite[Section~2]{chakerian}.

For any set \(C\), write
\(\mathcal B(C)=\bigcap_{y\in C}\overline B(y,1)\) for its unit-ball
dual \cite[Section~7.3]{martini}. The operation reverses inclusion.
It is related to diametric
completeness, the property that adding any new point increases the
diameter \cite[Section~7.1]{martini}
(see also \cite{artstein-florentin,he-martini-wu}). Meissner's theorem
identifies Euclidean complete bodies with bodies of constant width
\cite[Theorem~7.2.1]{martini}.
For completions in general norms see
\cite{moreno-structure,moreno-complete}.
The
ball-intersection identity \cite[Theorem~7.3.2]{martini} gives
\begin{equation}\label{eq:body-dual}
            K=\bigcap_{y\in K}\overline B(y,1).
\end{equation}
Diameter one gives inclusion into the intersection. If \(z\notin K\),
separate it strictly in a direction \(u\) so that \(z\cdot u>h(u)\).
A supporting point \(y\) in direction \(-u\) then satisfies
\((z-y)\cdot u>h(u)+h(-u)=1\), which excludes \(z\) from the
intersection. In particular \(C\supseteq K\) implies
\(\mathcal B(C)\subseteq K\). This gives an inner set from any
outer bound for \(K\).

\begin{lemma}[Invariant completion]\label{lem:completion}
If a nonempty compact set \(F\) has diameter at most one, let
\(A=\mathcal B(F)\) and \(J=\mathcal B(A)\). Then \(F\subset J\subset A\),
\(h_A(u)+h_J(-u)=1\), and \((A+J)/2\) is a width-one completion
preserving every orthogonal symmetry of \(F\).
\end{lemma}
\begin{proof}
The inclusions follow from \(F\subset A\) and ball duality.
If \(x\) supports \(A\) at \(u\) and \(y\in A\), then the ball
of radius \(1-\sqrt{1-t(1-t)|x-y|^2}\) about \((1-t)x+ty\)
lies in \(A\) for \(0\le t\le1\), by the squared-distance identity.
Testing in direction \(u\) and taking \(t\downarrow0\) gives
\(u\cdot(x-y)\ge |x-y|^2/2\). Hence \(x-u\in J\).
This gives one inequality of the support identity. The other follows
from cross distances. The mean support has width one and majorizes
\(h_F\).
\end{proof}

\subsection{From surface area to volume}\label{sec:conversion}

We recall the radial form of the area-to-volume inequality from
\cite[Section~5.2]{wang-descent-v2}. Let $x=\rho(u)u$ be the boundary
point in the direction $u\in\sph$, with $\rho(u)$ measured from the
circumcenter. Write $\nu(x)$ for the outer unit normal, defined at
$\mathcal H^3$-almost every $x\in\partial K$. The area formula for
radial projection,
whose tangential Jacobian is $(x\cdot\nu)/\rho^4$, and polar integration give
\begin{equation}\label{eq:radial-density}
   S/\omega=\E_u\frac{\rho^4}{x\cdot\nu},\qquad
   \E_u\rho^4=4V/\omega .
\end{equation}
Here $d\sigma$ is spherical surface measure and $\E_u$ averages with
respect to $d\sigma/\omega$. The inclusions in \eqref{eq:balls} make
the radial projection Lipschitz on the boundary and ensure that it is
bijective. The area formula applies to this map
\cite[Chapter~3]{evans}.
For the general area formula see also \cite{federer}.

Choose $W\ge R^2$ with $c=1-W>0$ and let
$F_c(t)=2t/(c+\sqrt t)$. We apply this function to $t=\rho^4$.
Using \eqref{eq:opposite} we have $S/\omega\le\E_u F_c(\rho^4)$.
For $t>0$,
\[
 F_c'(t)=\frac{2c+\sqrt t}{(c+\sqrt t)^2}>0,\qquad
 F_c''(t)=-\frac{3c+\sqrt t}{2\sqrt t(c+\sqrt t)^3}<0.
\]
Jensen's inequality gives $S/\omega\le F_c(4V/\omega)$.
If $S/\omega\ge a_0>0$, solving the quadratic in $\sqrt{4V/\omega}$ gives
\begin{equation}\label{eq:closed-bound}
 V\ge\frac{\pi^2}{32}\left(a_0+\sqrt{a_0^2+8ca_0}\right)^2 .
\end{equation}
Jung's bound \(R^2\le 2/5\) permits the universal choice $c=3/5$
(Lemma~\ref{lem:balanced}).

For a chosen tangent point $z>0$, define
\begin{equation}\label{eq:tangent-deficit}
 L_{c,z}(t)=F_c(z)+F_c'(z)(t-z),\qquad
 G_{c,z}(t)=L_{c,z}(t)-F_c(t)\ge0.
\end{equation}
The function $G_{c,z}$ decreases for $t<z$ and increases for $t>z$.
When $V\le V_*$, the expectation of $L_{c,z}(\rho^4)$ is at most
$L_{c,z}(4V_*/\omega)$. To improve the Jensen bound, we use the
circumcontacts to force $\rho^4$ away from $z$ on regions of positive
measure. Figure~\ref{fig:radial-cap} shows how the radial bounds give a positive
contribution to the tangent deficit on each side of \(z\).
This argument uses the radial estimates of Hyra and Jiang
\cite{hyra,jiang} as three-dimensional precedents. For a separate three-dimensional
lower-bound approach using spectral and dual methods see \cite{nishioka}.

\begin{figure}[!htbp]
 \centering
 \includegraphics[width=\linewidth]{figures/radial_cap_profiles.pdf}
 \caption{Radial bounds near a contact and the tangent deficit.
 In (a), \(u,-u\) represent opposite angular annuli of positive
 spherical measure whose planar traces are shaded.
 For the contact \(a_i=Rv_i\), the point \(Lv_i\) lies in
 \([O,a_i]\subset K\), where \(L\) is the lower end of the radius interval.
 On the respective annuli, ball duality gives \(\rho(u)\ge r_+\)
 (solid blue at \(r_+u\)), and the unit ball centered at \(Lv_i\)
 gives \(\rho(-u)\le r_-\) (hollow orange at \(-r_-u\)).
 The inset in (b) enlarges the two values of
 \(G_{c,z}(t)=L_{c,z}(t)-F_c(t)\) at \(r_-^4\) and \(r_+^4\).
 These are positive lower bounds on their respective shaded tails.
 Integrating over the bands improves the Jensen bound
 (Appendix~\ref{mid:profiles}).}
 \label{fig:radial-cap}
\end{figure}

\section{Lower bounds for surface area}\label{sec:surface}

\subsection{The area identity in spherical harmonics}

The antipodal identity used below also enters the study of bodies of
constant width and constant brightness \cite{howard}. We impose only
the width constraint.

Write \(h=\tfrac12+f\) with \(f\) odd. For a function \(g\) on
\(\sph\), write \(Q_g=\nabla^2 g+gI\), where \(\nabla^2\) is the
covariant Hessian on the unit sphere and \(I\) is the identity on its
tangent plane. The operator \(Q_h\) (denoted \(A_h\) in
\cite{wang-descent-v2}) has the principal curvature radii as
eigenvalues where the support parametrization is smooth and regular
\cite[Sections~11.1 and~11.3]{martini} (see also
\cite[Section~2.5]{schneider}).
Set \(A=Q_f=Q_h-\tfrac12 I\). The midpoint map
\(u\mapsto \nabla f(u)+f(u)u\) for opposite support points parametrizes the
\emph{median surface} of \(K\) \cite[Section~11.5.1, pp.~262--263]{martini} and has
differential \(A\) almost everywhere. The width identity gives
\(Q_h(-u)=I-Q_h(u)\) on the common tangent space \(u^\perp\), and
\(0\preceq Q_h\preceq I\), where \(\preceq\) is the positive
semidefinite order. Thus \(A\) is odd and
\(\norm A_{\mathrm{op}}\le1/2\). The notation \(\norm{\cdot}_{\mathrm{op}}\)
denotes the operator norm, and \(\norm A_F^2=\tr(A^2)\) is the squared
Frobenius norm of a symmetric matrix. The support functions are
\(C^{1,1}\), which means their first derivatives are locally Lipschitz.
The support-function integral formulas
\cite[Proposition~2.2]{wang-descent-v2} give
\begin{equation}\label{eq:support-integrals}
 S/\omega=\E_u\det Q_h,\qquad V=\frac{\omega}{4}\E_u[h(u)\det Q_h(u)].
\end{equation}
The volume identity is Minkowski's integral formula
\cite[formula~(12.2)]{martini} with this area density.
We record the spectral identities needed for the new area estimates.

In the normalized measure \(d\sigma/\omega\), the area identity is
\begin{equation}\label{eq:area-energy}
 S/\omega=\tfrac18-\tfrac12\mathcal E,\qquad
 \mathcal E=\E_u(\abs{\nabla f}^2-3f^2).
\end{equation}
The determinant expansion gives the quadratic term
\(\frac12\sigma_2(A)\), where \(\sigma_2(A)\) is the sum of the three
pairwise products of the eigenvalues of \(A\). The linear and cubic
terms integrate to zero by oddness. The integrated Bochner formula on
\(\sph\) gives \(\E_u\sigma_2(A)=-\mathcal E\), as in
\cite[Lemma~5.1]{wang-descent-v2}.
Only odd degrees occur in the expansion of \(f\)
\cite[Theorems~13.2.2--13.2.3]{martini}. The degree-one term represents a
translation and is annihilated by
the map \(f\mapsto Q_f\).
Writing \(f_j\) for the odd harmonic components of degrees \(j\ge3\)
and \(\lambda_j=j(j+2)\) for the eigenvalues of \(-\Delta\)
\cite{groemer}, the spectral identities are
\begin{align}
 \mathcal E &=\sum_j(\lambda_j-3)\E_u f_j^2,\notag\\
 \E_u\norm A_F^2&=\sum_j(\lambda_j-1)(\lambda_j-3)\E_u f_j^2 .
 \label{eq:harmonic-energy}
\end{align}
These are the identities of \cite[Lemma~5.1]{wang-descent-v2}
in spherical probability measure.
The pointwise eigenvalue bound gives \(\E_u\norm A_F^2\le3/4\).
Since \(\lambda_3=15\), it follows that
\begin{equation}\label{eq:basic-area}
              S/\omega\ge 11/112 .
\end{equation}

The smooth identities pass to width-one supports by averaging over
rotations near the identity and taking a vanishing Minkowski mixture
with the width-one ball. Here \(H^2\) is the space of functions with
square-integrable weak derivatives up to order two. The support
functions converge in \(H^2\), since their \(C^{1,1}\)
regularity gives \(H^2\) and rotation convolution is an approximate
identity on that space. Surface area is continuous under Hausdorff
convergence. Convolution also converges in \(W^{2,p}\) for finite
\(p\) by the same argument. Conversely any \(C^{1,1}\) function
satisfying the width identity and the curvature bounds is a width-one
support. Its homogeneous extension is convex off zero by the
Hessian test and smoothing in Euclidean charts. On a line through
zero the slope jump is one. Write \(X_h(u)=h(u)u+\nabla h(u)\)
for the support point. The same regularity and matrix bounds hold
for the two supports in Lemma~\ref{lem:completion} by differentiating
their sum identity after rotation smoothing and passing to the limit.

\section{The unrestricted volume bound}
\label{app:improved-lower}

\begin{proposition}\label{prop:new-lower}
Every body $K\subset\R^4$ of constant width one satisfies
\[
 \Vol(K)>0.669704\,\frac{\pi^2}{32}>0.2065535482.
\]
If $\Vol(K)\le0.207$, then $0.63048<R_c(K)<0.63168$. In this case
every minimal balanced set of contacts of the enclosing ball consists
of five points $a_i$, and
\[
 0.02450944<\sum_{i<j}(1-\abs{a_i-a_j}^2)<0.06480 .
\]
\end{proposition}

We give two certificates. A differential inequality on the sphere
works up to a prescribed circumradius. At the other end we inscribe
simplices using the contacts of the enclosing ball. The two estimates
overlap at $R=0.63139$ for the volume bound. Repeating the tests at the
level $0.207$ gives the radius restriction. All finite tests use the
files in \texttt{anc/lower/} and \texttt{anc/refined/bounds/}.

\subsection{A quadratic test for the first harmonic}

Put the circumcenter at zero and write $R=R_c(K)$. In this subsection
we need only containment in $RB^4$. First take the support function
$h$ smooth with positive principal radii. Write
\[
 t=2h-1,\qquad s=\abs{\nabla t}^2,\qquad H=\nabla^2t+tI
\]
on $\sph$, and use $\E$ for normalized spherical integration. Under the
antipodal map $t,H$ are odd and $s$ is even. The radii matrices at
opposite points are $(I\pm H)/2$ and the two support points are
$((t\pm1)u+\nabla t)/2$. Hence
\[
 -I\le H\le I,\qquad (1+\abs{t})^2+s\le4R^2 .
\]
Let $\sigma_i$ denote the elementary symmetric functions of $H$, with
$\sigma_0=1$. Averaging the density $h\det((I+H)/2)$ at antipodes in
the volume formula gives
\begin{equation}\label{eq:lower-density}
 \frac{32\Vol(K)}{\pi^2}=\E F,\qquad
 F=1+\sigma_2+t(\sigma_1+\sigma_3).
\end{equation}

Use the Newton tensors $T_0=I$, $T_i=\sigma_i I-HT_{i-1}$ for $i=1,2$.
Below $i$ runs from zero to two. The diagonal entries of $T_i$ in an
eigenframe are the elementary symmetric functions of degree $i$ with
the corresponding eigenvalue omitted. Thus $r_i=\tr T_i=(3-i)\sigma_i$
and $\tr(HT_i)=(i+1)\sigma_{i+1}$. Also $\operatorname{div}T_i=0$.
Indeed the sphere curvature commutator makes $H$ Codazzi
(see \cite[Chapter~7]{lee-riemannian} for the curvature conventions),
so inductively
the divergence of $T_{i-1}H$ has components
$(T_{i-1})^{ab}\nabla_a H_{bc}=(T_{i-1})^{ab}\nabla_c H_{ab}
=\nabla_c\sigma_i$.

For a polynomial $f=f(t,s)$ write
\begin{align*}
 \nabla f&=[f_t I+2f_s(H-tI)]\nabla t,\\
 \mathcal D_i f&=\operatorname{div}(f T_i\nabla t)
 =[(i+1)\sigma_{i+1}-t r_i]f+\ip{T_i\nabla t}{\nabla f}.
\end{align*}
For a first harmonic $p$, $\nabla^2p=-pI$. Integrating the divergence
of $f T_i\nabla p$ gives $\E[p r_i f]=\E\ip{T_i\nabla p}{\nabla f}$.
Use $f=t$ and integrate $p\mathcal D_i1$ by parts to get
$\E[p\sigma_{i+1}]=0$. For arbitrary constants $c_1,c_3$ and
polynomials $f_i,g_i$, set
\[
 G=c_1\sigma_1+c_3\sigma_3+\sum_i(r_i f_i+\mathcal D_i g_i),\qquad
 \mathcal B=\sum_iT_i(g_i\nabla t-\nabla f_i).
\]
The preceding identities imply
$\E[pG+\ip{\nabla p}{\mathcal B}]=0$.

Let $\phi(t,s)$ be odd in $t$, and let $p_*$ be its orthogonal
projection onto the first harmonics. The first two odd eigenvalues of
$-\Delta_{\sph}$ are $3$ and $15$, since the degree-$k$ eigenvalue
is $k(k+2)$. Thus
\[
 \E[(15\phi^2-\abs{\nabla\phi}^2)/12]\le\E p_*^2 .
\]
For $\lambda>0$, a target $C$ and polynomials $Z_i,W_i,Y_i$ define
\begin{align*}
 U&=F-C-\sum_i\mathcal D_i Z_i
     +\lambda(15\phi^2-\abs{\nabla\phi}^2)/12,\\
 V&=G-\lambda\phi,\qquad
 D=\lambda+\sum_i(\mathcal D_i W_i-r_iY_i),\\
 \mathcal J&=\sum_i T_i(W_i\nabla t+\tfrac12\nabla Y_i),
 \qquad \mathcal L=\sum_iY_iT_i.
\end{align*}
We test all scalars $p$ and tangent vectors $z$ in the expression
\begin{equation}\label{eq:lower-test}
 U+2Vp+2\ip{\mathcal B}{z}+Dp^2
       +2p\ip{\mathcal J}{z}+\ip{z}{\mathcal Lz}.
\end{equation}
At $(p,z)=(p_*,\nabla p_*)$ the $W_i,Y_i$ terms are the divergences
of $p^2W_i T_i\nabla t$ and $pY_iT_i\nabla p$. Consequently the mean
of \eqref{eq:lower-test} is
\[
 \E F-C+\lambda\E[(15\phi^2-\abs{\nabla\phi}^2)/12-p_*^2]
 \le \E F-C.
\]
A uniform positive lower bound on \eqref{eq:lower-test} proves
$32\Vol(K)/\pi^2>C$ with a uniform margin. This passes to every
$K$ by averaging its support function against smooth approximate
identities on the rotation group and mixing in a vanishing fraction
of the radius-$1/2$ ball. These operations preserve width one and
containment in $RB^4$, and volume is continuous in the Hausdorff metric.

\subsection{Six matrices and a polynomial certificate}

Fix $t,p,z$ and the components of $\nabla t$ in the eigenframe.
The entries of $T_i$ and $HT_i$ are affine in each separate eigenvalue.
The only term in \eqref{eq:lower-test} that need not be separately
affine is $-\lambda\abs{\nabla\phi}^2/12$, which is separately concave.
It suffices to test the eight sign triples of eigenvalues.

\begin{figure}[!htbp]
 \centering
 \includegraphics[width=.85\linewidth]{figures/curvature_saturation.pdf}
 \caption{Endpoint triples for the principal radii.
 If \(k\) entries equal one, then \(\operatorname{tr} A=k-3/2\)
 for \(A=H/2\). Distinguishing one gradient direction leaves six
 cases up to interchange of the other two slots. The endpoint test
 uses separate concavity and allows arbitrary intermediate radii.}
 \label{fig:curvature-states}
\end{figure}

For a chosen slot with sign $a=\pm1$ let $b\in\{-2,0,2\}$ be the sum
of the other signs, $c=b^2/2-1$ and $(P_0,P_1,P_2)=(1,b,c)$. Then
$(\sigma_1,\sigma_2,\sigma_3)=(a+b,ab+c,ac)$. Write
$\partial_a f=f_t+2(a-t)f_s$. With the gradient aligned to this slot,
compute $U,V,D$ using
\[
 \mathcal D_i f=[(i+1)\sigma_{i+1}-t\,r_i]f+sP_i\partial_a f,
 \qquad \abs{\nabla\phi}^2=s(\partial_a\phi)^2.
\]
Set
\begin{align*}
 B&=\sum_i P_i(g_i-\partial_a f_i),\quad
 J=\sum_i P_i(W_i+\partial_aY_i/2),\quad L=\sum_iP_iY_i,\\
 M&=\begin{pmatrix}
 U&V&\sqrt{s}B\\ V&D&\sqrt{s}J\\ \sqrt{s}B&\sqrt{s}J&L
 \end{pmatrix}.
\end{align*}
Positive definiteness of the six matrices suffices. In fact, for a
general gradient with components $v_j$ and $s>0$, the coefficients
$U,V,D$ are the averages of their aligned values with weights
$v_j^2/s$. Minimizing in $z$ subtracts
$\sum_j v_j^2(B_j+pJ_j)^2/L_j$ from $U+2Vp+Dp^2$, with subscripts
denoting the slots. The result is the same average of the aligned
minima on vectors $(1,p,\cdot)$. For $s=0$ the mixed terms with $z$
vanish. Compactness gives a common positive lower bound.

The first two files in the table encode $\phi$ by the three integers in
\texttt{phi} divided by $10^9$ and the other coefficients by the 114
integers in \texttt{block} divided by $10^{12}$. List the monomials
$(t/0.265)^j(s/0.6)^k$, $j+2k\le d$, in increasing $j$ and then
increasing $k$. Use $d=3$ and $j$ odd for $\phi$. Read the block in
order as $\lambda,C$, then the $Z_i$, then $c_1,c_3$, then the three
pairs $(f_i,g_i)$, then the $W_i$ and finally the $Y_i$, always in
increasing $i$. For $Z_i,f_i,W_i$ take $j+i$ odd with $d=9,5,5$
respectively, omitting the constant monomial for $f_i$. For $g_i,Y_i$
take $j+i$ even and $d=4$.

The same polynomial test allows larger weighted degrees. The last
two files use the same ordering, parity, scaling and omission of
the constant in \(f_i\). The degrees of
\((Z_i,f_i,g_i,W_i,Y_i,\phi)\) are \((11,7,6,7,6,5)\) in
\texttt{far.json} and \((13,7,6,7,6,7)\) in \texttt{window.json}.
The two lengths of \texttt{block} are 178 and 199, and those of
\texttt{phi} are 6 and 10, respectively.

Replacing $(t,a,b)$ by $(-t,-a,-b)$ conjugates $M$ by
$\diag(1,-1,1)$. For $R\le R_0$ it therefore suffices to use
\[
 T=2R_0-1,\qquad t=Tu,\qquad
 s=(T-t)(2+T+t)v,\qquad 0\le u,v\le1.
\]
The reversed leading minors $L$, $DL-sJ^2$ and
$U(DL-sJ^2)-V^2L+2sVBJ-sDB^2$ are polynomials of bidegree at most
$(22,11)$ after substitution for the first two files. For the other
two the verifier computes the bidegrees directly, checking that they
are bounded by $(48,24)$. For bounds $(n,m)$ on the two degrees
and power coefficients $d_{kl}$ their Bernstein coefficients are
given by the change of basis in each variable \cite{farouki-bernstein}
\[
 B_{ij}=\sum_{k\le i,\ l\le j}d_{kl}
 \frac{\binom ik\binom jl}{\binom nk\binom ml}.
\]
The verifier clears denominators and uses midpoint de Casteljau
subdivision, alternating axes until every leaf has strictly positive
coefficients. Since the basis is nonnegative and sums to one, this
proves all three signs on the closed square and hence positive
definiteness. The counts include internal nodes and leaves.
\begin{center}
\begin{tabular}{@{}lcccc@{}}
\toprule
Data & $R_0$ & $C$ & Nodes by minor & Maximum depth\\
\midrule
\texttt{matrix.json} &0.63129&0.66912& $6,10,222$&13\\
\texttt{probe.json} &0.63005&0.67116& $6,8,136$&11\\
\texttt{far.json} &0.63139&0.669704& $34,22,216$&13\\
\texttt{window.json} &0.63048&0.671156& $30,26,380$&13\\
\bottomrule
\end{tabular}
\end{center}

\subsection{A family of contact simplices}

Suppose $R\ge L\ge0.63005$. We now use $R$ as the actual circumradius.
By Lemma~\ref{lem:balanced}, each minimal balanced set consists of five
affinely independent contacts $a_i$ with weights
$\lambda_i\le b_R=1-2R^2$. Put
\[
 e_{ij}=1-\abs{a_i-a_j}^2,\qquad E=\sum_{i<j}e_{ij},\qquad
 \bar a=\tfrac15\sum_i a_i,\qquad \tau_R=4-10R^2.
\]
Since $(1+\tau_R)\bar a=\sum_i(b_R-\lambda_i)a_i$, we have
$\abs{\bar a}\le R\tau_R/(1+\tau_R)$. With $e_0=10-25L^2$, the
variance identity and $R^2\le2/5$ give
\[
 E=10-25R^2+25\abs{\bar a}^2
 \le e_0+10\left(\frac{\tau_L}{1+\tau_L}\right)^2<1.
\]
On $H_0=\mathbf1^\perp\subset\R^5$ let $p_i$ be the projections of
the coordinate vectors and put $b_i=p_i/\sqrt2$. Define the isomorphism
$S_0 b_i=a_i-\bar a$ and write $A=S_0^\top S_0$,
$\abs{x}_A^2=x^\top Ax$, $o=S_0^{-1}(-\bar a)$ and $w=Ao$. Then
\begin{align*}
 A&=I+\sum_{i<j}e_{ij}(p_ip_j^\top+p_jp_i^\top),
 &\tr A&=4-2E/5,\\
 2b_i\cdot w&=\abs{b_i}_A^2-\tr A/10,
 &R^2&=\tr A/10+w^\top A^{-1}w.
\end{align*}
The first equality follows by evaluating the form on $b_i-b_j$,
whose ten squared lengths determine it by polarization. The second
line follows by averaging $\abs{b_i-o}_A^2=R^2$ and using
$\sum_i b_i b_i^\top=I/2$. In particular $w$ is linear in $A$.

For $0<q<1$ with $E\le q$, the metric $A$ is a convex combination
of $I$ and the ten matrices $A_{ij}(q)=I+q(p_ip_j^\top+p_jp_i^\top)$
with respective edge weights $e_{ij}/q$. At $A_{ij}(q)$ the shifts
from $I$ on $p_i+p_j,p_i-p_j$ are $3q/5,-q$, the other two shifts
are zero, and $w=-q(p_i+p_j)/(5\sqrt2)$. The formula
\[
 w^\top A^{-1}w=\sup_y(2w\cdot y-y^\top Ay)
\]
shows convexity and yields the bound $(3/125)q^2/(1+3q/5)$.
Taking $q=E$ and treating $E=0$ directly gives
\begin{equation}\label{eq:lower-edges}
 R^2\le\frac25-\frac{E}{25(1+3E/5)},\qquad
 E\le\frac{e_0}{1-3e_0/5}.
\end{equation}
In the three computations below choose $\epsilon$ above the last
bound and write $\theta_{ij}=e_{ij}/\epsilon$. The eigenvalue
estimates and concavity of $\log\det$ give
\begin{equation}\label{eq:lower-det}
 (1-\epsilon)I\le A\le (1+3\epsilon/5)I,\qquad
 \det A\ge(1-\epsilon)(1+3\epsilon/5).
\end{equation}

\subsection{Inscribed points and volume summation}

In the metric $A$, intersect the five unit balls centered at $b_i$
and the radius-$R$ ball centered at $o$. The intersection $C_A$
contains $K'=S_0^{-1}(K-\bar a)$. A body of width one equals the
intersection of unit balls centered at its points, since a separating
direction gives distance greater than one from an exterior point to
an opposite support point. Hence
\[
 C_A^\star=\{x:\abs{x-y}_A\le1\ \text{for all } y\in C_A\}\subset K'.
\]
For either choice of $\epsilon$ below and $y\in C_A$,
$\abs{y}_A^2\le (R+\abs{o}_A)^2\le(0.633+0.155\epsilon)^2<c=0.410$.
In particular $0\in C_A^\star$.

Fix $x\ne0$, multipliers $\mu_0,\ldots,\mu_5\ge0$,
$k=\sum_{i=1}^5\mu_i$, $d=\mu_0+k-1>0$ and
$p=\sum_{i=1}^5\mu_i b_i-x$. Add to $\abs{x-y}_A^2$ the nonnegative
terms $\mu_0(R^2-\abs{y-o}_A^2)$ and $\mu_i(1-\abs{y-b_i}_A^2)$.
Completing the square in $y$ gives
\[
 \sup_{y\in C_A}\abs{x-y}_A^2\le F_A
 =\abs{x}_A^2+\frac{\mu_0\tr A}{10}
 +\sum_{i=1}^5\mu_i(1-\abs{b_i}_A^2)
 +\frac{(Ap+\mu_0 w)^\top A^{-1}(Ap+\mu_0 w)}{d}.
\]
The supremum identity above shows $F_A$ is convex in $A$. We verify
$F_I\le1$. Thus $F_A\le1+q$ with $q=\sum_{i<j}\theta_{ij} q_{ij}$.
Writing $p[i]$ for coordinate $i$ of $p$, the perturbations
$q_{ij}=F_{A_{ij}(\epsilon)}-F_I$ expand as
\begin{align*}
 q_{ij}={}&\epsilon\left(2x_ix_j-\frac{\mu_0+k}{25}
 +\frac{\mu_i+\mu_j}{5}
 +\frac{2p[i]p[j]-(\sqrt2/5)\mu_0(p[i]+p[j])}{d}\right)\\
 &+\frac{3\epsilon^2\mu_0^2}{125(1+3\epsilon/5)d}.
\end{align*}
Choose
\[
 \alpha=(1-c+(1-\epsilon)\abs{x}^2)^{-1},\qquad
 0<\beta\le\min\left(\alpha,\frac1{2\sqrt{1+3\epsilon/5}\abs{x}}\right),
 \qquad \delta(z)=\max(\alpha z,\beta z).
\]
We verify $\abs{\delta(q_{ij})}<1$. By convexity
$\delta(q)\le\sum_{i<j}\theta_{ij}\delta(q_{ij})<1$.
For $q\ge0$ let $s=1-\alpha q$. Then
\begin{align*}
 \abs{sx-y}_A^2
 &\le s(1+q)+(1-s)c-s(1-s)(1-\epsilon)\abs{x}^2\\
 &=1-\alpha q^2[1-\alpha(1-\epsilon)\abs{x}^2]\le1.
\end{align*}
For $q<0$, $\abs{(1-\beta q)x-y}_A\le\sqrt{1+q}-q/2\le1$.
By convexity and inclusion of the origin this proves
\begin{equation}\label{eq:lower-ray}
 \left(1-\sum_{i<j}\theta_{ij}\delta(q_{ij})\right)x\in C_A^\star .
\end{equation}

Use the descending chamber in $H_0$ generated by
$g_j=\sum_{i\le j}p_i$ for $1\le j\le4$. Its generators have Gram
matrix $(\min(i,j)-ij/5)$ of determinant $1/5$. For integers
$0\le a\le b\le c'\le n$ take barycentric coordinates
$(n-c',c'-b,b-a,a)/n$ on their tetrahedral section. The section point
is $v/(5n)$, with
\[
 v=(5n,5c',5b,5a,0)-(n+a+b+c')\mathbf1.
\]
From each start, increment the three indices once each in every
order that preserves sorting, taking the four successive vertices
as a tetrahedron. These paths triangulate the sorted region since
ordering fractional parts splits each unit cube into six tetrahedra
and sorting planes for tied integer parts are faces of the split.
There are $n^3$ equal tetrahedra. Their four section vectors have
absolute determinant $1/(\sqrt5\,n^3)$ by the common section height.

Set $S=2^{36}$ and $D=5nS$. At each ray the verifier proposes
integers $r>0$, $M_0,\ldots,M_5\ge0$ by floating point search. It then
verifies the preceding inequalities with integers after clearing
denominators, using
\[
 x=\frac{rv}{\sqrt2D},\qquad \mu_i=M_i/S,\qquad
 p[i]=\frac{n(5M_i-\sum_{j=1}^5 M_j)-rv_i}{\sqrt2 D}.
\]
Take $\beta$ to be the smaller of $\alpha$ and
$D/(1+\lfloor\sqrt{2(1+3\epsilon/5)\abs{rv}^2}\rfloor)$. For
$T=10^{11}$ put
\[
 P(z)=z+\frac{z^2}{2(1-\abs{z})},\qquad
 \ell(v)=\sum_{i<j}\left\lceil T P(\delta(q_{ij}(v)))\right\rceil .
\]
The power series gives $\log(1-z)\ge-P(z)$ for $\abs{z}<1$.
By concavity of $\log$ in \eqref{eq:lower-ray} with unused weight at
zero, then $\exp(t)\ge1+t$, the product of the four scale factors
for a tetrahedron $C$ is at least
\[
 1-\sum_{v\in C}\sum_{i<j}\theta_{ij}P(\delta(q_{ij}(v))).
\]

Use the same trials permuted with each of the 120 chambers. The cones
have disjoint interiors, and each simplex with the origin and the four
inscribed points lies in $K'$. Each edge term is paired equally often
with all ten $\theta_{ij}$ under permutation, including for rays on
chamber walls. Put $W_C=\prod_{v\in C}r_v$. Combining the determinant
of the section vectors with $120/(4!(\sqrt2 S)^4)$, using
$\sum\theta_{ij}\le1$ and \eqref{eq:lower-det}, gives
\[
 \Vol(K)\ge\frac{\sqrt{5(1-\epsilon)(1+3\epsilon/5)}}{4n^3 S^4}
 \left[\sum_C W_C-
 \frac{\max(0,\sum_C W_C\sum_{v\in C}\ell(v))}{10T}\right].
\]
The maximum accounts for a negative aggregate loss. After checking
positivity the verifier compares squared rational bounds.
\begin{center}
\begin{tabular}{@{}cccccl@{}}
\toprule
$L$ & $\epsilon$ & $n$ & Rays & Cones & Lower bound rounded down\\
\midrule
0.63129&0.0377&56&32,509&175,616&0.206393770545371\\
0.63139&0.034361&86&113,564&636,056&0.206590330386715\\
0.63168&0.02488&74&73,150&405,224&0.207012755736346\\
\bottomrule
\end{tabular}
\end{center}

\begin{proof}[Conclusion of the proof of Proposition~\ref{prop:new-lower}]
The alternating series in Machin's formula give
\[
 3.1415926535<\pi=16\arctan(1/5)-4\arctan(1/239)<3.141593 .
\]
The first matrix test and the first inscribed sum already give
\(\Vol(K)>0.66912\pi^2/32>0.206373428\).
At the common endpoint \(0.63139\), \texttt{far.json} gives
\(\Vol(K)>0.669704\pi^2/32\) on the small-radius side. The second
inscribed sum gives at least \(0.206590330386715\) on the other,
which exceeds \(0.669704\pi^2/32\). This proves the first
assertion. At the target \(0.207\), \texttt{probe.json} and the
last inscribed sum first give \(0.63005<R<0.63168\).
For this interval \(E\ge10-25R^2\) and \eqref{eq:lower-edges}
at \(L=0.63005\) give
\(0.02450944<E\le6073995/76355603<0.07955\).
The test \texttt{window.json} excludes \(R\le0.63048\) since
\(0.671156\pi^2/32>0.2070013815\). Applying the same edge bound
at this improved cutoff gives
\[
  0.63048<R<0.63168,\qquad
  0.02450944<E\le1949195/30080483<0.06480 .
\]
\end{proof}

Run \texttt{python -B replay.py} in \texttt{anc/lower/} with Python
3.10 or later and assertions enabled. This checks both matrix tests
and both inscribed volume sums. The supplementary
\texttt{python -B audit.py} reconstructs the minors on a rational
grid, checks the subdivision maps and compares the direct metric
formula on 25 rays per cutoff. For the stronger estimates run
\texttt{matrix.py far.json window.json}, \nolinkurl{fan.py} and
\nolinkurl{window_fan.py} with Python in \nolinkurl{anc/refined/bounds/}.

\section{Volume bounds under simplex symmetry}\label{sec:main-proofs}

\subsection{A cover of the sorted chamber}\label{subsec:main-simplex}

For an \(A_5\)-invariant body, the joint estimate on harmonic degrees
\(3,5,7\) gives \(S/\omega\ge256911/2508800\)
by \eqref{eq:joint357}. Its proof bounds the trace norm of linear
combinations of three curvature matrices, one for each harmonic degree.
The first calculation uses Jensen's bound to prove \(V>0.22000181\) for \(R\le0.583\).
On \(0.583\le R\le0.584\), repeated application of a permutation
that cycles all five coordinates gives five contact directions.
The caps about these directions are pairwise disjoint, as are the caps
about their antipodes. Their contribution to the radial estimate proves
the same threshold there (Appendix~\ref{app:simplex-threshold}).

On a larger-radius interval \(L\le R\le U\) with \(L\ge0.584\), relabel the coordinates of the body so that a contact lies
in \(\mathcal C=\{x\in H_4:x_1\le\cdots\le x_5\}\), the closed Weyl chamber
and a fundamental domain for \(S_5\) \cite[Section~1.12]{humphreys}.
This preserves \(A_5\) invariance since \(A_5\) is normal in \(S_5\).
Put \(p_i=e_i-\mathbf1/5\), where \(e_i\) is the \(i\)th coordinate
vector and \(\mathbf1=(1,\ldots,1)\).
The chamber generators are \(g_j=-\sum_{i=1}^j p_i\) for \(1\le j\le4\).
The even coordinate reversal \(J=(15)(24)\) sends \(\mathcal C\) to
\(-\mathcal C\) (Figure~\ref{fig:sorted-chamber}).
Write the contact as \(x=Rv/|v|\) with \(v\) in the transverse
section \(\operatorname{conv}\{g_1,\ldots,g_4\}\).
Since \(Jx\) is also a contact, \(|x-Jx|\le1\) gives
\(R|v-Jv|\le |v|\). This places the contact near one of the extreme
chamber rays. Appendix~\ref{app:simplex-angle} gives the angle estimate
used to construct the outer cover.

\begin{figure}[!htbp]
 \centering
 \includegraphics[width=\linewidth]{figures/sorted_chamber_reversal.pdf}
 \caption{Coordinate reversal between opposite chambers.
 The tetrahedra are separate schematic projections of affine
 cross-sections of \(\mathcal C\) and \(-\mathcal C\) in \(H_4\).
 The point \(v=\sum_{j=1}^4d_jg_j\), with \(d_j\ge0\) and
 \(\sum_jd_j=1\), represents the unit direction \(v/|v|\).
 The dashed arrow shows the correspondence \(v\mapsto Jv\), where
 \(J=(15)(24)\in A_5\) maps each \(g_j\) to \(-g_{5-j}\).}
 \label{fig:sorted-chamber}
\end{figure}

Reflect through the origin if needed and relabel the vertices so the
contact is near \(v_1\), where \(v_i=p_i/|p_i|\) is the \(i\)th positive
simplex pole.
Let \(\theta\) be the angle to \(v_1\).
The subgroup of $A_5$ fixing $v_1$ acts transitively
on the four other coordinates. Averaging the contact over this subgroup
projects it to $R\cos\theta\,v_1$.
Since every orbit point is within distance one of every $y\in K$,
the averaged squared-distance inequality gives
$|y|^2-2R\cos\theta\langle y,v_i\rangle\le1-R^2$.
Apply the group to get all five pole inequalities. In the sorted chamber,
an outer region for $K$ is therefore determined by
\begin{equation}\label{eq:simplex-outer}
 |y|^2\le U^2,\qquad |y|^2+\beta(-y_1)\le1-L^2,\qquad
 |\Pi^-y|^2\le\tfrac14,\qquad
 \Pi^-=(I-J)/2,
\end{equation}
where $\beta$ is a certified lower bound for $\sqrt5\,L\cos\theta$.
The third constraint follows from $|y-Jy|\le1$.
Permuting the sorted outer region by $S_5$ gives an outer region
for the possibly merely $A_5$-invariant $K$, because the pole conditions
and all conjugates of the reversal condition hold on $K$.

Subdivide the chamber into cones over tetrahedra in a transverse
section. In each cone, use tangent halfspaces of the quadratic
constraints and round their intercepts outwards so they still contain
the region under consideration. Permuting the resulting outer
simplices gives a finite \(S_5\)-invariant cover \(C\supseteq K\).
Its ball dual \(D=\mathcal B(C)\) lies inside \(K\) by
\eqref{eq:body-dual}. To certify inner points it suffices to compare
distances to the vertices of the outer cover. For a fixed permutation
orbit of outer vertices the largest distance occurs in the opposite
sorted order, by the rearrangement inequality \cite{hardy-littlewood-polya}.
Averaging the \(S_5\)-orbit of a certified point puts the origin in \(D\).
In each mesh cone the origin and the four certified points span a
4-simplex in \(D\). The mesh cones have disjoint interiors, so we can
sum the simplex volumes. Figure~\ref{fig:ball-dual} illustrates this
construction in the plane.

\begin{figure}[!htbp]
 \centering
 \includegraphics[width=\linewidth]{figures/ball_dual_construction.pdf}
 \caption{An outer cover and its ball dual, illustrated in the plane.
 The square \(C\) has side \(1.12\) and contains the concentric disk
 \(K=\overline B(O,1/2)\). If \(y_1,\ldots,y_4\) are the vertices of
 \(C\), then \(D=\mathcal B(C)=\bigcap_{i=1}^4\overline B(y_i,1)\)
 is the shaded intersection on the left. Indeed, by convexity, a
 closed unit disk contains \(C\) if it contains all four vertices.
 The enlarged view shows \(D\subseteq K\subseteq C\) and the
 dark-blue triangle \(\Delta=\operatorname{conv}\{O,b_1,b_2\}\subseteq D\).
 The four-dimensional certificate sums the volumes of 4-simplices
 formed by the origin and one point of \(D\) on each of a mesh cone's
 four generating rays.}
 \label{fig:ball-dual}
\end{figure}

\paragraph{Enlarging the inscribed cones.}
A unit-ball intersection contains the unit spindle between any two of
its points, meaning the intersection of all unit balls containing those
two points \cite[Section~3]{ball-polyhedra}. Here we use an explicit
thickness estimate for convex combinations of four verified points.
For the inner points $b_1,\ldots,b_4\in D$ on the four rays of a
cone, let $p=\sum_i t_i b_i$ with $\sum_i t_i=1$ and $t_i\ge0$.
Put $d=\sum_{i<j}t_it_j|b_i-b_j|^2$. The barycentric variance identity gives
$|p-y|^2\le1-d$ for every ball center $y$. Since
$\sqrt{1-d}+d/2\le1$, the ball $\overline B(p,d/2)$ lies in $D$.
Take $r_*\ge\max_i |b_i|$. The point $(1+d/(2r_*))p$ is within
distance $d/2$ of $p$ and hence stays in $D$ on the same ray.
The radial Jacobian on the four-dimensional cone is proportional to
the cube of the radial scale. The barycentric mean of
$(1+d/(2r_*))^4$ thus gives its volume multiplier. Bernoulli's inequality
and the uniform simplex moment $\mathbb E[t_it_j]=1/20$ for $i\ne j$ give
the certified lower multiplier
\begin{equation}\label{eq:rounded-fan-multiplier}
  1+\frac{\sum_{i<j}|b_i-b_j|^2}{10r_*}.
\end{equation}
The extension stays in the original cone, so the enlarged volumes
can still be added over cones with disjoint interiors.

The correction raises the geometric lower bound without requiring a
proportionate increase in mesh resolution. The closed \(55\)-interval
cover from \(0.584\) to \(0.632456\) yields a least geometric lower
endpoint greater than \(0.22000181\). Appendix~\ref{app:simplex-mesh}
gives the finite comparisons. With the small-radius bounds this shows
that every \(A_5\)-invariant \(K\) has \(V>0.22000181\).
The minimum is attained, so \(m_{A_5}>0.22000181\), and class inclusion gives
\(m_{A_5}\le m_{S_5}\).

For the stronger lower bound, start at \(R=0.58\) and retain two
tangent planes on each cone. Appendix~\ref{app:two-plane} proves
\(V>0.22081\) by this construction, including the small-radius test.
Attainment gives the strict lower bound for the minimum as well.

For the upper bound, Proposition~\ref{prop:plane-cut} supplies an
explicit \(S_5\) body and its volume enclosure. Theorem~\ref{th:fan}
then gives \(0.2218351650\). Varying the cut interval improves
the bound to \(0.2218351131\) by Theorem~\ref{th:endpoint}. This proves
Theorem~\ref{thm:simplex-threshold}.

\section{Symmetry restrictions and comparisons}\label{sec:symmetry-outlook}

\subsection{Flat and strict steps in the symmetry hierarchy}\label{subsec:symmetry-hierarchy}

If \(H\le G\), every \(G\)-invariant body is admissible for the
\(H\)-invariant problem. Enlarging the group therefore gives
\(m_H\le m_G\). In the chain most relevant here,
\[
 V_4^*\le m_{A_4}\le m_{A_5}\le m_{S_5},
\]
\(A_4\) fixes vertex 5, \(A_5\) acts by the rotations of the regular
four-simplex, and \(S_5\) also admits the orientation-reversing
symmetries. Call the step from \(H\) to \(G\) \emph{flat} if
\(m_H=m_G\), and \emph{strict} if \(m_H<m_G\). Across a flat step one
can impose the stronger symmetry without changing the minimum. A
strict step means that doing so raises the minimum.

Figure~\ref{fig:subgroup-bounds} shows two extensions of \(A_4\).
The group \(O\) fixes the vertical axis pointwise and acts on the
horizontal three-space by the rotations of a regular octahedron.

\begin{figure}[!htbp]
 \centering
 \includegraphics[width=0.98\linewidth]{figures/symmetry_bounds.pdf}
 \caption{Symmetry groups and volume bounds. Each arrow \(H\to G\)
 denotes \(H\le G\) and implies \(m_H\le m_G\). The axial group
 \(O\) is not a subgroup of \(S_5\) in this action.
 Proposition~\ref{prop:tetra} bounds \(m_O\) from below,
 while Theorem~\ref{thm:simplex-threshold} bounds \(m_{S_5}\) from above.
 Equal lower bounds alone do not imply equal minima.}
 \label{fig:subgroup-bounds}
\end{figure}

There are examples of both kinds in the planar problem. The
classification of Falc\'o and Myroshnychenko
\cite[Theorem~1.1]{falco-myr} gives the same minimum area for the
threefold rotation group and the dihedral group of the same
Reuleaux triangle. Enlarging that dihedral group to the symmetries
of a regular hexagon with the same reflection axis forces a disk,
which has larger area at the same width. In dimension four, two
steps of interest are \(A_4\le A_5\) and \(A_5\le S_5\).
The principle of symmetric criticality \cite{palais} concerns
stationary points. To compare the minima we need information
about the full classes of admissible bodies.

\subsection{A criterion for equality of the two simplex minima}

The first distinction between the $S_5$- and $A_5$-invariant odd harmonic
spaces occurs in degree $13$ by the alternating-polynomial argument in
Appendix~\ref{app:simplex-threshold}. This leaves the joint estimate
in degrees $3,5,7$ available for both groups. There is also a geometric
criterion for equality. If an $A_5$ minimizer has zero spherical normal
derivative on every wall of the sorted chamber, reflect the restrictions
of its support and of its odd-permutation image across the chamber walls.
On any wall the odd-permutation image of the support agrees with its
image under that wall's reflection, since the two permutations differ
by an even one. It therefore also has zero wall-normal derivative.
Each extension is $S_5$-invariant and $C^{1,1}$, since the tangential
derivatives agree and the wall-normal derivatives vanish. The inequalities \(0\preceq Q_h\preceq I\) hold almost everywhere
for each extension by orthogonal invariance. The lower inequality gives
convexity of the homogeneous extensions. The antipode
of a direction in the chamber is sorted by the even coordinate reversal,
so each extension has width one. The even and odd chambers contribute
equally many terms to the volume formula \eqref{eq:support-integrals}.
Thus the original volume is the mean of the two $S_5$ volumes, which
would give $m_{A_5}=m_{S_5}$. Proving the wall condition at a minimizer
remains open.

\subsection{How much can symmetry cost?}\label{sec:compare}
Minkowski averaging over a larger group cannot decrease volume,
by the Brunn--Minkowski inequality
\cite[Theorem~2.7.4]{martini}. This comparison with
the average alone does not order an individual body and the minimum
in the larger class. The distinction persists below the upper
threshold of Theorem~\ref{thm:simplex-threshold}.

\begin{proposition}\label{prop:chain}
Let \(K=K[229/500,1]\) be the body of Theorem~\ref{th:endpoint}. There are
width-one bodies \(L,L_5,L_4\) invariant under \(S_5,A_5,A_4\),
respectively, with
\[
 m_{S_5}\le V(K)<V(L_4)<V(L_5)<V(L)<0.2218351131 .
\]
The last two descents can have arbitrarily small nonzero amplitudes.
\end{proposition}
\begin{proof}
Mix \(K\) with a sufficiently small positive fraction of the ball
of radius \(1/2\) to obtain \(L\). By Theorem~\ref{th:endpoint},
\(V(K)<0.2218351131<\pi^2/32\), the last number being the ball volume.
Brunn--Minkowski gives \(V(L)>V(K)\), and continuity gives
\(V(L)<0.2218351131\) for a sufficiently small fraction. The new support has a uniform positive curvature
margin at both ends. In a small cap disjoint from its other
permutation and antipodal images, take a nonzero smooth bump.
Copy it with the sign of the permutation and extend by oddness.
A small nonzero multiple added to the support of \(L\) gives \(L_5\).
For the next change use a bump on a second such orbit, extend it
by \(A_4\) and oddness, and subtract its \(A_5\) average. Add a small
nonzero multiple to \(h_{L_5}\) to obtain \(L_4\). Both supports
satisfy the curvature inequalities. Taking the two group averages
in reverse order restores the preceding supports. Neither difference
is linear, since it vanishes on an open set but is nonzero.
The equality condition in Brunn--Minkowski gives both strict
descents. Continuity keeps both volumes above \(V(K)\).
The same argument starting at \(K(64/125)\) of
Proposition~\ref{prop:plane-cut} gives the same chain with upper
threshold \(0.2218352579\).
\end{proof}

For an \(A_5\)-invariant support \(h\) write
\(w=(h-h\circ\tau)/2\) for any odd permutation \(\tau\).
Theorem~\ref{thm:local} proves \(V(h)\ge m_{S_5}+\gamma\|w\|_\infty\)
under a smallness and shape condition on \(w\). It applies in
particular to any fixed nonzero smooth odd alternating direction
at sufficiently small nonzero amplitudes. No extra regularity is required of the
$S_5$-invariant part $h-w$.
Proposition~\ref{prop:chain} shows why an explicit decrease from
a prescribed symmetric body is consistent with this conclusion.

\subsection{The cost of prescribing ten arcs}\label{sec:arcs}
Write \(P\) for orthogonal projection to \(H_4\) and set
\[
 \mathcal Q=\{q\in\R^5:q_i\ge0,\ |q|=1,\ \#\operatorname{supp}q\le2\},
 \qquad E=\{Pq/\sqrt2:q\in\mathcal Q\}.
\]
The set \(E\) consists of ten arcs including the five simplex vertices.
Write \(m_G(E)\) when containment of \(E\) is required, and \(b_1\)
for the minimum under this containment alone. In a chamber with
two positive coordinates indexed by \(I\) and three negative ones
indexed by \(N\), put
\[
 W_{I,j}=\{u\text{ in the chamber}:-u_j>\max_{i\in I}u_i\},
 \quad j\in N,\qquad \Omega_{I,j}=W_{I,j}\cup(-W_{I,j}).
\]

\begin{theorem}\label{thm:patch}
On any one pair \(\Omega=\Omega_{I,j}\) consider the restrictions
\(b\) of supports of width-one completions of \(E\). Set
\[
 c(b)=V(U)+\frac{30}{4}\int_\Omega
       (b\det Q_b-h_0\det Q_{h_0})\,\dd\sigma ,
 \qquad U=U_4^{(1)},\quad h_0=h_U .
\]
The minimum of \(c\) is \(b_1\). Let \(b_D,b_4\) be its minima
requiring invariance under simultaneous or independent exchanges,
respectively, of the two indices in \(I\) and the two in
\(N\setminus\{j\}\). Then
\[
 m_{A_4}(E)=\tfrac45 b_1+\tfrac15 b_D,\qquad
 m_{A_5}(E)=b_D,\qquad m_{S_5}(E)=b_4,
\]
\[
              0.2218346549<b_1\le b_D\le b_4<0.2218351131 .
\]
\end{theorem}
In particular
\[
 \tfrac54\big(m_{A_5}(E)-m_{A_4}(E)\big)
       +m_{S_5}(E)-m_{A_5}(E)<4.582\cdot10^{-7}.
\]
The lower bound \(0.2218346549\) uses all ten arcs. A regular
simplex of contacts by itself does not supply this hypothesis.
Appendix~\ref{app:arcs} proves the theorem.

\subsection{A different overgroup of the tetrahedral rotations}
Use orthonormal coordinates \((x,y,z,t)\) with the last direction
along the pole fixed by \(A_4\). Choose the horizontal frame so that
the other four vertex projections point along the sign vectors
of positive sign product. Put \(d=\E_u[(h-1/2)\sqrt{192}\,xyz]\).
Proposition~\ref{prop:tetra} gives
\(V>0.221964-11.395\,d^2\) under \(A_4\). In particular
\(|d|>0.0033\) at every \(A_4\) minimum. The horizontal octahedral
rotation group \(O\), fixing the last axis pointwise, contains
\(A_4\) and a quarter-turn reversing the cubic \(xyz\). Hence
\[
              m_{A_4}\le m_{A_5}\le m_{S_5}<0.2218351131<0.221964<m_O .
\]
Here \(O\) and \(A_5\) are different overgroups of \(A_4\).
The comparison with \(O\) leaves the step to \(A_5\) undecided.

\section{Symmetric selections by distance conflicts}\label{sec:choice}

The wall criterion makes a single choice of chamber. We give a
comparison that allows different choices on different subsets.
Write \(|F|\) for four-dimensional measure in this section.

\subsection{The two sides of a conflict}
Take an \(A_5\)-invariant body \(K_0\) of width one and write
\(K_1=\tau K_0\) for any odd permutation \(\tau\).
Set
\[
 J=K_0\cap K_1,\qquad D_i=K_i\setminus J,\qquad
 Z=\mathcal B(J)\setminus(K_0\cup K_1).
\]
The two circumcenters are zero by transitivity. Thus \(J\) contains a
ball by \eqref{eq:balls}. Join points of \(D_0\cup D_1\) if their
distance exceeds one. All edges go between the two sides.
Each point has a neighbor since \(K_i=\mathcal B(K_i)\).
Each component under finite paths is relatively open, since a
strict neighbor persists in a neighborhood on the same side.
There are at most countably many such components, all Borel sets.

A tied point in either body belongs to both, since an odd
transposition fixes it. On each component \(C\) the parity \(s_C^0\)
of the permutation sorting the coordinates is constant. Indeed if
the parities at the ends of an edge differed, rearranging the second
point into reverse order relative to the first would use an odd
permutation, since reversal in five letters is even. This would
put both points into the same body without decreasing their distance,
a contradiction.

Choose signs \(s_C\) satisfying \(s_{gC}=\operatorname{sgn}(g)s_C\).
The reference parities give one such choice. Form \(F_s\) from \(J\)
and the pieces \(C\cap D_0\) when \(s_C=+1\) and \(C\cap D_1\)
when \(s_C=-1\). This is an \(S_5\)-invariant compact set of
diameter at most one. Indeed any conflict would be inside one
component and the omitted pieces are relatively open away from \(J\).
By Lemma~\ref{lem:completion} a symmetric width-one completion lies
between \(F_s\) and \(\mathcal B(F_s)\).

\begin{proposition}\label{prop:choice}
For \(z\in Z\) all its neighbors in \(K_i\) lie in a single
component \(C_i(z)\). Let \(i(C)\) index the orbit of \(C\) under
\(S_5\), and put \(s_C=s_C^0t_{i(C)}\) for independent signs \(t_j\).
Write \(v_j^\pm\) for the contribution of orbit \(j\) to \(|F_s|\)
when \(t_j=\pm1\). Then
\begin{align}
 m_{S_5}-V(K_0)
 &\le \min_s\big\{|\mathcal B(F_s)|-V(K_0)\big\} , \notag\\
 |\mathcal B(F_s)|-V(K_0)
 &=\tfrac12\sum_j t_j(v_j^+-v_j^-)
   +\int_Z {\bf1}_{\{s_{C_0(z)}=-1,\ s_{C_1(z)}=+1\}}\,\dd z .
 \label{eq:choice}
\end{align}
Minimization on the right is a directed cut problem with nonnegative
edge weights and two fixed terminals, up to an additive constant.
\end{proposition}

\begin{proof}
For each \(z\in Z\), \(R_i(z)=\{y\in K_i:|z-y|>1\}\) is nonempty
by \eqref{eq:body-dual} and lies in \(D_i\). To prove connectedness,
write \(h_i=h_{K_i}\). The set of separating unit directions
\(u\cdot z>h_i(u)\) is connected by normalized positive interpolation.
Its continuous image under \(u\mapsto X_{h_i}(-u)\) lies in \(R_i(z)\)
by width. Each \(y\in R_i(z)\) joins this image by a segment
in \(R_i(z)\). Indeed \(u=(z-y)/|z-y|\) satisfies
\(h_i(u)\le1+u\cdot y<u\cdot z\), and both endpoints lie strictly
below \(u\cdot z-1\) in direction \(u\). Connectedness and relative
openness of the components give \(C_i(z)\). Each label is locally
constant on \(Z\) because a strict conflict persists.

Every omitted point in \(D_i\) conflicts with a retained point.
Thus \(\mathcal B(F_s)\setminus F_s\) is exactly the set counted by
the integral. The identity \(|F_s|+|F_{-s}|=2V(K_0)\) gives the
linear term. For a pair of components of opposite reference parities,
one neighbor has parity different from the order reversing a fixed
sorting of \(z\). Applying this order to the neighbor by an odd
permutation cannot decrease its distance from \(z\), so the new point
belongs to the other neighbor's component. The two components
therefore lie in the same orbit, and the cost depends on one sign.
For equal reference parities the cost is a nonnegative weight
charged for one specified ordered pair of opposite signs. This is
the directed edge cost from a minus to a plus vertex, reversing
the edge if required. For one-sign terms subtract the lesser cost
and use an edge to a fixed terminal for the difference.
The total absolute bounds are summable, so the objective is continuous
on the compact sign product. A finite truncation has error at most the
sum of omitted bounds.
\end{proof}

A nonpositive right-hand side gives a symmetric competitor of volume
at most \(V(K_0)\). At a minimizing \(K_0\) this would prove equality
of the two minima. A positive value gives no converse, since
\(\mathcal B(F_s)\) can be larger than a completion.

\subsection{An example requiring separate choices}\label{sec:example}
Choose two disjoint orbits of small caps at generic normals away
from all walls, together with their distinct antipodal orbits.
Take smooth nonzero \(S_5\)-invariant odd functions \(f_i\) supported
in the two respective families. Use sufficiently small multiples
so the supports \(1/2+f_i\) have a strict curvature margin and the
support points in each cap retain the strict coordinate order of the
normal. By strict Brunn--Minkowski applied to each body and its
negative, both have smaller volume than the ball. By continuity
choose the multiples to give the same positive saving \(\delta\).
The body \(L\) using both functions saves \(2\delta\) by
\eqref{eq:support-integrals} and disjointness.

On normals of even sorting parity use \(1/2+f_1\), and on the other
normals \(1/2+f_2\), giving a smooth width-one support since reversal
is even. Choose a third disjoint orbit around a point with just one
tie, whose antipode is outside that permutation orbit. On a small cap
there multiply the difference of the tied coordinates by a smooth
radial cutoff equal to one near the center. Extend by even
permutations and oddness to obtain a smooth alternating profile \(w\).
Add \(tw\) to the support for sufficiently small nonzero \(t\) and
call the body \(K_0\).

Both selections with all \(t_j\) equal have volume \(V(K_0)\).
Indeed each copies one physical chamber parity across both. Conical
volumes are obtained by restricting the support integral to normals
with support points in the cone, by the divergence theorem since
the cone walls contribute zero. Thus each replicated interior
saving is \(\delta\). The ball with the wall perturbation alone is
invariant under a transposition followed by negation, which exchanges
the two sorting parities. Hence the wall contribution is equal
on the two sides.

Both of these selections require a strict volume increase on
completion. At the chosen wall normal \(q\), put \(x=X_{h_{K_0}}(q)\)
and \(y=x-q\). For the wall reflection \(\tau\), \(|x-\tau y|>1\)
since \(x,y\) have the same nonzero transverse component. They
belong to opposite selections. Each point and its distinct reflection
belong to one supporting plane of its selection, since both bodies
have the same support there. This contradicts uniqueness of support
points at width one. A proper compact subset of a convex body misses
positive volume.

Now choose both interior savings and either parity on the third
orbit. These choices are independent. For small amplitudes directions
of radial differences lie in slightly enlarged, disjoint, antipodally
closed cap families, by uniform closeness of the support points to
\(u/2\) and the unchanged ball elsewhere. Different families cannot
conflict, by their positive angular separation from antipodality
and uniform closeness to radius \(1/2\). Thus this is an allowed
selection. It converges to \(L\) in Hausdorff distance as \(t\to0\)
by radial convergence. The outer sets converge to \(L\) as well,
since any limit point belongs to \(\mathcal B(L)=L\) and the
selections are contained in the outer sets. Consequently
\eqref{eq:choice} is strictly negative for small nonzero \(t\),
with limiting value \(-\delta\).

\section{Comparing the two subgroup chains}\label{sec:joint}

The permutation representation on \(H_4\) gives two chains
\[
  \{e\}<C_2<V_4<A_4<A_5<S_5,\qquad
  \{e\}<C_5<D_5<A_5<S_5 .
\]
Here \(V_4\) is the Klein four-group of double transpositions
fixing 5, together with the identity. Take
\(s=(12)(34)\), \(r=(5\,1\,3\,4\,2)\), \(C_2=\langle s\rangle\)
and \(C_5=\langle r\rangle\). Since \(srs=r^{-1}\), the group
\(D_5=\langle r,s\rangle\) has order ten and contains the same
\(C_2\). In contrast the group \(O\) in Section~\ref{sec:symmetry-outlook}
has order 24 and preserves orientation. Inclusion in the simplex group
would imply inclusion in \(A_5\), which is impossible by the orders.

\subsection{Two comparisons without prescribed arcs}

For the permutation action, averaging over a subgroup projects onto
its fixed space \cite{fulton-harris,james-liebeck}. We keep the
coefficients of individual permutations so that the identities
apply to support functions without choosing irreducible components.

Let \(P_H h(u)=|H|^{-1}\sum_{g\in H}h(g^{-1}u)\).
For a support function this is the support of the Minkowski average
\cite[Theorem~2.4.1]{martini}, also denoted \(P_H K\). In this
section \(P=P_{A_5}\) denotes group averaging on bodies or supports.
The coordinate projection in Section~\ref{sec:arcs} acts on vectors.
Denote by \(C,D,A\) the means of \(P_H\) over all six cyclic
subgroups of order five, all six dihedral subgroups of order ten,
and all five vertex stabilizers in \(A_5\), respectively.

\begin{lemma}\label{lem:joint-identity}
The following identity holds in the real group algebra of \(A_5\).
\[
                   3C+2D+4A=I+8P .
\]
\end{lemma}
\begin{proof}
The coefficients of a single element of each type are
\[
\begin{array}{lrrrr}
\toprule
\text{Type}&\text{Number}& C&D&A\\
\midrule
\text{Identity}&1&1/5&1/10&1/12\\
\text{Two transpositions}&15&0&1/30&1/60\\
\text{Three-cycle}&20&0&0&2/60\\
\text{Five-cycle}&24&1/30&1/60&0\\
\bottomrule
\end{array}
\]
A five-cycle generates a unique cyclic subgroup and belongs to its
normalizer of order ten. Each double transposition is in two such
normalizers, by conjugacy and the count \(6\cdot5=2\cdot15\).
The last column counts fixed labels, divided by 60. The indicated
linear combination has coefficient \(8/60\) off the identity and
\(1+8/60\) at it.
\end{proof}

For mixed volumes use square brackets to record multiplicities.
We use the volume polynomial, the mixed area formula and the
Aleksandrov--Fenchel inequality in
\cite[Theorems~5.1.7 and~7.3.1]{schneider}.

\begin{theorem}\label{thm:two-averages}
For every width-one body \(Y\) the following inequalities hold.
\begin{align}
 \left(\frac{3m_{C_5}^{1/4}+2m_{D_5}^{1/4}+4m_{A_4}^{1/4}}9\right)^4
 &\le V\left(\frac{Y+8PY}{9}\right)
 \le\frac{V(Y)+6560V(PY)}{6561}, \label{eq:joint-comparison}\\
 \min_{1\ne g\in V_4} V\left(\frac{Y+gY}{2}\right)
 &\le\frac{V(Y)+80V(P_{V_4}Y)}{81}.\label{eq:klein-comparison}
\end{align}
\end{theorem}
\begin{proof}
Put \(Z=P_HY\) and \(M_j=V(Z[4-j],Y[j])\).
Averaging in the last slot gives \(M_1=M_0\).
Since \(M_j>0\) and the sequence is log-concave,
\(M_0=M_1\ge M_2\ge M_3\ge M_4\). It follows that
\[
 V(Z)-V((1-t)Z+tY)
 =\sum_{j=2}^4\binom4j(1-t)^{4-j}t^j(M_0-M_j)
 \ge t^4[V(Z)-V(Y)] .
\]
For \(H=A_5\) take \(t=1/9\).
Lemma~\ref{lem:joint-identity} expresses the interpolant as a convex
combination of subgroup averages. Apply Brunn--Minkowski and use
conjugacy within each family. For \(H=V_4\) take \(t=1/3\).
The resulting body is the mean of the three bodies on the left
of \eqref{eq:klein-comparison}.
\end{proof}

For example, if \(V(Y)+6560V(PY)<6561m_{S_5}\), then
\(\min(m_{A_4},m_{C_5})<m_{S_5}\), since \(m_{C_5}\le m_{D_5}\).
A decrease in \(V(Y)\) alone need not satisfy this test.

\subsection{Directions at a group minimum}\label{sec:directions}

For width-one bodies \(X,Y\), write
\[
 D_X(Y)=\left.\frac{\dd}{\dd t}V((1-t)X+tY)\right|_{t=0}
       =4[V(X[3],Y)-V(X)]=\int_{\sph}(h_Y-h_X)\,\dd S_X ,
\]
where \(S_X\) is the surface area measure of \(X\).
If \(X\) attains \(m_G\), invariance of \(S_X\) gives
\(D_X(Y)=D_X(P_GY)\). The latter is nonnegative since the segment
to \(P_GY\) stays in the class. Thus the first variation is nonnegative
even when \(Y\) has no prescribed symmetry.

\begin{proposition}\label{prop:early}
Suppose \(X\) attains \(m_G=m\) for \(G=A_5\) or \(S_5\), and \(Y\)
is a width-one body that is not a translate of \(X\).
Put \(X_t=(1-t)X+tY\).
\begin{enumerate}
\item If \(m_{C_2}=m\), then \(V(X_t)>m\) for \(0<t\le1/487\).
\item If \(m_{A_4}=m_{C_5}=m\), then \(V(X_t)>m\)
for \(0<t\le1/40000\).
\end{enumerate}
In particular the existence of such a \(Y\) with \(D_X(Y)=0\) implies
\[
 m_{C_2}<m_G,\qquad \min(m_{A_4},m_{C_5})<m_G.
\]
\end{proposition}

\begin{proof}
In the first case put \((Z,N)=(P_{V_4}Y,81)\) and in the second
put \((Z,N)=(PY,6561)\). In either case Theorem~\ref{thm:two-averages}
gives \(V(Y)\ge Nm-(N-1)V(Z)\).
Let \(d=D_X(Y)\) and \(L=1+d/(4m)\).
The tangent inequality for the concave fourth root of volume and
\(D_X(Z)=d\) give \(V(Z)\le mL^4\).
The surface area of a width-one body is at most \(\pi^2/4\)
by Cauchy's projection formula and the isodiametric inequality
in each three-dimensional projection. Translating \(Y\) to its
circumcenter now gives
\[
 1\le L=\frac{\int h_Y\,\dd S_X}{4m}
 \le\frac{\sqrt{2/5}\,\pi^2}{16m}<2 .
\]
Here we used Theorem~\ref{thm:main}.

Put \(h_j=mL^j-V(X[4-j],Y[j])\).
Log-concavity of the mixed volumes gives \(h_j\ge Lh_{j-1}\ge0\)
for \(j\ge2\), with \(h_0=h_1=0\). Thus
\[
 h_4\le Nm(L^4-1),\qquad
 m(1+(L-1)t)^4-V(X_t)
 =\sum_{j=2}^4\binom4j(1-t)^{4-j}t^jh_j\le6t^2h_4 .
\]
If \(d=0\), all four coefficients vanish and volume is constant
on the segment. The Brunn--Minkowski equality case
\cite[Theorem~7.1.1]{schneider} and equal widths force a translation.
Otherwise \(V(X_t)\ge m+td-6t^2h_4\).
For \(0<d\le0.00025\) one has \(L<1.00031\), hence
\(6h_4\le6N(1.00031)^3d\), less than \(487d\) and \(40000d\)
in the two cases respectively. For \(d>0.00025\) use
\(m-V(Y)<0.2218351131-0.2065535482<0.01529\)
and \(m(L^4-1)\le15d/4\) to get
\[
                 6h_4<6(15/4+0.01529/0.00025)d<487d .
\]
This proves both assertions and the zero derivative criterion.
\end{proof}

The interval in the proposition is measured as a fraction of a
feasible segment. No uniform Hausdorff neighborhood is asserted.
For a minimum in the relative interior of a segment between two
non-translation-equivalent bodies, the two endpoint derivatives are
nonnegative with weighted sum zero. Such a decomposition would
therefore suffice. Theorem~\ref{thm:strict-global} rules this out at
an $S_5$ minimum, even for nonsymmetric endpoints. Thus the zero
derivative test in Proposition~\ref{prop:early} can only be relevant
here at an $A_5$ minimum without full symmetry.

\subsection{All subgroups with the ten arcs prescribed}\label{sec:subgroups-E}

The formula of Appendix~\ref{app:arcs} admits a direct count for
every \(G\le S_5\). In its notation let \(b_+\) and \(b_-\) denote
the two local minima obtained by imposing only the exchange in \(I\)
or only the exchange in \(N\setminus\{j\}\), respectively.
Let \(s,d,p\) count transpositions in \(G\), double transpositions
in \(G\), and unordered pairs of disjoint transpositions both in \(G\).
Then
\begin{align*}
 30m_G(E)={}&(30-6s-2d+4p)b_1+
           (3s-2p)(b_++b_-)\\
           &+2(d-p)b_D+2p b_4 .
\end{align*}
Indeed a transposition acts as the specified exchange in each of
three patches of either role. A double transposition fixes two
patches, corresponding to the two assignments of its two pairs.
Each disjoint pair of transpositions gives two full stabilizers.
Removing these overlaps leaves the displayed counts. By the gluing
theorem the resulting choices of local minima are attained together.

For \(G\le A_5\) the formula becomes \(m_G(E)=b_1+d\alpha\),
where \(\alpha=(b_D-b_1)/15\). Write \(\gamma=b_4-b_D\).
The five successive increases along the first chain and the four
along the second are therefore
\[
 (\alpha,2\alpha,0,12\alpha,\gamma),\qquad
 (0,5\alpha,10\alpha,\gamma).
\]
In particular \(m_{V_4}(E)=m_{A_4}(E)\) and
\(m_{\{e\}}(E)=m_{C_5}(E)\).
Both parameters are nonnegative and \(15\alpha+\gamma<4.582\cdot10^{-7}\).
To see exactly what the containment assumption costs, write
\(\eta_G=m_G(E)-m_G\). Then
\[
 m_{S_5}-V_4^*=15\alpha+\gamma+\eta_{\{e\}}-\eta_{S_5},
 \qquad m_{A_4}-m_{V_4}=\eta_{V_4}-\eta_{A_4}.
\]

\subsection{Approximate containment of the arcs}\label{sec:approx-E}

\begin{proposition}\label{prop:near-arcs}
If \(K\) has width one and \(\varepsilon=\max_{x\in E}\operatorname{dist}(x,K)\),
there is a width-one body \(M\supset E\) with
\[
 d_H(K,M)\le q(\varepsilon)
       =\sqrt{(1+\varepsilon)^2-2/5}-\sqrt{3/5}.
\]
For a \(G\)-invariant \(K\), \(G\le S_5\), one can retain the symmetry,
so \(V(K)\ge m_G(E)-(\pi^2/4)q(\varepsilon)\).
\end{proposition}
\begin{proof}
For \(y=ru\in K\), \(|u|=1\), and \(x=au+z\in E\), \(z\perp u\),
we have \(|y-x|\le1+\varepsilon\) and \(|z|^2\le |x|^2\le2/5\).
Thus \(r\le a+\sqrt{(1+\varepsilon)^2-|z|^2}\).
The difference of the square root and \(\sqrt{1-|z|^2}\) is
nondecreasing in \(|z|\), so it is bounded by \(q(\varepsilon)\).
Since zero lies in each unit ball about \(E\), the map
\(T(ru)=(r-q(\varepsilon))_+u\), \(T(0)=0\), takes \(K\)
into all these balls. It is nonexpansive by the cosine rule.
Apply Lemma~\ref{lem:completion} to \(T(K)\cup E\), using the
trivial group when appropriate. The completion satisfies
\(h_M\ge h_K-q(\varepsilon)\). The opposite inequality follows by
oddness of the support difference. Integrating the first variation
along the segment from \(K\) to \(M\) proves the volume bound.
\end{proof}

Consequently, if \(V(K)\le0.22080\), then for every orthogonal map
\(R\) and every vector \(v\),
\[
   \max_{x\in E}\operatorname{dist}(Rx+v,K)>0.00032484 .
\]
This follows by applying the trivial-group bound in the transformed
coordinates and using \(b_1>0.2218346549\). In the \(A_4\) class the
same volume target requires \(|d|>0.0101069\) for the cubic coefficient
of Proposition~\ref{prop:tetra}.
At the relaxed target \(V(K)\le0.22081\) the corresponding necessary
bounds are \(0.00032170\) for the maximum distance and \(0.0100634\)
for \(\lvert d\rvert\), both strict.

\section{What an affine descent can reach}\label{sec:reach}

For three-dimensional variations under the width constraint see
\cite{anciaux-guilfoyle,bayen} on support functions and \cite{campi}
on volume minimization. Hynd studies continuous evolution
\cite{hynd-flow} and indecomposability under Minkowski averaging
\cite{hynd-extreme}.

A separate preprint contributed and curated by Andriy Prymak
\cite[Theorems~1.1 and~1.2]{meissner-local} gives quantitative strict local
minimality for each Meissner body $M$. For every three-dimensional
body $K$ of constant width one sufficiently close to $M$,
$\operatorname{vol}_3(K)-\operatorname{vol}_3(M)\ge c\,\delta(K,M)^{3/2}$
for some fixed $c>0$. Here $\delta$ is Hausdorff distance modulo rigid
motions. The exponent $3/2$ is sharp.

In four dimensions we ask which bodies are reachable from
\(U=U_4^{(1)}\) by affine descent. A step between width-one bodies
\(X,Y\) is descending if \(V((1-t)X+tY)\) decreases strictly on
\([0,1]\). The endpoint inequality alone allows an initial rise.
Strict concavity of the fourth root of volume for nonhomothetic bodies
\cite[Theorem~7.1.1]{schneider} gives the exact test \(D_X(Y)\le0\),
including zero, with \(Y\) not a translate of \(X\). Equal widths
exclude other positive homotheties.

Fix an \(S_5\)-invariant departure \(S_s=(1-s)U+sS_1\) with
\(D_U(S_1)<0\) and variable positive step length.
Examples follow from Corollary~\ref{cor:two-steps} and the deformations
in \cite[Section~4]{wang-descent-v2} and
\cite[Theorem~1.1 and Section~4]{wang-descent-v3}.
Let \(\mathcal R\) consist of endpoints of nonempty finite descending
chains from \(U\) with this first step. Later steps may break symmetry.
Set \(m_\downarrow(U)=\inf_{Y\in\mathcal R}V(Y)\).

\begin{lemma}\label{lem:prepend}
The choice of the initial departure does not restrict the endpoints.
Every nonempty finite descending chain from \(U\) can be replaced by
one starting with \(S_s\) and ending at the same body, with strictly
negative initial derivative at each step. Moreover \(\mathcal R\) is
relatively open in the space of width-one bodies.
\end{lemma}
\begin{proof}
Write the given chain as \(X_0=U,X_1,\ldots,X_r\), and let
\(Z_i=(X_i+X_{i+1})/2\). The derivative of the concave fourth root
at an interior point is at most the strictly negative secant slope
from the starting point. Thus \(D_{Z_i}(X_{i+1})<0\).
Replace \(Z_0\) by \(Z'_0=(1-\lambda)Z_0+\lambda S_1\) with
\(\lambda>0\) small. Affinity gives \(D_U(Z'_0)<0\).
Continuity preserves \(D_{Z'_0}(X_1)<0\) and gives
\(D_{S_s}(Z'_0)<0\) for small \(s>0\). Use \(U,S_s,Z'_0\)
and put \(Z'_i=Z_i\) for \(i\ge1\).
For \(1\le i<r\) choose \(Y_i\) on the open segment from
\(X_i\) to \(Z_i\), close enough to \(X_i\) that
\(D_{Z'_{i-1}}(Y_i)<0\). Also \(D_{Y_i}(Z_i)<0\).
Continue through these pairs and finally to \(X_r\).
For \(r=1\) go directly from \(Z'_0\) to \(X_1\).
The last strict derivative inequality survives perturbations of the
endpoint by joint continuity of mixed volumes, proving openness.
\end{proof}

\begin{corollary}\label{cor:two-steps}
The body \(K=K(64/125)\) in Proposition~\ref{prop:plane-cut} satisfies
\[
 D_U(K)<-1.49\cdot10^{-8},\qquad
 V_4^*\le m_\downarrow(U)\le V(K)<0.2218352579 .
\]
It can be reached in two descending steps, both preserving \(S_5\).
\end{corollary}
\begin{proof}
Appendix~\ref{app:cut-slope} proves the derivative estimate.
Thus \(D_{S_s}(K)<0\) for sufficiently small \(s>0\). Apply the
one-step test to \(U,S_s,K\).
\end{proof}

\subsection{From nonincreasing paths to finite strict chains}

\begin{theorem}\label{thm:path}
Let \(h:[0,1]\to C^1(\sph)\) be a continuous rectifiable path of
width-one supports starting at a body in \(\mathcal R\).
If \(V(h(s))\) is nonincreasing, then the endpoint itself belongs to
\(\mathcal R\).
\end{theorem}
\begin{proof}
Use the norm \(\|f\|_\infty+\|\nabla f\|_\infty\).
For supports \(h,k\) let \(f=k-h\), \(\delta=\|f\|_{C^1}\) and
\(\ell_h(f)=\int f\,\dd S_h\). We first claim that
\[
 |V(k)-V(h)-\ell_h(f)|\le 4\pi^2\delta^2 .
\]
For smooth supports the second derivative of \(V(h+sf)\) equals
\[
 \int_{\sph}\left[(\tr T_s)f^2-
          \ip{T_s\nabla f}{\nabla f}\right]\dd\sigma,\qquad
 T_s=\operatorname{cof} Q_{h+sf}.
\]
Indeed, by the mixed-volume first variation
\cite[Sections~12.1--12.2]{martini}, the first derivative is
\(\int f\det Q_{h+sf}\,\dd\sigma\). Differentiate this identity and
integrate by parts. The cofactor is divergence free by the Codazzi
identity used in Section~\ref{app:improved-lower}.
Both \(Q_{h+sf}\) and \(T_s\) lie between zero and the identity.
Taylor's integral remainder proves the claim. Joint smoothing on
the rotation group preserves width and converges in \(C^1\).
Continuity of the mixed volumes passes the estimate to the limit.

Let \(b=1/2\) denote the support of the ball \(B\) and
\(h^r=(1-r)h+rb\). Take \(h,k\) in this order on the path.
The first estimate gives \(\ell_h(f)\le4\pi^2\delta^2\).
The polynomial \(r\mapsto\ell_{h^r}(f)\) has degree at most three
and absolute value at most \((\pi^2/4)\delta\) on \([0,1]\).
Interpolation at four fixed nodes therefore gives a uniform constant
\(C\) with
\((1-r)\ell_{h^r}(f)\le C(\delta^2+r\delta)\).
Every point of the path has volume strictly below \(V(U)\le V(B)\).
Consequently
\[
 \ell_h(b-h)\ge4V(h)^{3/4}\big(V(B)^{1/4}-V(h)^{1/4}\big)>0 .
\]
By compactness and continuity there is \(c>0\) such that
\(\ell_{h^r}(b-k)\ge c\) for small \(r,\delta\), uniformly on the path.
For \(0\le r'\le r\) this yields
\[
 D_{h^r}(k^{r'})\le C(\delta^2+r\delta)-c(r-r').
\]

Choose successive partition values \(h_0,\ldots,h_N\), dropping
consecutive repetitions. If only one remains there is nothing to
prove. Put \(\delta_i=\|h_{i+1}-h_i\|_{C^1}\), take \(M>2C/c\)
and define backwards
\[
 r_N=0,\qquad r_i=(1+M\delta_i)r_{i+1}+M\delta_i^2.
\]
For path length \(L\), \(r_0\le M e^{ML} L\max_i\delta_i\)
tends to zero with the mesh. Since
\(\delta_i^2+r_i\delta_i=(1+M\delta_i)(r_i-r_{i+1})/M\),
all steps from \(h_i^{r_i}\) to \(h_{i+1}^{r_{i+1}}\) have strictly
negative initial derivatives for a sufficiently fine partition.
Lemma~\ref{lem:prepend} gives \(h_0^{r_0}\in\mathcal R\) and the last
point is exactly \(h_N\).
\end{proof}

It follows that the conjecture \(m_\downarrow(U)=V_4^*\) is unchanged
if after the prescribed first step one allows such paths with constant
volume portions. Conversely a finite chain gives a piecewise affine
path. In particular any translation or proper rotation of a reachable
endpoint is reachable, since the supports are \(C^{1,1}\) and a smooth
rigid motion yields a rectifiable \(C^1\) path. Finally, let \(Y\) be a
limit of recentered endpoints with volumes tending to \(m_\downarrow(U)\).
Then \(D_Y(Z)\ge0\) for every width-one \(Z\). Otherwise all sufficiently
close endpoints could be joined to \(Z\) by one more descending step
and \(V(Z)<V(Y)\), a contradiction. This is a necessary stationarity
condition, with no claim of global minimality.

Theorem~\ref{th:fan} gives a second two-step endpoint \(K_*\)
with \(m_\downarrow(U)\le V(K_*)<0.2218351650\).

\section{Questions left by the bounds}
The volume conjecture in \cite[Section~6]{wang-descent-v2} asks whether
\(V_4^*\ge0.22\). Theorem~\ref{thm:simplex-threshold} settles this
inequality under rotational simplex symmetry. In the unrestricted
problem, even \(V_4^*>0.207\) would require a further estimate in
the radius interval of Theorem~\ref{thm:main}. The other conjecture
asks whether successive feasible affine descents starting with the
specified symmetric descent from \(U_4^{(1)}\) can approach the
unrestricted minimum. A smaller explicit endpoint alone does not give
a minimizing sequence.

To prove \(m_{A_4}<m_{A_5}\), an \(A_4\)-invariant example of
volume below \(0.22000181\) would suffice by the first bound in
Section~\ref{sec:main-proofs}.
Theorem~\ref{thm:simplex-threshold} raises the sufficient target to
\(V\le0.22081\). An example meeting this target with no symmetry
requirement would already yield \(V_4^*<m_{A_5}\). Appendix~\ref{app:height} gives
a family allowing three independent height functions on a fixed
projection, without a volume comparison at this target. For \(A_5\le S_5\) equality would
follow if the right-hand minimum in Proposition~\ref{prop:choice}
vanished for one \(A_5\) minimizer. Equivalently, equality asks
for one such minimizer with zero reflected overlap
(Proposition~\ref{prop:overlap}). The arcs in Theorem~\ref{thm:patch}
are an extra constraint. It remains open whether some minimizer
for \(m_{A_5}\) contains all ten arcs \(E\), and whether
\(m_{A_5}(E)=m_{S_5}(E)\).

\appendix

\section{Volume certificates under simplex symmetry}
\label{app:simplex-threshold}

We use the action and minima defined in Section~\ref{sec:main-results}.

\subsection{Radial bounds near enclosing-ball contacts}
\label{mid:profiles}

Near a circumcontact the radial distance is large, while the unit ball
centred there forces a small radius on the opposite side. Both effects
can sharpen the integrated tangent bound.

Take \(0<L\le R\le\sqrt W\), \(W\le2/5\), \(L+\sqrt W>1\) and \(c=1-W\). Set
\[
 F_c(t)=\frac{2t}{c+\sqrt t},\qquad
 T_z(t)=F_c(z)+F_c'(z)(t-z),\qquad G_z(t)=T_z(t)-F_c(t).
\]
Here \(z>0\) is the tangent parameter. In dimension four, \(t=\rho^4\).
Since \(F_c\) is concave, \(G_z\ge0\). Its derivative \(F_c'(z)-F_c'(t)\)
is nonpositive below \(z\) and nonnegative above \(z\).

\subsubsection{Upper and lower radial bounds on opposite caps}

We adapt the two-ball argument of Hyra \cite{hyra} and Jiang
\cite[Section~6.2]{jiang} to dimension four.
For \(v=v_i\) and \(\theta=\angle(u,v)\in[0,\pi/2)\), set
\[
 d=\frac{1-W-L^2}{L},\qquad \gamma=\sqrt{4W-d^2}.
\]
Our assumptions give \(0<d<2\sqrt W\), hence \(\gamma>0\).
The contact segment from the origin to \(a_i\) contains \(Lv\in K\).
For \(0\le s\le L\), set
\(\mu=(s/L)(\cos\theta-d\sin\theta/\gamma)\).
We use this expression only when
\(\cos\theta\ge(d/\gamma)\sin\theta\), so \(0\le\mu\le1\).
For every \(y\in K\), expand the square and use
\(|y|^2\le W\) and \(|Lv-y|^2\le1\) to obtain
\begin{align*}
 |su-y|^2
 &= (1-\mu)|y|^2+\mu|Lv-y|^2+s^2-\mu L^2
       +2(\mu Lv-su)\cdot y\\
 &\le W+s^2+\mu Ld+2\sqrt W\,|\mu Lv-su|\\
 &= W+s^2+s(d\cos\theta+\gamma\sin\theta).
\end{align*}
For the last equality, the components of \(\mu Lv-su\) along \(v\) and
perpendicular to \(v\) have lengths \(sd\sin\theta/\gamma\) and
\(s\sin\theta\), respectively, and \(d^2+\gamma^2=4W\).
The unit-ball intersection identity \eqref{eq:body-dual} puts \(su\) in
\(K\) whenever the last upper bound is at most one.

In the opposite direction, \(-\rho(-u)u\in B(Lv,1)\) gives
\(\rho(-u)^2+2L\cos\theta\,\rho(-u)+L^2\le1\).
The positive root decreases as a function of \(\cos\theta\). Consequently,
on an annulus \(0\le b_0\le\sin\theta\le b_1<1\) with
\(4W(1-b_1^2)\ge d^2\), the two profiles satisfy
\begin{equation}
 \begin{aligned}
 H&=d\sqrt{1-b_0^2}+\gamma b_1,&
 \rho(u)&\ge r_+:=\min\left\{L,\frac{\sqrt{H^2+4c}-H}{2}\right\},\\
 &&\rho(-u)&\le r_-:=\sqrt{1-L^2b_1^2}-L\sqrt{1-b_1^2}.
 \end{aligned}
 \label{mid:profiles-bounds}
\end{equation}
Squaring the angular restriction at the outer edge gives \(4W(1-b_1^2)\ge d^2\).

Score the positive annulus only if \(r_+^4>z\), using \(G_z(r_+^4)\).
Score the negative annulus only if \(r_-^4<z\), using \(G_z(r_-^4)\).
Monotonicity of \(G_z\) gives a lower bound throughout each scored annulus.
The scored positive and negative regions cannot meet, since they force
opposite strict inequalities for \(t\) relative to \(z\). Thus there is no
double counting when both contributions are added.
On \(S^3\), the total probability mass of the five annuli of
either sign, disjoint within each sign, is bounded by
\[
 \frac{10}{\pi}\int_{b_0}^{b_1}\frac{b^2}{\sqrt{1-b^2}}\dd b
 \ \ge\ \frac{10(b_1^3-b_0^3)}{3\pi\sqrt{1-b_0^2}} .
\]
This is the weight used in the certificate.

\subsection{Joint harmonic estimates for small circumradii}
\label{app:simplex-small}

Write $h=1/2+f$ and $Q_f=\nabla^2 f+fI$. In this subsection
$\mathbb E$ is the spherical probability average. By
Section~\ref{sec:surface}, the eigenvalues of $Q_f$ lie in $[-1/2,1/2]$,
so $\|Q_f\|_{\rm op}\le1/2$ and $\mathbb E\|Q_f\|_F^2\le3/4$.
With $\mathcal E=\mathbb E(|\nabla f|^2-3f^2)$, the area identity
\eqref{eq:area-energy} gives $S/\omega=1/8-\mathcal E/2$.

Let $e_i$ be the elementary symmetric polynomial of degree $i$ in the
five coordinates. The $S_5$-invariant polynomials on $H_4$ form a
polynomial algebra on $e_2,e_3,e_4,e_5$, since $e_1=0$ there
\cite[Chapter~3]{humphreys}. Taking the half-sum and half-difference
with the image under an odd permutation splits an $A_5$-invariant
polynomial into symmetric and alternating parts. An alternating
polynomial vanishes on every wall $x_i=x_j$ and is therefore the
degree-ten Vandermonde \(\prod_{i<j}(x_i-x_j)\) times a symmetric
polynomial.

For homogeneous polynomials of degree $j$ on $H_4$, the Fischer
decomposition splits the space into the harmonic polynomials of
degree $j$ and $r^2$ times the homogeneous polynomials of degree $j-2$,
where $r=|x|$ \cite[Proposition~5.5]{axler-hft}. This decomposition
commutes with the orthogonal group action. Since $e_2=-r^2/2$ on $H_4$,
the generating series for the dimensions of the symmetric harmonic
spaces is \(1/((1-t^3)(1-t^4)(1-t^5))\), with each coefficient of
\(t^j\) giving the dimension in degree \(j\). For the alternating
spaces the series has the additional factor \(t^{10}\), so the
first odd degree present is \(13\). Thus in each of degrees
\(3,5,7\) the \(A_5\)- and \(S_5\)-invariant spherical harmonics
span the same one-dimensional space.
We use the following basis polynomials
\[
 P_3=p_3,\qquad P_5=p_5-\tfrac45 r^2p_3,\qquad
 P_7=p_3p_4-\tfrac67 r^2P_5-\tfrac12 r^4P_3,
 \qquad p_i=\sum_{k=1}^5 x_k^i.
\]
Restrict $P_j$ to the unit sphere in $H_4$ before applying $Q$.
The squared curvature norms $N_j=\mathbb E\|Q_{P_j}\|_F^2$
are $63/5$, $68/125$ and $2511/2450$, respectively. They follow from
\eqref{eq:harmonic-energy} and the spherical polynomial moments
evaluated in \nolinkurl{joint357_basis_exact.py}.
The matrices $B_j=Q_{P_j}/\sqrt{N_j}$ are orthonormal with respect to
the averaged Frobenius inner product
$\mathbb E\langle A,B\rangle_F=\mathbb E\tr(A^{\mathsf T}B)$.
Let $z_j=\mathbb E\langle Q_f,B_j\rangle_F$ be the corresponding
coefficients. On degree $j$, the ratio of harmonic energy to the
squared curvature norm is $1/(j(j+2)-1)$ by
\eqref{eq:harmonic-energy}. Degree one contributes zero to both.
For the remaining odd degrees $j\ge9$ the ratio is at most $1/98$.
The weights $w_j=1/(j(j+2)-1)-1/98$ account for the excess over
that ratio in degrees \(3,5,7\). Hence
\[
 \mathcal E\le\frac{3}{392}+\sum_{j=3,5,7}w_jz_j^2,\qquad
 \left(\sum_jw_jz_j^2\right)^{1/2}
 \le \tfrac12\max_{|v|=1}\mathbb E\left\|\sum_jv_j\sqrt{w_j}B_j\right\|_* .
\]
For the second inequality, \(v=(v_3,v_5,v_7)\) ranges over the
unit sphere in the Euclidean coefficient space. Taking the maximum
over \(v\) gives the weighted Euclidean norm on the left. For each
\(v\), apply the trace--operator norm inequality pointwise with
\(\|Q_f\|_{\rm op}\le1/2\) \cite[Chapter~1]{watrous}.
Set $C_j=r_j Q_{P_j}$, where
$(r_3,r_5,r_7)=(0.27883,0.75162,0.30414)$.
The rational comparisons $r_j^2N_j\ge16w_j$ allow the integrand in
the last display to be written as $\tfrac14\|\sum v'_j C_j\|_*$ with $|v'|\le1$.
The finite computation in \nolinkurl{joint357_degree5_certificate.py}
gives
\begin{equation}\label{eq:joint357}
  \max_{|v|=1}\mathbb E\left\|\sum_j v_j C_j\right\|_*\le1.55,
  \qquad
  \frac{S}{2\pi^2}\ge
  \frac18-\frac12\left(\frac3{392}+\frac{1.55^2}{64}\right)
  =\frac{256911}{2508800}.
\end{equation}

To verify the numerical inequality, express the three matrices in a
tangent frame on $\sph$. On identifying \(\R^4\) with the quaternions,
one such orthonormal frame at a unit quaternion \(q\) is \(qi,qj,qk\),
where \(i,j,k\) are the imaginary units \cite{mebius}. Interpolate
\(\sqrt s\) with a degree-five polynomial matching the value and first
derivative at \((11/50)^2,(61/100)^2,(41/50)^2\). The Hermite
remainder is the sixth derivative of \(\sqrt s\), at an intermediate
point, times a nonnegative product divided by \(6!\). Its sign and
continuity at zero show that the polynomial bounds \(\sqrt s\) from
above. Apply it to \(s=\lambda^2\) for each eigenvalue \(\lambda\);
the sum bounds the trace norm by a linear combination of the traces
of even matrix powers of orders at most ten.

Their spherical restrictions have ambient degree at most seventy.
The integration uses two planar polar coordinates on \(\sph\),
with radii \(\sqrt{s}\) and \(\sqrt{1-s}\). Two equally spaced rules
of eighty angles integrate the angular modes exactly. The angular
average is a polynomial of degree at most thirty-five in \(s\),
which is uniform on \([0,1]\) under spherical probability measure.
An eighteen-point Gauss--Legendre rule therefore integrates it
exactly in real arithmetic \cite[Section~3.5(v)]{nist-handbook}.
The verifier encloses the nodes, weights and angular values in
outward intervals. It homogenizes the resulting bound to degree ten
in $v$ and checks rational Bernstein coefficients on the three charts
obtained by scaling a largest-magnitude coordinate to one.
The even trace powers agree at antipodal nodes, so the code evaluates
only \(40\times80\) angular pairs per radius. The integration frame
and derivation are given in \nolinkurl{anc/harmonics.json}.

For $R\le0.583$, apply the radial area-to-volume inequality of
Section~\ref{sec:conversion} with \eqref{eq:joint357}. The direct
comparison in \nolinkurl{simplex_bridge.py} yields $V>0.22000181$.
For $0.583\le R\le0.584$ we add the two radial cap deficits. A five-cycle
orbit of any unit circumcontact has zero sum and at most two distinct
pairwise inner products $t_1,t_2$, satisfying $t_1+t_2=-1/2$.
The diameter bound gives $t_i\ge1-1/(2R^2)$, hence
$t_i\le 1/(2R^2)-3/2<(\sqrt5-1)/4$ in this radius interval.
Since \(1-2(0.58)^2>(\sqrt5-1)/4\), the five caps of angular radius
\(\arcsin(0.58)\) are disjoint, as are their antipodes. Appendix~\ref{mid:profiles}
gives the radial lower bounds near the contacts, the upper bounds near
their antipodes and the common shell weights. Monotonicity of \(G_z\)
on either side of \(z\) bounds the deficit on each shell. In overlapping
caps only one side contributes a positive lower bound.

In the bridge calculation use \(b_j=j/1000\), \(0\le j\le580\),
and \(z=0.0442\). Here \(L=0.583\), \(W=0.584^2\), so
\(L+\sqrt W=1.167>1\) and \(4W(1-0.58^2)-d^2>0.6058\)
by rational substitution. Thus all 580 annuli satisfy the hypotheses
of \eqref{mid:profiles-bounds}. The total deficit exceeds \(0.00013908\).
With \(T=2(0.22000181)/\pi^2\), the area bound in
\eqref{eq:joint357} exceeds \(F_{1-0.583^2}(T)\) by more than
\(0.00006474\). On the bridge, the sum of that area bound and
the deficit exceeds \(L_{1-0.584^2,z}(T)\) by more than \(0.00006599\).
This excludes \(V\le0.22000181\) throughout the bridge. The code uses
rational root brackets and \(3.14159<\pi<3.14160\).

\subsection{A contact-angle bound in the sorted chamber}\label{app:simplex-angle}

Let $R\in[L,U]\subset[0.584,0.632456]$. Use the ascending chamber
\(\mathcal C\) and generators \(g_j\) from Section~\ref{subsec:main-simplex}.
By permuting the body, which preserves $A_5$ invariance since $A_5$
is normal, take a circumcontact in the sorted chamber.
Write its direction as $v/|v|$ with $v=\sum_j d_jg_j$,
$d_j\ge0$ and $\sum d_j=1$. Reversal $J$ of the five coordinates is even.
Hence $L^2|v-Jv|^2\le|v|^2$. The Gram matrix
$\langle g_i,g_j\rangle=\min(i,j)-ij/5$ gives, for $b=d_2+d_3$,
\[
 |v-Jv|^2=2(1+b^2),\qquad
 |v|^2\le \tfrac45-\tfrac25 b+\tfrac45 b^2-\tfrac65d_1d_4 .
\]
With $c=4/5-2L^2$ this implies $b<1/3$: the concave quadratic
$(2/5)b-c(1+b^2)$ is positive at $1/3$ and $1$ for $L\ge0.584$.
Using central reflection and reversal if necessary, assume $d_1\ge d_4$.
Then $d_1>0$. Put $x=d_2/d_1$, $y=d_3/d_1$, $z=d_4/d_1$ and
\[
 a_1=4L^2-\tfrac65,\qquad a_2=4L^2-\tfrac45,\qquad a_3=4L^2-\tfrac25 .
\]
The same Gram inequality, after division by $d_1^2$, gives
\[
 a_1(x+x^2)+a_2y+a_3z+a_1y^2+(8L^2-\tfrac85)xy
   +a_2xz+a_1yz-cz^2\le c .
\]
Since $0\le z\le1$, discard the nonnegative cross terms and replace
$a_3z-cz^2$ by $(a_3-c)z$. For the rational upper enclosure $T$ of the
positive root of $a_1(T+T^2)=c$, the script
\nolinkurl{contact_angle_sharp.py} checks
$\min(a_2,a_3-c)\ge(3/2)a_1(1+2T)$.
Using the tangent line to $a_1(x+x^2)$ at $T$ now gives
$x+(3/2)(y+z)\le T$. The angle $\theta$ to the first simplex pole satisfies
\[
 \tan\theta\le\frac{\sqrt{15}}4\,
 \frac{x+2y/\sqrt3+z}{1+3x/4+y/2+z/4}
 \le\frac{\sqrt{15}}4\,\frac{T}{1+3T/4}.
\]
The first bound follows by orthogonal projection away from $g_1$ and
the triangle inequality. For the second, cross multiply and use
$2/\sqrt3<7/6$, $x+(3/2)(y+z)\le T$ and the per-interval scalar
checks in the angle script.

The angle estimate gives the outer region \eqref{eq:simplex-outer}.
See Section~\ref{subsec:main-simplex} for the projection onto the
simplex pole and the resulting increase in inscribed volume.
Appendix~\ref{app:contact-orbits} gives an exact identity for the
same coordinate reversal, including rigidity at the Jung radius.

The chamber mesh subdivides the section $\sum d_j=1$ into $N_y^3$
tetrahedra of equal volume. On the cone over each tetrahedron, one
of the tangent halfspaces of \eqref{eq:simplex-outer} gives an outer
simplex with four ray lengths. The tangent halfspace is valid by
convexity of the squared norm. Its intercepts are rounded outward.
Taking the largest outward length on a shared ray retains inclusion.
Applying all permutations gives a finite outer cover \(C\) of \(K\).
By \eqref{eq:body-dual}, its ball dual
\(D=\bigcap_{y\in C}\overline B(y,1)\) is contained in \(K\).
For background on ball intersections and spindle convexity, see
\cite{ball-polyhedra}.

On the inner mesh of size $N_x$, the code chooses a point on each ray
and checks its distance to every outer simplex vertex. For each orbit
of vertices, coordinate rearrangement shows that the maximum distance
uses the opposite sorted order. Convexity of squared distance then
covers all points of the outer simplices. The cone volumes of the
verified inner points can be summed over the entire sphere because
the fan interiors are disjoint. A section tetrahedron of the inner mesh
has one $N_x^{-3}$ fraction of the original chamber section volume.
In the coordinates $g_j$ the Gram determinant is $1/5$. Thus for the
$S_5$ fan the volume factor is $\sqrt5/N_x^3$ times the sum over chamber
tetrahedra of the products of their four ray scales.

For the rounded comparisons the multiplier
\eqref{eq:rounded-fan-multiplier} applies to each inner cone.

\subsection{The 55-interval geometric certificate}\label{app:simplex-mesh}

The accompanying simplex certificate uses $55$ closed intervals covering
$[0.584,0.632456]$, including the Jung radius. It records the rational
volume bound in each interval. The smallest recorded geometric floor is
$3421468210658577504862081/15552000000000000000000000
\approx0.22000181395695587>0.22000181$.
The recorded run recomputed all 55 intervals from their
resolutions and rational endpoints. All 55 fractions agree with
the stored fractions. The script \nolinkurl{replay_simplex_threshold.py}
reconstructs the meshes and evaluates each inner volume.
The log input to \nolinkurl{simplex_bridge.py} checks the
freshly computed fractions against \(0.22000181\), verifies exact
adjacency and checks both endpoints of the cover.

The outer construction chooses one valid tangent plane on each
cone, then takes the largest required scale on each shared ray.
Each rounded intercept is checked by integer multiplication.
In units with common denominator \(D=5N_y Q\), where
\(Q=10^4\) or \(2\cdot10^4\), the inner ray \(X\) at integer scale
\(s\) is accepted only after verifying
\[
  s^2|X|^2-2s X\cdot Y+|Y|^2\le D^2
\]
against every relevant oppositely ordered outer vertex \(Y\).
Floating-point square roots only propose the scale. The verifier
checks size bounds before using integer products or evaluating
these integer inequalities in binary64 with absolute partial sums
below \(2^{53}\). The final volume comparisons use rational numbers
with \(\sqrt5\) bounded below by \(2236067/10^6\).

\subsection{A two-plane cover and its refinement}\label{app:two-plane}

We retain the one-plane calculation above as a separate bound. The
following refinement uses two supporting half-spaces on each cone and
one radius estimate per inscribed simplex. It also removes the need
for a separate bridge interval at the higher target.

\paragraph{Starting at \(0.58\).}
Let \(v_*=0.22081\) and put \(T_*=2v_*/\pi^2\).
For \(R\le0.58\), the radial Jensen bound and \eqref{eq:joint357}
would imply, if \(V\le v_*\),
\[
 \frac{256911}{2508800}
 \le\frac{S}{2\pi^2}
 \le\frac{2T_*}{1-0.58^2+\sqrt{T_*}} .
\]
The leftmost quantity exceeds the rightmost by more than
\(0.000143\) (and by more than \(0.000147\) at the earlier target \(0.22080\)), even on replacing \(\pi\) by \(3.14159\) on the right.
The check uses a rational lower bound on the square root.

The angle estimate of Appendix~\ref{app:simplex-angle} extends to
the left endpoints below \(0.584\) in the following list. In the
notation of that proof we only need \(b<1\) before arranging
\(d_1\ge d_4\). At \(b=1\) the Gram inequality would give
\(2/5\le2(4/5-2L^2)\le0.2544\), an impossibility. Thus \(d_1>0\)
as required. All subsequent root and coefficient comparisons are
checked at each \(L\) by \nolinkurl{contact_angle_sharp.py}.
After the possible reflection the pole in the outer constraints
is the positive simplex pole, as in Section~\ref{subsec:main-simplex}.

\paragraph{Vertices of the outer polytope.}
In the ascending chamber write a point as
\(\sum_{i=1}^4\lambda_i w_i/D\) on the four integer mesh rays,
with \(D=5nQ\). Take a tangent inequality for each quadratic in
\eqref{eq:simplex-outer}, at any chosen trial point. Convexity makes
the inequalities necessary. Their intercepts are positive on the
four rays, as checked after clearing denominators. Round each
intercept up to an integer and choose two of the three planes.
The resulting outer set on the cone is given by
\[
 \lambda_i\ge0,\qquad
 \sum_i\lambda_i/a_i\le1,\qquad
 \sum_i\lambda_i/b_i\le1 .
\]
Besides zero and the axis vertices with intercept \(\min(a_i,b_i)\),
a vertex can have precisely two positive coordinates. Indeed both
plane constraints must then be active. For
\(u=a_j>p=b_j\) and \(v=a_k<q=b_k\), solving the two equations gives
\[
 \lambda_j=\frac{(q-v)up}{uq-vp},\qquad
 \lambda_k=\frac{(u-p)vq}{uq-vp}.
\]
An equality of intercepts gives no extra isolated vertex on that
two-dimensional face. The code rounds both coordinates up and
uses the largest required axis intercept on a shared ray.

To justify this second rounding, let \(x\) be a descending zero-sum
vector. Every ascending ray has nonpositive inner product with \(x\)
and nonnegative inner product with every other ascending ray.
Consequently \(\lvert x-\sum_i\lambda_i w_i/D\rvert^2\) is
nondecreasing in each \(\lambda_i\ge0\). Bounding the distances to
the rounded points bounds the distances to the actual vertices.
Convexity and rearrangement now give the required test against the
whole cover, including all permutations. We check the distance to
zero as well.

\paragraph{Checking several inner rays at once.}
In integer coordinates the ball radius is \(D\). Assign each fine
descending ray \(X\) to a coarse tetrahedron of order six. The code
verifies the representation \(X=\sum_i t_i C_i\) with nonnegative
rational weights summing to one. For each such group choose an integer
normal \(N\) and a positive integer \(H\), checking \(C_i\cdot N>0\).
All \(sX\) with \(s\ge0\) and \(sX\cdot N\le H\) are in the convex
hull of zero and the four points
\[
    m_i C_i,\qquad m_i=\left\lceil H/(C_i\cdot N)\right\rceil .
\]
Indeed the coefficients \(s t_i/m_i\) sum to at most
\(sX\cdot N/H\). For each outer vertex the ball test on these five
points either proves the comparison on the entire group or leaves
that vertex for direct testing on each fine ray. Floating-point
optimization merely proposes the normal and the scales.

For each inner simplex let the verified points be \(P_i/D\).
Choose an integer \(h\ge\max_i|P_i|\) by checking its square.
In \eqref{eq:rounded-fan-multiplier} use \(r_*=h/D\).
With the scales \(s_i\) of its four rays, the contribution including
the \(120\) chamber images is bounded below by
\[
 \frac{2.236067}{n^3 Q^4}
 \left(\prod_{i=1}^4 s_i\right)
 \left(1+\frac{\sum_{i<j}|P_i-P_j|^2}{10Dh}\right).
\]
Here the determinant of the four section vectors is
\(1/(\sqrt5\,n^3)\) in absolute value. The correction to the product
is rounded down on a grid of step \(10^{-12}\) before the common
prefactor is applied.

\paragraph{Coverage and arithmetic.}
In units of \(10^{-6}\) the consecutive endpoints, with the first
interval numbered one, are
\[
\begin{gathered}
580000,\ 583000,\ 586000,\ 590000,\ 595000,\ 600000,\ 604000,\ 608000,\ 612000,\\
615000,\ 618000,\ 621000,\ 623000,\ 625000,\ 626500,\ 628000,\ 629000,\ 630000,\\
630500,\ 631000,\ 631400,\ 631700,\ 632000,\ 632200,\ 632275,\ 632350,\ 632456 .
\end{gathered}
\]
The base run uses \((n,Q)=(48,45000),(60,40000),(72,35000)\)
starting at \(0.58,0.629,0.6317\), respectively. It gives a geometric
lower bound greater than \(0.22072\) on all intervals. For the first
refinement we replace nine rows by higher precision calculations.
\begin{center}
\begin{tabular}{@{}lrrl@{}}
\toprule
Intervals & \(n\) & \(Q\) & Lower bound rounded down\\
\midrule
1--16, 18    &48 or 60&45000 or 40000&\(0.220800239991\)\\
17, 19--21   &72&100000&\(0.220825641250\)\\
22--26       &90&97500&\(0.220801194822\)\\
\bottomrule
\end{tabular}
\end{center}
At this stage the least lower endpoint is on interval 15, from \(0.6265\) to \(0.628\).
Its exact value is
\[
 \frac{50066048145574000515633940070498210681183}
 {226748160000000000000000000000000000000000}>0.22080.
\]
The last cut exceeds \(\sqrt{2/5}\).

The ray coordinates have absolute value at most \(4n\).
The rounded intercepts are below \(3Q\), and the integer numerators
for the two-ray vertices, including the ceiling adjustment, are
bounded by \((3Q)^3+(3Q)^2<2^{63}\). The base comparison bounds the
sum of the absolute contributions to each squared distance by
\(5(3Q\,\max|X_i|+\max|Y_i|)^2<2^{53}\), with \(Y\) an outer point
in integer coordinates. The refined calculation checks on each batch
\(2(\max |x|^2+\max |y|^2)<2^{53}\) for the actual test points.
The inequality \(2\sum|x_i y_i|\le |x|^2+|y|^2\) controls every
intermediate sum. Thus the binary64 dot products used for acceptance
are exact. In the refined run the scale products use arbitrary precision
integers. Repeating the distance tests with integer dot products on
intervals 15 and 23 gives the same two fractions.

\paragraph{The 28-interval certificate.}
Bisect intervals 15 and 23 at \(0.62725\) and \(0.6321\), respectively.
Each half uses the parent's \(n,Q\). On interval 26 use
\((n,Q)=(108,225000)\) and coarse tetrahedra of order nine.
All other mesh choices are as in the table. The grouping proof
applies unchanged since the code checks the barycentric weights.
In this run the common factor uses
\(2.236067977499789<\sqrt5\), as checked by squaring.
The distance comparisons use signed 64-bit integers throughout.
With \(D\le121500000\), an inner coordinate is bounded by \(12nQ\)
and a two-ray outer coordinate by \(24nQ\). Before each batch the
code checks \(2(\max |x|^2+\max |y|^2)<2^{63}\). The same
Cauchy estimate thus applies to every partial sum. Scale products and
the final rational sums use arbitrary precision.

The four new halves, in order, and interval 26 give the following
lower bounds after rounding down.
\[
\begin{array}{c|ccccc}
  &15\mathrm{a}&15\mathrm{b}&23\mathrm{a}&23\mathrm{b}&26\\ \hline
 V&0.221023&0.220958&0.220834&0.220817&0.220822
\end{array}
\]
The least of all 28 certified lower bounds occurs on interval 22,
\(0.6317\le R\le0.632\). Exact comparison gives
\[
     V\ge\frac{220810177126}{10^{12}}>0.22081 .
\]
Together with the test for \(R\le0.58\), this proves the lower
bound of Theorem~\ref{thm:simplex-threshold}.

\subsection{Contact orbits at and below the Jung radius}\label{app:contact-orbits}

Let \(K\) be \(A_5\)-invariant in \(H_4\), with circumcenter at the
origin and diameter one. For \(x\in K\) on the enclosing sphere,
the entire orbit \(A_5x\) lies on that sphere. Relabel the coordinates
so that \(x_1\le\cdots\le x_5\), and write \(\gamma_i=x_{i+1}-x_i\)
for the adjacent coordinate gaps.
The diameter of the orbit is the largest distance from \(x\) to a
point of its orbit. By the rearrangement inequality
\cite{hardy-littlewood-polya}, the pairing \(\ip{x}{\sigma x}\)
is smallest at coordinate reversal. This permutation is even, so
\[
 \operatorname{diam}(A_5x)^2
   =2\bigl((x_5-x_1)^2+(x_4-x_2)^2\bigr).
\]
Substituting \(x_1=-(4\gamma_1+3\gamma_2+2\gamma_3+\gamma_4)/5\) gives the defect
\begin{align}
 \Phi(\gamma)&:=\operatorname{diam}(A_5x)^2-\tfrac52|x|^2 \notag\\
 &=\gamma_1\gamma_2+2\gamma_1\gamma_3+3\gamma_1\gamma_4+\gamma_2^2
   +4\gamma_2\gamma_3+2\gamma_2\gamma_4+\gamma_3^2+\gamma_3\gamma_4 .
 \label{eq:contact-orbit-gap}
\end{align}
All terms are nonnegative. For \(x\ne0\), equality means \(\gamma_2=\gamma_3=0\)
and \(\gamma_1\gamma_4=0\), or equivalently that four coordinates of \(x\) are equal.

\paragraph{Equality at the Jung radius.}
When \(R=\sqrt{2/5}\), the orbit of every contact has squared diameter
at most one and \(\tfrac52|x|^2=1\), so \(\Phi(\gamma)=0\). Put
\(v_i=(5e_i-\boldsymbol 1)/\sqrt{20}\) for \(1\le i\le5\).
The contact set is a union of the orbits \(\{Rv_i\}\) and \(\{-Rv_i\}\).
Both together would contain an antipodal pair at distance \(2R>1\).
It follows that the contact set is exactly one regular simplex orbit.

\paragraph{Localization for \(0.62485\le R\le0.62840\).}
Write \(R_0=0.62485\) and \(\delta_0=1-\tfrac52 R_0^2\).
For \(R\ge R_0\) equation~\eqref{eq:contact-orbit-gap} gives
\(\gamma_2+\gamma_3\le\sqrt{\delta_0}\) and \(\gamma_1\gamma_4\le\delta_0/3\).
For numbers in \([a,b]\) their mean squared deviation from their
mean is at most \((b-a)^2/4\). Indeed, averaging
\((x_i-a)(b-x_i)\ge0\) gives variance at most
\((\overline x-a)(b-\overline x)\le(b-a)^2/4\).
Applying this to the five coordinates gives
\(x_5-x_1\ge 2R/\sqrt5\). In particular, for
\(s_0=2R_0/\sqrt5-\sqrt{\delta_0}\) we have \(\gamma_1+\gamma_4\ge s_0\).
The smaller of \(\gamma_1,\gamma_4\) is at most
\[
 q_0=\frac{s_0-\sqrt{s_0^2-4\delta_0/3}}2.
\]
If \(p=\gamma_1\gamma_4\) and \(s=\gamma_1+\gamma_4\), the smaller gap is
\(2p/(s+\sqrt{s^2-4p})\). Using \(p\le\delta_0/3\) and \(s\ge s_0\)
gives the claimed bound. The rational comparisons in
\nolinkurl{verify_a5_localization.py} give
\(\sqrt{\delta_0}<0.154616280\), \(s_0>0.404266550\), and
\(q_0<0.020779680\).

If \(\gamma_4\ge\gamma_1\), the range of the first four coordinates is at most
\(q_0+\sqrt{\delta_0}\). The component of \(x\) perpendicular to \(v_5\)
has fifth coordinate zero and is obtained by subtracting the mean from
the first four coordinates. The same variance bound gives its length
at most \(q_0+\sqrt{\delta_0}\). Since \(\ip{x}{v_5}\ge0\), the distance
from \(x\) to \(Rv_5\) is at most \(\sqrt2\) times that length. If
\(\gamma_1\ge\gamma_4\), apply this argument to \(-x\). Thus every contact
lies in a Euclidean ball of radius \(0.248048\) about one of
\(\{\pm Rv_i\}\). Distinct centers are at least \(R\sqrt{3/2}\) apart,
so the ten balls give disjoint neighborhoods on the enclosing sphere.

\paragraph{The limits of orbit and diameter constraints.}
An even permutation fixes a point exactly when it permutes coordinates
within its equal-coordinate blocks. The possible orbit sizes are
\(5,10,20,30,60\). For the size-ten orbit the multiplicities are \(3,2\).
Coordinate reversal then gives squared diameter \(\tfrac{10}{3}R^2>1\)
in the interval above, excluding that orbit. For each larger size,
consider the corresponding vector \(x\) below, rescaled by \(5/(8|x|)\).
\begin{center}
\small
\begin{tabular}{@{}lcc@{}}
\toprule
Vector before rescaling & Orbit size & Squared orbit diameter\\
\midrule
\((4000,-999,-999,-999,-1003)\) & \(20\) & \(625750225/640000384\)\\
\((4000,-999,-999,-1001,-1001)\) & \(30\) & \(625250125/640000128\)\\
\((4000,-999,-998,-997,-1006)\) & \(60\) & \(3132505/3200008\)\\
\bottomrule
\end{tabular}
\end{center}
The squared distances are strictly below one. Transitivity on the
coordinates and the zero coordinate sum give centroid zero in each
orbit. The script \nolinkurl{verify_a5_contact_orbits.py} checks the
dimensions of their spans, orbit sizes and squared diameters exactly.
These are finite balanced configurations on the sphere of radius \(5/8\).
They show that the elementary contact constraints alone allow several
points in a pole neighborhood. Realization as a full circumcontact
set of a width-one body would require additional conditions.
The volume bound in
Section~\ref{subsec:main-simplex} uses the quantitative angle estimate
in Appendix~\ref{app:simplex-angle}.

\section{An explicit upper bound}\label{app:upper-search}
\subsection{The orthant support function and its projections}
Use the width-one normalization of the orthant body \(M_5\) in \(\R^5\)
from \cite{abpr}. For a unit vector \(u\in\R^5\), write
\((u_+)_i=\max(u_i,0)\), \((u_-)_i=\max(-u_i,0)\),
\(r=\norm{u_+}\), and \(s=\norm{u_-}\). Its support function is
\begin{equation}\label{eq:orthant-support}
 h_{M_5}(u)=
 \begin{cases}
 r/\sqrt2, & r\ge s,\\
 1-s/\sqrt2, & r\le s .
 \end{cases}
\end{equation}
The branches agree when \(r=s\). For any hyperplane \(H'\), the support
of its orthogonal projection is the restriction of
\eqref{eq:orthant-support} to \(H'\cap S^4\). The projected support point
is the projection of the gradient of the positively homogeneous support
function. Differentiating the two branches gives
\(P_{H'}u_+/(\sqrt2\,r)\) and \(u+P_{H'}u_-/(\sqrt2\,s)\), respectively.

\subsection{A plane cut for the orthant body}\label{app:plane-cut}

Write \(U=U_4^{(1)}\) and \(h_0=h_U\), the restriction of
\eqref{eq:orthant-support} to the unit sphere of \(H_4=\boldsymbol1^\perp\).
We change \(h_0\) by restricting a minimization over a three-dimensional
ball. One plane suffices in each of thirty regions of the sphere.

\begin{proposition}\label{prop:plane-cut}
The body \(K=K(64/125)\) constructed below has width one and is
\(S_5\)-invariant. Its support function satisfies
\(\det Q_{h_K}\det(I-Q_{h_K})=0\) almost everywhere. The volumes obey
\begin{align*}
 .2218360542859239984172326&<\Vol(U)<.2218360542859239984172334,\\
 .2218352574&<\Vol(K)<.2218352579 .
\end{align*}
\end{proposition}

\begin{proof}
\emph{The curvature constraint.}
Embed a nonempty compact convex subset \(C\) of the unit ball in
\(\R^3\) on three of the five coordinates, with zeros elsewhere. Put
\[
 f(m)=\sqrt{1+|m|^2},\qquad
 F_C(u)=\frac1{\sqrt2}\min_{m\in C}\{f(m)+u\cdot m\}.
\]
Then \(F_C\in C^{1,1}\) and \(0\preceq Q_{F_C}\preceq I\) a.e.
Indeed \(D^2f\succeq2^{-3/2}I\) on the ball. Adding the variational
inequalities \((Df(m)+u)\cdot(m'-m)\ge0\) at two directions gives
a Lipschitz bound on the unique minimizer \(m=m(u)\). Testing each
minimum with the other minimizer gives \(\sqrt2\,\dd F_C(v)=m\cdot v\)
for tangent \(v\). At a point of differentiability of \(m\), write
\(w=\dd m(v)\). Taking \(m'\) along a geodesic in both directions
gives \((Df(m)+u)\cdot w=0\). Adding the two inequalities and dividing
by squared geodesic time now yields
\[
 v\cdot w\le-D^2f[w,w]=-\frac{|w|^2-(u\cdot w)^2}{f(m)} .
\]
Thus \(|w-(u\cdot w)u|\le f(m)|v|\) in \(\R^5\). Differentiating
along the geodesic gives
\(\sqrt2\,Q_{F_C}[v,v]=f(m)|v|^2+v\cdot w\), proving the bounds.

\emph{Construction.}
Fix \(k=64/125\). In a chamber with two positive coordinates and a
negative triple \(N\), distinguish a label \(j\in N\) and put it first
in the triple. Define
\begin{gather*}
 L=1+2k^2,\qquad n=(1,k,k)/\sqrt L,\qquad
 a=\sqrt{(1+k^2)/L},\quad b=k/\sqrt L,\\
 C=\{m\ge0:\ |m|\le1,\ n\cdot m\le a\}.
\end{gather*}
Use \(F_C(u)\) where \(-u_j\) exceeds both positive coordinates.
These regions are disjoint since the positive and absolute negative
sums agree. On their antipodes use \(1-F_C(-u)\), and elsewhere
use \(h_0\). Denote the resulting function by \(H\).

Without the plane, radial minimization gives
\(m=y/\max(|y|,\sqrt{1-|y|^2})\), \(y=-u_N\), with value \(h_0(u)\).
Order the positive pair and the two undistinguished negative labels,
and normalize the positive sum to one. Write
\begin{align*}
 \xi&=\big((1+x)/2,(1-x)/2,-q,-(1-q+z)/2,-(1-q-z)/2\big),
       \qquad u=\xi/R,\\
 A&=(1+x^2)/2,\quad B=q^2+((1-q)^2+z^2)/2,\quad R^2=A+B,\\
 Q&=(k+(1-k)q)/\sqrt L,\qquad M=Q^2/a^2 .
\end{align*}
Here \(0\le x\le1\), \(0\le z\le1-q\). The plane changes the minimizer
exactly when \(M>\max(A,B)\). For \(q\le1/2\), \(M\le1/2\).
Since \(M\le q^2+(1-q)^2\) by Cauchy--Schwarz, a change requires
\(q>(1+x)/2\) and is impossible at \(z=1-q\) or \(x=1\).
Thus the values and first derivatives agree with \(h_0\) at every
outer interface. Within a region, interchanging either pair preserves
the minimization. Subdivision of great-circle segments at the finitely
many interface hyperplanes gives a Lipschitz gradient globally.
The curvature inequalities hold a.e., also on the opposite regions
by \(Q_H(-u)=I-Q_H(u)\). The homogeneous extension has positive
semidefinite distributional Hessian off the origin, hence is convex
on segments there by mollification. On lines through zero the slope
jump is one. This proves that \(H\) supports a body \(K(k)\) of width one.
The construction commutes with all coordinate permutations.

\emph{The volume density.}
For a width-one support \(h\) put
\(\mathcal I_h=h\det Q_h+(1-h)\det(I-Q_h)\). By
\eqref{eq:support-integrals}, integrate \(\mathcal I_h/4\) with
ordinary spherical area over one member of each antipodal pair.
For the orthant body choose the side with larger positive norm.
Write the unit normal as \((\alpha,-\gamma)/\sqrt{A+B}\) in sign
groups of sizes \(j,5-j\), with \(\alpha,\gamma\) probability vectors
and \(A=|\alpha|^2\ge B=|\gamma|^2\). Off null sets \(j=1,2,3\).
Put \(h=\sqrt{A/(2(A+B))}\), \(g=1/(2h)\). Then
\[
 \mathcal I_{h_0}=(1-h)
 \begin{cases}
  1,&j=1,\\
  (1-g)^{j-2}[1-g(5-j+1/A)/5],&j=2,3 .
 \end{cases}
\]
Indeed the Hessian of the homogeneous norm on the positive group
is \(g\) times the projection onto that group perpendicular to
\(\alpha\). Its range lies in \(u^\perp\). Compressing a projection
of rank \(m\) there to \(H_4\cap u^\perp\) leaves \(m-1\) unit
eigenvalues and one eigenvalue \(1-S/5\) when \(m\ge1\), with the
remaining eigenvalues zero. Here \(S\) is the squared length of the
projection of \(\boldsymbol1\) onto the range. This follows by
compressing the projection onto \(H_4\) in the reverse order, which
gives the same nonzero spectrum. In the present case \(S=j-1/A\),
and \(\det Q_{h_0}=0\) on the chosen side.

On the changed domain above, write \(G=\sqrt{A+Q^2}\),
\(T=\sqrt{B-Q^2}\) and \(\beta=(1+2k)/\sqrt L\). The minimizer
lies in the plane. Its disk of center \(an\) and radius \(b\) lies
in the nonnegative orthant since \(an_i\ge b\sqrt{1-n_i^2}\).
Resolving \(m\) along \(n\) and its orthogonal plane gives
\[
 \sqrt2 RH=\min_{0\le r\le b}
 \{R\sqrt{1+a^2+r^2}-aQ-rT\}
 =\begin{cases}
 \sqrt{1+a^2}\,G-aQ,&2T^2\le b^2 R^2,\\
 \sqrt2 R-aQ-bT,&2T^2>b^2 R^2 .
 \end{cases}
\]
For the two branches in this order the density is
\[
 \begin{array}{c|ccc}
 &\mu&S&\mathcal I_H\\ \hline
 1& \sqrt{(1+a^2)/2}\,R/G&
 2+\beta^2-(1-\beta Q)^2/G^2 &(1-H)(1-\mu)[1-\mu(1-S/5)]\\
 2& bR/(\sqrt2 T)&3-\beta^2-(1-\beta Q)^2/T^2&
 H[1-\mu(1-S/5)] .
 \end{array}
\]
In the first branch the nonlinear homogeneous term uses the norm
on the positive pair and the line of \(n\). In the second branch the
subtracted norm uses the plane perpendicular to \(n\) in the triple.
Removing the projected radial line in each subspace gives the displayed
\(S\). The compression calculation gives eigenvalues
\(0,\mu,\mu(1-S/5)\) for \(Q_H\) in the first branch, and
\(0,0,\mu(1-S/5)\) for \(I-Q_H\) in the second. This also proves
saturation, since the branch boundaries are null sets.

\emph{Integration for \(U\).}
Dropping one probability coordinate from each sign group gives the
affine section Jacobian \(\sqrt{j(5-j)}\). Its distance to zero is
\(\sqrt{5/(j(5-j))}\), so radial projection gives area element
\(\sqrt5(A+B)^{-2}\dd\alpha\,\dd\gamma\). Write
\(M_j(A,B)=\sqrt5\,\mathcal I_{h_0}/[4(A+B)^2]\) on the dominant
side just computed.
In the probability triangle use radius \(d/\sqrt6\) about the
barycenter. The squared norm is \((2+d^2)/6\) and the coordinate
area is \(d\,\dd d\,\dd\theta/(6\sqrt3)\). The available angle is
\(2\pi\) for \(d\le1\), then \(6(\pi/3-\arccos(1/d))\) up to \(d=2\),
by deleting the three disjoint arcs beyond the sides. The squared
norm \(B\), splitting point \(\tau\) and density \(D\,\dd w\) are
\[
 \begin{array}{c|ccc}
 w&B&\tau&D\\ \hline
 d^2\quad(d\le1)&(2+w)/6&1/2&\pi/(6\sqrt3)\\
 \sqrt{(d^2-1)/3}\quad(d>1)&(1+w^2)/2&(1-w)/2&
 \sqrt3 w[\pi/3-\arctan(\sqrt3 w)] .
 \end{array}
\]
Put \(P(x)=1-2x+2x^2\). The volume is the sum over both rows
of the integrals on \(0\le w,y\le1\) of
\[
 D\bigl[5(1-y)^2M_1(1,y^2+(1-y)^2B)
 +20\tau M_2(P(y\tau),B)
 +20(1/2-\tau)M_3(B,P(\tau+y(1/2-\tau)))\bigr],
\]
omitting the last term on the first row. For one against four,
choose the singleton in five ways and separate one coordinate \(y\)
from the remaining probability vector. For two against three there
are ten choices of the pair, and two orders. For its smaller entry
\(x\), \(P(x)\ge B\) precisely on \(0\le x\le\tau\).

\emph{Integration for the change.}
Return to \(\xi\) and set \(X^2=2M-1\), \(Z^2=2M-2q^2-(1-q)^2\).
With \(s_*=\sqrt{(1+k^2)/2}\), write
\[
 l,l'=\frac{\pm s_*-k}{1-k},\quad
 r,r'=\frac{1\pm s_*}{1+k\pm s_*},\quad
 f_0=\frac{2(1-k)^2}{1+k^2}.
\]
Then \(l'<0<r'<1/2<l<r<1\) by substitution,
\(X^2=f_0(q-l)(q-l')\) and \(Z^2=(3-f_0)(q-r')(r-q)\).
The domain is \(l<q<r,\ 0<x<X,\ 0<z<Z\), since
\(X\le2q-1,\ Z\le1-q\). The area element above gains a factor
\(1/4\) in \(x,q,z\) from the two half-differences.
There are \(\binom52\cdot3=30\) choices of the positive pair and
distinguished label, and four orderings within the two remaining pairs.
Thus
\[
 \Vol(K)-\Vol(U)=\frac{15\sqrt5}{2}
 \int_l^r\int_0^X\int_0^Z
 (\mathcal I_H-\mathcal I_{h_0})R^{-4}\,\dd z\,\dd x\,\dd q .
\]

To avoid quadrature across a change of density, integrate the two
terms separately. Take \(\delta=b^2/(2-b^2)\) for \(H\) and
\(\delta=1\) for \(h_0\). Their first branches (\(2T^2<b^2R^2\)
and \(A>B\), respectively) both satisfy
\(Z^2-z^2>\delta(X^2-x^2)\). Factor
\[
 \delta X^2-Z^2=c(q-q_*)(q-q_-),\qquad c=3-(1-\delta)f_0 .
\]
The signs at \(l,r\) give \(q_-<l<q_*<r\).
Use \(0\le s,u'\le1\) and the following two charts.
\begin{itemize}
\item On the left set \(D=q_*-l,\ q=l+D(1-s^2)^2\),
\(X=(1-s^2)\sqrt{f_0D(q-l')}\), \(x=Xu'\).
Split \(0\le z\le Z\) at
\(\sqrt{Ds^2(2-s^2)c(q-q_-)+\delta X^2(u')^2}\).
The first branch lies below the cut.
\item On the right set \(D=r-q_*,\ q=r-D(1-s^2)^2\),
\(Z=(1-s^2)\sqrt{(3-f_0)D(q-r')}\), \(z=Zu'\).
Split \(0\le x\le X\) at
\(\sqrt{[Ds^2(2-s^2)c(q-q_-)+Z^2(u')^2]/\delta}\).
The first branch lies above the cut.
\end{itemize}
In both charts split the square by \((s,u')=(t,tw)\) or \((tw,t)\)
and extract \(t\) from the cut radical. Parametrize each resulting
interval \([a_0,a_1]\) by \((1-v)a_0+va_1\). The Jacobian is
\(4Ds(1-s^2)t(a_1-a_0)\) times \(X\) on the left or \(Z\) on the right.
This gives sixteen integrals on the unit cube.

\emph{Quadrature bounds.}
The scripts in \nolinkurl{anc/plane/} use tensor Gauss--Legendre
rules. For a panel affinely mapped from \([-1,1]\), suppose the
integrand extends analytically to the filled Bernstein ellipse of
parameter \(\rho>1\) with modulus at most \(M_0\). Under
\(x=(\zeta+\zeta^{-1})/2\) the Laurent coefficient bound gives
Chebyshev coefficients bounded by \(2M_0\rho^{-j}\). Truncation
at degree \(2N-1\) and exactness of the \(N\)-point rule give error
at most \(4M_0\rho^{1-2N}/(\rho-1)\) times the panel length.
Indeed both the integral and the rule have norm equal to that length.
Summing panels and telescoping over axes multiplies the bound on a
unit interval by the dimension. It suffices to vary one argument
at a time with all others real. For a unit interval the filled ellipse
lies within \((\rho-\rho^{-1})/4\) of the interval, by comparing its
boundary parametrization to \((1+\cos\theta)/2\) and using convexity.

For the two squares use \(\rho=6/5\), giving distance below \(0.1\).
Relative to the nearest real argument, \(B\) changes by at most
\(.105\), each argument of \(P\) by at most \(.05\), and hence
\(P\) by at most \(.105\). The change in \(y^2+(1-y)^2B\) is at
most \(.22\) by its quadratic expansion. The first entry of each
\(M_j\) has real part at least \(.395\) and modulus at most \(1.105\).
The sum of the entries has real part above \(.62\) and modulus at
most \(2.22\). Taking principal roots separately gives \(|h|<1\),
\(|g|<2\), \(|M_j|<30\). Since \(|1+3w^2|\ge .37\), the analytic
arctangent changes by at most \(.1\sqrt3/.37\) by integration of
its derivative. Hence \(|D|<3\) and \(M_0=10^4\) suffices for both
integrands. At \(N=192\) the total error is bounded by
\(16M_0(6/5)^{-383}/(1/5)\).

For the cubes, \texttt{c9model.py} implements the two charts.
The verifier \texttt{c9proof.py} subdivides each axis into panels
and covers each panel times the other real intervals by boxes.
It enlarges the tested coordinate by a complex disk of radius
\(.28\) times the panel length, sufficient for \(\rho=17/10\).
Each quantity is enclosed by a real interval \([l_0,h_0']\)
plus a disk of radius \(\eta\), rounded outwards on the
\(10^{-35}\) grid. With \(m_i\) the maximum absolute endpoint,
products use radius \(m_1\eta_2+m_2\eta_1+\eta_1\eta_2\).
For inversion and square root the test requires \(l_0>\eta\)
and uses radii \(\eta/[l_0(l_0-\eta)]\) and
\(\eta/(\sqrt{l_0}+\sqrt{l_0-\eta})\), respectively, by subtraction
and rationalization. These tests establish analyticity and
\(M_0=10^5\) on every required ellipse. At \(N=42\) the total
truncation error satisfies
\[
 E_1=16\cdot12\cdot10^5(17/10)^{-83}/(7/10)<2.047\cdot10^{-12}.
\]

\emph{Arithmetic and results.}
Run \texttt{v7vol.py} followed by \texttt{c9volume.py} with assertions
enabled. For both orders the first script supplies a rule generator
that verifies disjoint brackets \((z\pm2)/10^{58}\) for all positive
Legendre roots by integer signs of Bonnet's recurrence, using symmetry
for the rest. At a root \(x\) the weight on \([0,1]\) is
\((1-x^2)/(N^2P_{N-1}(x)^2)\), where \(P_i\) denotes the Legendre
polynomial. Evaluate \(P_{N-1}\) exactly at the bracket center and
use Markov's bound \(\max|P_{N-1}'|\le(N-1)^2\), so the bracket
adds less than \(10^{-42}\) uncertainty. The two square integrals
use integer intervals on this latter grid, with integer square roots.
Machin's identity for \(\pi\) uses \(16\arctan(1/5)-4\arctan(1/239)\)
and 36 terms of each alternating series with the first omitted term.
For the second row use
\[
 \pi/3-\arctan(\sqrt3 w)=
 \pi/6-\arctan\big((3w-1)/(\sqrt3(1+w))\big).
\]
The argument has modulus below \(.58\), so 100 terms have error
at most \(.58^{201}/201<10^{-42}\). Adding the quadrature error
gives the stated enclosure for \(\Vol(U)\).

For the sixteen cubes assume IEEE binary64 arithmetic rounded to
nearest, including square roots, with the indicated order of operations.
The second script uses NumPy. It checks the relative error of every
scaled node and weight against the rational brackets to be at most
\(2^{-52}\). A second box calculation on the real domains bounds
pointwise discrepancies at the same exact arguments, including the
node perturbations. At inputs and after each operation it adds
\((m+\eta)2^{-51}+10^{-35}\) to the radius, rounded up, with \(m\)
the maximum absolute real endpoint. The calculation bounds each
integrand in modulus by \(10\) and its discrepancy by
\(8\cdot10^{-12}\). Three weights, three multiplications and a binary
sum of depth at most \(28\) require fewer than \(40\) relative error
factors per term. The weights are positive with exact total one per
cube, and the block sums are combined as exact rationals. Thus the
absolute arithmetic error is at most
\[
 E_2=16\bigl[8\cdot10^{-12}+10((1+2^{-51})^{40}-1)\bigr]
       <1.309\cdot10^{-10}.
\]
The signed sum of the computed blocks is
\[
 -\frac{31558464028624081153217}{39614081257132168796771975168}.
\]
Adding the enclosure for \(\Vol(U)\) and allowing \(E_1+E_2\)
on both sides gives the claimed bounds for \(\Vol(K)\).
\end{proof}

\subsection{First variation towards the cut}\label{app:cut-slope}

We now establish the sign used in Corollary~\ref{cor:two-steps}.
Keep the coordinates and parameters of Appendix~\ref{app:plane-cut}.
On \(M>\max(A,B)\) put
\[
  \Delta=\sqrt2 R(H-h_0),\qquad w=R/\sqrt{2\max(A,B)}.
\]
The smaller feasible set in the support minimization gives
\(\Delta\ge0\) on this side. The change has the opposite sign at
the antipode. The two determinants of the old curvature matrix
therefore enter with opposite signs. The spectrum computed above
gives the difference
\[
 \Lambda=
 \begin{cases}
 -[1-w(3+1/A)/5],& A>B,\\
 (1-w)[1-w(2+1/B)/5],& B>A .
 \end{cases}
\]
The two differences within the ordered pairs contribute a factor
\(1/4\) to the section area element. The 30 choices of labels and
four internal orderings give
\[
 D_U(K)=30\sqrt{5/2}
 \int_{M>\max(A,B)}\Delta\Lambda\,R^{-5}\,\dd x\,\dd q\,\dd z .
\]
The first variation uses the area measure directly and has no
volume prefactor \(1/4\).

\paragraph{One-sided estimates.}
With \(Q=a\sqrt M\) and \(T=\sqrt{B-Q^2}\) write
\[
 \Delta_1=\frac{(Q-a\sqrt A)^2}
 {\sqrt{(1+a^2)(A+Q^2)}+aQ+\sqrt A},\qquad
 \Delta_2=\frac{(bQ-aT)^2}{\sqrt B+aQ+bT}.
\]
If \(A\ge B\), relaxing the disk radius gives
\(\Delta\ge\sqrt{(1+a^2)(A+Q^2)}-aQ-\sqrt A=\Delta_1\).
If \(B>A\), taking radius \(b\) gives \(\Delta\le\Delta_2\).
When the unconstrained disk minimum is feasible, the latter branch
has the sharper formula
\[
 \Delta=\Delta_1-\frac{(B-A)^2}
 {(\sqrt A+\sqrt B)^2(\sqrt{2(A+B)}+\sqrt A+\sqrt B)} .
\]
Indeed the subtracted expression equals
\(\sqrt{2(A+B)}-\sqrt A-\sqrt B\). The condition
\(2T^2\le b^2R^2\) is equivalent to
\((2-b^2)(M-B)\ge b^2(M-A)\).

\paragraph{The interval sum.}
The active domain is contained in
\(0.57<q<0.78,\ 0\le x<0.52,\ 0\le z<0.43\).
In fact \(M(0.57)<1/2\), \(M(0.78)<0.78^2+0.22^2/2\),
and \(q^2+(1-q)^2/2-M(q)\) is increasing beyond \(0.78\).
The bounds on \(x,z\) follow from \(A<M\), \(B<M\) and
\(M\le q^2+(1-q)^2\). In this box \(A,B,M,T\) increase in the
nonnegative variables on which they depend.

Divide each axis into steps of \(1/1600\). Use subscripts \(l,h\)
for lower and upper endpoints. For the negative contribution retain
only boxes with \(A_l\ge B_h,\ A_h<M_l\). These boxes are entirely
active. Bound \(w\) from above by
\(\sqrt{(A_l+B_h)/(2A_l)}\) and \(1/A\) by \(1/A_l\).
Multiply the nonnegative lower bound on \(-\Lambda\) by a lower
bound on \(\Delta_1\) and divide by \((A_h+B_h)^{5/2}\).

For the positive contribution keep every potentially active box,
discarding only \(A_l\ge M_h\) or \(B_l\ge M_h\).
Use \(w\ge\sqrt{(A_l+B_h)/(2B_h)}\), \(1/B\ge1/B_h\)
and \(R^5\ge(A_l+B_l)^{5/2}\) on the part with \(B>A\).
Truncate a negative upper estimate for \(1-w\) at zero.
If \((2-b^2)(M_l-B_h)\ge b^2(M_h-A_l)\), use the sharper formula
for \(\Delta\) with numerator of the loss bounded below by
\((B_l-A_h)_+^2\). Otherwise use \(\Delta_2\). The differences in
the numerators of \(\Delta_1,\Delta_2\) before squaring are
nonnegative on the active set since \(M>A,B\).

The script \nolinkurl{anc/refined/slope.py} rounds outwards with
denominator \(S=10^8\). Each proposed integer square root \(y\)
is checked by \(y^2\le SX<(y+1)^2\) for the scaled argument \(X\).
The arguments of this test are at most \(4S\).
The coordinate squares before scaling sum to less than \(4(1600)^2\).
In the box \(1/2\le A<0.64,\ 0.41<B<0.74,\ 0.49<M<0.64\).
The product used in the loss denominator is below \(16S\) after
rescaling. The other scaled factors in the density and reciprocal
bounds are below \(6S\), with \(R^5>0.7\).
Intermediate products with rounding adjustments are below \(64S^2\).
The disk test uses \(b^2=4096/23817\) and \(2-b^2=43538/23817\),
so both cross products are below \(1.1\cdot10^{17}\).
Each slice is checked before signed 64-bit summation and the
accumulation across slices uses arbitrary precision.
With \(47.43<30\sqrt{5/2}<47.44\) the positive part and the
magnitude of the negative part give, respectively,
\[
 D_U(K)\le
 \frac{45051278197170592031}{102400000000000000000000000}
 -\frac{372696784411117140297}{819200000000000000000000000}
 <-1.49\cdot10^{-8}.
\]

\section{A tetrahedral harmonic obstruction}\label{app:tetra}

Take orthonormal coordinates \(u=(x,y,z,t)\) with the last axis through
the simplex vertex fixed by \(A_4\). Orient the horizontal coordinates
so that the projected remaining vertices are proportional to the sign
vectors with product \(+1\). Then \(A_4\) acts by even sign changes
and cyclic permutations of \(x,y,z\). Let \(O\) be the group of all
24 orientation-preserving signed permutations of these three coordinates,
fixing \(t\). Define \(m_O\) by the same width-one minimization as for
the simplex groups. The minimum exists by compactness after centering
at the circumcenter, which is fixed by the group.

\begin{proposition}\label{prop:tetra}
For every \(A_4\)-invariant width-one body with \(f=h-1/2\), put
\(P=\sqrt{192}\,xyz\) and \(d=\E_u(fP)\). Then
\[
 V>0.221964-11.395\,d^2,\qquad
 m_O>0.221964>m_{S_5}\ge m_{A_5}\ge m_{A_4}.
\]
Within the \(A_4\) class, the sublevel \(V\le0.221837\) splits into
two nonempty parts according to the sign of \(d\). Their Hausdorff
separation exceeds \(0.0088\), allowing translations with the coordinates
fixed.
\end{proposition}

The overgroups \(O\) and \(A_5\) of \(A_4\) are incomparable by order.
The comparison with \(O\) leaves open the step from \(A_4\) to \(A_5\).

\begin{proof}
We use two finite inequalities, proved below. Their integer checks
are in \texttt{anc/tetra/} and all terminating decimals in the
inequalities denote rationals.

\paragraph{Invariant harmonics.}
The cubic component is \(f_3=aZ+dP\), with \(Z=8t^3-4t\).
An orthogonal basis of the invariant harmonics of degree five is
\[
\begin{aligned}
 B_1&=32t^5-32t^3+6t, & B_2&=xyz(t^2-1/10),\\
 B_3&=t\big[x^4+y^4+z^4-\tfrac35(x^2+y^2+z^2)^2\big].
\end{aligned}
\]
Indeed the horizontal exponents must have the same parity. Counting
cyclic orbits gives dimensions \(1,3,6\) for the spaces of invariant
homogeneous polynomials of degrees \(1,3,5\), respectively. Removing
multiples of \(\abs u^2\) gives harmonic dimensions two and three in
degrees three and five. Homogenizing the displayed functions with
\(\abs u^2\) and applying the Euclidean Laplacian verifies harmonicity.
The formula
\(\E_u\prod_i u_i^{2k_i}=\prod_i(2k_i-1)!!/
 [4\cdot6\cdots(2\sum_i k_i+2)]\)
gives orthogonality and squared norms \(1,1,1,1/12800,1/800\)
in the order \(Z,P,B_1,B_2,B_3\).

Write \(N_j=\E_u\norm{Q_{f_j}}_F^2\).
By \eqref{eq:harmonic-energy} and polarization the curvature tensors of
these harmonics are orthogonal, with
\(N_j=(\lambda_j-3)(\lambda_j-1)\E_u f_j^2\) and
\(\sum_j N_j\le3/4\). Thus the following tensors have unit norm
in the integrated Frobenius product,
\[
 C_0=\frac{Q_Z}{\sqrt{168}},\quad
 C_1=\frac{Q_{B_1}}{\sqrt{1088}},\quad
 C_2=\frac{Q_{B_2}}{\sqrt{17/200}},\quad
 C_3=\frac{Q_{B_3}}{\sqrt{34/25}}.
\]
The first finite inequality is
\begin{equation}\label{eq:tetra-joint}
 \E_u\tr\abs{G(v)}<1.517,\qquad
 G(v)=\tfrac45 C_0+\tfrac35\sum_{i=1}^3 v_i C_i,\qquad v\in\mathbb S^2.
\end{equation}
Here the trace sums the absolute eigenvalues. Replacing \(K\) by
\(-K\) if necessary, take \(a\ge0\) and put \(r=\sqrt{168}\,a\).
Choose \(v\) along the coefficients of \(Q_{f_5}\) in the basis
\((C_1,C_2,C_3)\), arbitrarily if \(N_5=0\). Then
\[
 .8r+.6\sqrt{N_5}=\E_u\tr(G(v)Q_f)
 \le\tfrac12\E_u\tr\abs{G(v)}<.7585 .
\]

\paragraph{Bounding the axial coefficient.}
Let \(g(\theta)\) be the rotational average of \(f\) at \(t=\cos\theta\).
The meridional curvature gives \(\abs{g''+g}\le1/2\).
Using the density \(2\sin^2\theta/\pi\) and integrating twice by parts,
with \(g'(0)=g'(\pi)=0\), gives
\[
 \pi a=\int_0^\pi g(\theta)(\cos3\theta-\cos5\theta)\,\dd\theta
      =\int_0^\pi (g''+g)\,L(\theta)\,\dd\theta,\qquad
 L=\frac{\cos5\theta-3\cos3\theta+\cos\theta}{24}.
\]
Since \(L=\tfrac23 t(t^2-3/4)(t^2-5/4)\), integrating between its
zeros gives \(\int_0^\pi\abs L\,\dd\theta=1/4\).
Hence \(a\le1/(8\pi)\) and \(r<.51576\).

\paragraph{Energy and volume.}
Set \(E=4\mathcal E=4\E_u(\abs{\nabla f}^2-3f^2)\).
For \(j\ge7\) we have \(\lambda_j-1\ge62\), so
\eqref{eq:harmonic-energy} yields
\[
 E\le4\left(\frac{r^2+168d^2}{14}+\frac{N_5}{34}
            +\frac{3/4-r^2-168d^2-N_5}{62}\right).
\]
Use \(N_5\le3/4-r^2\) on \([0,.45]\) and
\(N_5\le((.7585-.8r)/.6)^2\) on \([.45,.51576]\).
Each resulting quadratic is convex in \(r\). Testing the endpoints
gives \(E<.124886+672(1/14-1/62)d^2\).
Our second finite inequality, valid for every width-one body, is
\begin{equation}\label{eq:tetra-affine}
 32V/\pi^2>.71408+.9941587442(.13051-E).
\end{equation}
Substitution proves the asserted volume bound. The routine
\texttt{finish} in \texttt{v6cert.py} checks the endpoint calculation
before rounding, using \(3.14159265358979<\pi<3.14159265358980\).

The quarter-turn \((x,y,z,t)\mapsto(-y,x,z,t)\) in \(O\) reverses
\(P\), forcing \(d=0\) for an \(O\)-minimizer.
Theorem~\ref{thm:simplex-threshold} gives \(m_{S_5}<.2218351131\),
so the sublevel is nonempty and the comparison follows.
Since \(\abs d\le.0033\) would imply \(V>.221839\), inversion
\(K\mapsto-K\) supplies both signs. The spherical beta integral gives
\(\E_u\abs P=8\sqrt{192}/(15\pi^2)<.75\).
As \(P\) is orthogonal to linear functions, opposite signs in the
sublevel force Hausdorff distance at least
\(.0066/\E_u\abs P>.0088\) after any translation. The two parts
may be identified by congruences.

\paragraph{Polynomial certificate for \eqref{eq:tetra-affine}.}
Translate the circumcenter to zero, which preserves \(E\) by
\eqref{eq:harmonic-energy}. Set \(w=2f\), \(s=\abs{\nabla w}^2\),
\(H=Q_w\) and let \(\sigma_i\) be the elementary symmetric functions
of \(H\), with \(\sigma_0=1\). The two support points
\(\tfrac12(\nabla w+(w\pm1)u)\) and Lemma~\ref{lem:balanced} give
\((1+\abs w)^2+s\le8/5\). Averaging \eqref{eq:support-integrals}
at antipodes gives \(32V/\pi^2=\E_u F\), where
\(F=1+\sigma_2+w(\sigma_1+\sigma_3)\).

For smooth supports define \(T_0=I\), \(T_i=\sigma_i I-HT_{i-1}\)
for \(i=1,2\). These Newton tensors have zero divergence by the
Codazzi identity for \(H\) and
\(\nabla_k\sigma_i=\tr(T_{i-1}\nabla_kH)\). Put
\(M_{j\ell}=(w/.265)^j(s/.6)^\ell\). We certify positivity of
\[
 F-.71408-.9941587442(.13051-s+3w^2)
 -\sum_{i,j,\ell}d_{ij\ell}
   \operatorname{div}(M_{j\ell}T_i\nabla w).
\]
Take \(0\le i\le2\), \(j,\ell\ge0\), \(i+j\) odd, \(j+2\ell\le7\).
In increasing lexicographic order the integers \(10^{10}d_{ij\ell}\)
are the rows of the following array read successively.
{\small
\[
\begin{array}{rrrrr}
3056296192&671968555&-504816137&23473107&545900003\\
-773421351&-302986795&208058125&-915666849&-572604306\\
4219962852&250017842&227780586&-121519934&146476828\\
217490025&-494550310&140510581&-984469242&-217691184\\
254808658&227802709&-29490911&-155973514&222489405\\
-298283614&-449918112&-543308416&-85372645&437327072
\end{array}
\]}
In an eigenbasis, each diagonal entry of \(T_i\) omits the corresponding
eigenvalue. Since \(\nabla s=2(H-wI)\nabla w\), the test is affine
in each eigenvalue separately and linear in the squared gradient
components for fixed \(s\), up to a constant. It suffices to take
eigenvalues in \(\{-1,1\}\) and align the gradient with one slot.
Write \(a'\) for its eigenvalue, \(b\) for the sum of the others,
\(c=b^2/2-1\). Then \((\sigma_1,\sigma_2,\sigma_3)=(a'+b,a'b+c,a'c)\)
and the chosen entries of \(T_i\) are \((p_0,p_1,p_2)=(1,b,c)\).
Each divergence equals
\[
 \big[(i+1)\sigma_{i+1}-(3-i)w\sigma_i\big]M_{j\ell}
 +s p_i\big(\partial_w+2(a'-w)\partial_s\big)M_{j\ell}.
\]
Reversing \(w,H\) preserves the test by parity. For \(w\ge0\) the
unit square parametrization \(w=.265X\),
\(s=(.265-w)(2+.265+w)Y\) covers the domain since \(1.265^2>8/5\).
For bidegree \((m,n)\), power coefficients \(a_{kh}\) give
Bernstein coefficients
\[
 b_{ij}=\sum_{k\le i,\,h\le j}a_{kh}
 \frac{\binom ik\binom jh}{\binom mk\binom nh}.
\]
These bound the polynomial by the nonnegative partition of unity.
The routine \texttt{volume} in \texttt{check\_axis.py} bisects by
midpoint averaging until all coefficients are positive, clearing
denominators by common positive factors. For
\((a',b)\in\{-1,1\}\times\{-2,0,2\}\) in lexicographic order the
leaf counts are \(10,14,41,43,20,1\).
The resulting uniform positive margin survives integration since
the divergences integrate to zero. Rotation smoothing preserves width
and the enclosing ball, so continuity of volume and convergence in
\(H^1\) give \eqref{eq:tetra-affine} also for the original support.

\paragraph{Trace certificate for \eqref{eq:tetra-joint}.}
The program \texttt{v6cert.py} uses an even polynomial majorant
\(p(z)=10^{-8}\sum_{j=0}^5 c_jz^{2j}\), with
\[
 (c_0,\ldots,c_5)=(13606000,205772648,-279986289,252753738,
                  -109268277,17586396).
\]
Univariate Bernstein bisection proves
\((1-y)^{10}[p(y/(1-y))-y/(1-y)]>0\) on \([0,1]\) after
expansion, so \(p(z)>\abs z\).
To compute \(M(v)=\E_u\tr p(G(v))\), take the orthonormal tangent frame
\[
 J=\begin{pmatrix}t&-z&y\\z&t&-x\\-y&x&t\\-x&-y&-z\end{pmatrix},
 \qquad Q_B=J^\top D^2B\,J+(B-u\cdot DB)I
\]
with Euclidean derivatives of the displayed polynomial extensions.
The entries have degree at most five, hence the integrand has
degree at most fifty. Reflecting a horizontal coordinate negates
only \(B_2\), and reversing \(t\) negates all terms except \(B_2\),
up to orthogonal conjugation of the tensors. By evenness of \(p\)
we obtain the full coordinate sign average using the two signs of
\(x\). This average also admits interchange of \(x,y\).

Use \((x,y,z,t)=(\sin\theta\sin\phi\sin\omega,
\sin\theta\sin\phi\cos\omega,\sin\theta\cos\phi,\cos\theta)\).
For the sign average, the sphere integral equals the full-period mean
with product weight \(2\sin^2\theta\cdot(\pi/2)\abs{\sin\phi}\cdot1\).
Replace the middle weight by
\(1+2\sum_{k=1}^{25}\cos(2k\phi)/(1-4k^2)\), which has the same
Fourier coefficients through degree fifty by direct integration.
The weighted degrees \(52,100,50\) are below the uniform grid sizes
\(56,104,56\), giving exact means on nodes \(2\pi j/n\).
The reduced indices are \(1,\ldots,14\), \(0,\ldots,26\) and
\(0,\ldots,7\), with multiplicities \(4,4,8\), halved on the
quadrant boundaries for the first two angles and at both endpoints
for the last. The omitted pole has zero weight. This gives 6048
terms including signs.

Put \(v=(\cos\alpha,\sin\alpha\cos\beta,\sin\alpha\sin\beta)\).
The trigonometric degrees of \(M\) are at most ten in each angle.
A uniform \(24\times24\) discrete Fourier transform recovers all
modes \(-10\le i,j\le10\) without aliasing. Reflection allows
\(v_2\mapsto-v_2\), and \((-\alpha,\beta+\pi)\) represents the
same point as \((\alpha,\beta)\). For computed coefficients
\(R_{ij}+\mathrm i I_{ij}\), the real part of the reconstruction has
Hessian operator norm bounded by
\(H_*=\sum_{i,j}(i^2+j^2)(\abs{R_{ij}}+\abs{I_{ij}})\).
The gradient vanishes at a maximum, so a uniform \(192\times192\)
grid misses it by at most \(\pi^2H_*/192^2\).
The computed grid maximum is below \(1.51581\), with \(H_*<3.241\).
Including the error below gives
\[
 M(v)<1.51581+10\cdot3.241/192^2+10^{-6}<1.517 .
\]

\paragraph{Rounding bounds.}
The arrays use arbitrary-precision integers with scale \(D=10^{30}\).
Machin's formula \(16\arctan(1/5)-4\arctan(1/239)\) with 32 terms
per series has error below \(10^{-42}\) before rounding to 39 decimal
places. Cosine through degree 48 on \([0,\pi]\) has remainder at most
\(4^{49}/49!<10^{-32}\). After rounding, sine and cosine errors are
below \(2/D\), coordinate errors for \(u,v\) below \(10/D\).
Summing the 25 middle-weight roundings and multiplying the three
normalized weights gives errors below \(1000/D\) per term. The computed
weights are nonnegative and sum to less than two.

In the frame formula each unnormalized entry has absolute coefficient
sum below \(20000\) (sixteen Hessian terms each below \(1000\), plus
the scalar term). Thus its gradient has \(\ell^1\) norm below
\(2\cdot10^5\) on the cube of radius \(1+10/D\).
The reciprocal normalizers are below four and rounded down within
\(1/D\) by integer square roots. The entry errors in \(C_i,G\) are
therefore below \(10^7/D,10^8/D\), respectively.
Computed entries of \(G\) have absolute value at most three, so both
operator norms are below ten and ordered eigenvalue errors are at
most \(3\cdot10^8/D\). On \([-10,10]\) the absolute coefficient
bounds give \(\abs p<3\cdot10^9\), \(\abs{p'}<4\cdot10^9\).
Newton's recurrence for the power traces of \(G^2\) uses exact
integer arithmetic after scaling. Including the final division,
each sample error is bounded by
\[
 2\cdot3\cdot4\cdot10^9\,\frac{3\cdot10^8}{D}
 +6048\cdot3\cdot3\cdot10^9\,\frac{1000}{D}+\frac1D<10^{-10}.
\]
The sample magnitudes are below two. Fourier averaging therefore gives
complex errors below \(10^{-9}\) per coefficient including trigonometric
rounding and division. The computed real and imaginary parts are
bounded by three, so \(10^{-6}\) covers all 441 errors and the final
grid evaluation. The Hessian bound applies directly to the computed
polynomial. This proves \eqref{eq:tetra-joint} and the proposition.
\end{proof}

\section{Completions of the ten arcs}\label{app:arcs}
\subsection{Independent regions and their stabilizers}
Here \(P,\mathcal Q,E,W_{I,j},\Omega_{I,j}\) have the meanings in
Section~\ref{sec:arcs}. Write \(U_0=U_4^{(1)}\). For every
\(q\in\mathcal Q\) choose \(q'\) on disjoint labels with the
same nonzero entries. At \(u=(q-q')/\sqrt2\) the orthant formula
gives \(X_{h_0}(u)=Pq/\sqrt2\). This direction has at least one zero
coordinate and the plane construction leaves the first derivatives
unchanged there. Thus \(E\subset U_0\cap K(64/125)\).
Set \(A=\mathcal B(E), J=\mathcal B(A)\). Every completion \(K'\)
satisfies \(J\subset K'\subset A\). By Lemma~\ref{lem:completion}
the supports satisfy \(h_A(u)+h_J(-u)=1\). Write
\(r=|u_+|, s=|u_-|\).

Write $n_+,n_-$ for the numbers of positive and negative coordinates
of $u$. We claim
\[
 h_A(u)=h_0(u)\quad\text{if}\quad n_-\le2\ \text{or}\ n_+=1 .
\]
If $s\ge r$ and $n_-\le2$, then $X_{h_0}(-u)$ is a center in $E$
so its ball supplies equality. If $n_+=1$ then $r\ge s$.
In the remaining cases let $a=u_+/r$, $b=u_-/r$, $T=\sum a_i=\sum b_i$.
Here $|b|\le1$ and $x=X_{h_0}(u)=Pa/\sqrt2$. One can express $b$
as a convex combination of disjoint-from-$a$ vectors $b_j\in\mathcal Q$
of sum $T$. For $n_+=1$ use the coordinate vectors. For $n_-\le2$
use the endpoints of the segment of sum $T$ cut out by the unit disk
on the two negative coordinates, or the single coordinate in the
one-dimensional case. These endpoints are nonnegative as $T\ge1$.
Thus $u$ is a positive multiple of an average of active ball normals
$x-Pb_j/\sqrt2$ at $x$. This proves the claim.

Apply the claim in both directions. All completions coincide in support
with $U_0$ on every zero-coordinate wall and whenever one sign occurs
just once. Their first derivatives coincide there too, by the envelope
inequalities and differentiability. Where $n_+=2,n_-=3$ we already
know $h_J=h_0\le h_K\le h_A$.

In a chamber with two positive coordinates $I$ and three negative
coordinates $N$, define
\[
 W_{I,j}=\{u\text{ in the chamber}:-u_j>\max_{i\in I}u_i\},
 \qquad j\in N,\qquad \Omega_{I,j}=W_{I,j}\cup(-W_{I,j}).
\]
There is at most one such $j$, since the positive sum equals the
absolute negative sum. The thirty open sets $\Omega_{I,j}$ are disjoint.

\lead{The intervening region is fixed.}
Outside their union in this chamber normalize the positive and absolute
negative coordinates to probability vectors $(p,1-p)$, $p\ge1/2$,
and $(q_1,q_2,q_3)$ with $q_i\le p$. The latter vector lies in the
convex hull of the permutations of $(p,1-p,0)$, by the vertices of
the capped triangle. Thus $r\ge s$, and after rescaling,
$u_-/r$ is a convex combination of vectors in $\mathcal Q$ of sum
$\sum u_+/r$ supported on $N$. The preceding active normal argument
gives $h_A=h_0$. This includes equality at the cutoff. Taking opposites,
\[
 h_J=h_K=h_A=h_0,\quad \nabla h_J=\nabla h_K=\nabla h_A=\nabla h_0
 \qquad\text{off }\bigcup_{I,j}\Omega_{I,j}.
\]

\lead{Independent gluing.}
On each $\Omega_{I,j}$ independently take the support of any width-one
completion of $E$. Use $h_0$ elsewhere. This gives a $C^{1,1}$ support
of width one containing $E$. Indeed the first jets coincide on all
interfaces. Subdivision along a shortest great arc gives a uniform
Lipschitz bound on the gradient because the interfaces lie on finitely
many great spheres. The matrix test holds a.e., and the glued support
majorizes $h_J$. The same argument gives the special endpoint $U_*$
by using $h_A$ on all $W_{I,j}$ and $h_J$ on their negatives.
This body has $S_5$ symmetry and width one by duality.

A useful equivalent definition of $U_*$ is to take $h_A$ on every
two-positive chamber, $h_J$ on its negative and $h_0$ elsewhere.
No freedom has been discarded when using thirty patches instead of ten
chamber pairs. A further decomposition along tied coordinates would
require control of first derivatives there.

Fix one $\Omega=\Omega_{I,j}$. The symmetry group of this patch in
$S_5$ is $L=S_I\times S_{N\setminus\{j\}}$, of order four. No
permutation can exchange its two halves. Write $D$ for the order-two
group generated by the simultaneous swap. For a restriction $f$ to
$\Omega$ of a completion of $E$, set
\[
 c(f)=V(U_0)+\frac{30}4\int_\Omega
 (f\det Q_f-h_0\det Q_{h_0})\,\dd\sigma.
\]
For $T\le L$, $b_T$ is the minimum of $c(f)$ among $T$-invariant
restrictions. Denote $b_L$ also by $b_4$, and the trivial case by $b_1$.
The family of completions is compact in support norm, since $J\subset
K\subset A$. The cost is continuous because it is $30$ times the volume
of a single replacement minus $29V(U_0)$. Thus minima are attained.

For $G\le S_5$ choose one patch in each orbit. Transport its stabilizer
to the fixed patch, obtaining $T_i\le L$. Transport is unambiguous up to
conjugation in $L$. The exact formula is
\[
 m_G(E)=\frac1{30}\sum_i |\text{orbit}_i|\, b_{T_i}.
\]
Indeed every invariant completion has volume equal to the average of
the thirty costs. Conversely an invariant restriction under the
stabilizer can be transported to its entire orbit without ambiguity.
The gluing theorem realizes all these choices simultaneously.

For $S_5$ there is one orbit. For $A_5$ there is also just one, with
stabilizer $D$. For $A_4$ the cases are
\[
\begin{array}{lcc}
\toprule
\text{Role of label 5} & \text{orbit size}&\text{stabilizer}\\
\midrule
5=j &6&D\\
5\in I &12&1\\
5\in N\setminus\{j\}&12&1\\
\bottomrule
\end{array}
\]
Indeed the simultaneous swap fixes only $j$. This proves the three identities in Theorem~\ref{thm:patch}. In particular $m_{A_5}(E)-m_{A_4}(E)
=\tfrac45(b_D-b_1)$.

Taking the trivial group in the same argument identifies
the unconstrained patch cost with \(b_1\).
Here and below, unless the context indicates a vector norm,
\(V\) denotes four-volume.

\subsection{Active centers of the outer envelope}
We abbreviate \(X_{h_A},Q_{h_A}\) to \(X_A,Q_A\), and do the same
for \(J\).

For $x=X_A(u)$ call $q\in\mathcal Q$ active if $|x-Pq/\sqrt2|=1$.
We claim that every active $q$ has support only at indices with
$u_i\le0$. The statement applies to the entire sphere.

Sort $x_1\le\cdots\le x_5$. At fixed $T=\sum q_i$ the two weights
$c\ge d\ge0$ go on the smallest coordinates by rearrangement, with
ties allowed. Maximizing squared distance is minimizing
\[
 T^2/10+\big((x_1+x_2)T+(x_1-x_2)\sqrt{2-T^2}\big)/\sqrt2,
 \qquad 1\le T\le\sqrt2.
\]
This function is strictly convex, so all active centers have the same
$T$. Put $w=\sqrt2 x+(T/5)\mathbf1$. On every index used by an active
center, $w_i\le0$. In fact for $c>d>0$ differentiation on the arc gives
$d w_1=c w_2$, which implies the assertion since $w_1\le w_2$.
For $c=d$ the left derivative tends to positive infinity unless
$x_1=x_2$. With equality the left derivative is $w_1=w_2\le0$.
For $d=0$ a positive $w_1$ would make $w$ a strictly positive probability
vector, contradicting $|w-e_1|^2=2$. Ties allow all active placements.

The normal $u$ is in the positive hull of the active normals. Indeed
their convex hull is compact and separated from zero by the strict
interior point $0$. If positive generation fails, separate $u$ from
the closed cone, then add a small strictly inward direction to the
separator. The resulting direction increases $u\cdot x$ and decreases
all active squared distances strictly. Compactness, first on a
neighborhood of the active set and then on its complement, yields a
feasible small step, impossible. Thus for some active barycenter $m$
and $\lambda>0$ we have
\[
 x-Pm/\sqrt2=\lambda u,\qquad \sqrt2\lambda u=w-m.
\]
This proves the claim.

\subsection{The first volume difference}
For the ten prescribed arcs, take $A=\mathcal B(E)$ and
$J=\mathcal B(A)$ as above. Write $W=W_{I,j}$.
Every completion contains $J$. On $W$ the support of $J$ is $h_0$,
and on $-W$ it is $h_{U_*}$. We obtain the common bound
\[
 0\le b_4-b_1\le V(U_*)-V(J)<.000001610141 .
\]
In fact the last difference lies between $.000001610128$ and
$.000001610141$. Only directions with two positive coordinates
contribute. We compute the two positive contributions to the difference
separately.

\lead{The full-rank branch of the outer envelope.}
Up to ordering, take the raw normal and notation
\[
 n=((T+u)/2,(T-u)/2,-1,-v,-w),\quad
 T=1+v+w,\quad 0<w<v<1 .
\]
Write $S=1+v^2$, $R^2=|n|^2=S+w^2+(T^2+u^2)/2$, $u>0$.
On a full-measure set, $Q_A$ can be invertible only if the supporting
point has a unique outer normal. Otherwise $X_A$ is constant along a
nontrivial arc of its normal cone and has a kernel. With a unique
normal there is an active center $Pq/\sqrt2$ such that
$X_A=Pq/\sqrt2+n/R$. The center uses only negative indices by the
active-center lemma. Among unit centers on those indices, $q$ must
maximize the scalar product with $(1,v,w)$, since testing any other
center $z$ gives $(n/R)\cdot(z-Pq/\sqrt2)\ge|z-Pq/\sqrt2|^2/2$. Thus
$q=(1,v,0)/\sqrt S$ on those indices.

Conversely, at this proposed support point the two used coordinates
must be the smallest, in the indicated order. Precisely the condition is
\[
 w\le v\left(1-\frac{R}{\sqrt{2S}}\right).
\]
Indeed add the common centering constant to all coordinates of the
point. The three entries become
$-(1,v)(1/R-1/\sqrt{2S})$ and $-w/R$.
If the condition holds, the prescribed center gives the largest
distance among all arc centers. To see this, place the larger weight
on the smallest coordinate and the second on the next. The squared
distance is maximized by minimizing the strictly convex function of
the sum of the weights in the active-center lemma. Its derivative
vanishes at this pair, since the two shifted entries are proportional
to the weights. Thus the proposed support point is feasible.

\subsection{Integration of the single-center region}
Put $H=\sqrt{S/2}/R$. On the strict branch just obtained, the unit
support is $1-H$. The subtracted norm in the homogeneous extension
has Hessian of rank one, so
\[
 \det Q_A=1-\frac{1-(1-v)^2/(5S)}{2H}.
\]
Indeed the unit vector in the two used coordinates perpendicular to
$(1,v)$ has squared norm $1-(1-v)^2/(5S)$ after projection to $\HH$,
and is still perpendicular to $n$. Equality in the branch test is a
null set. The test implies $R^2<2S$, hence $u^2<(1-v)^2$.
Set $u=(1-v)t$, $w=vz$ and
\[
 b=8+2v+10v^2,\quad k=4+v^2,\quad c=(1-v)^2(1-t^2),
 \qquad z_0=\frac{2c}{b+\sqrt{b^2-4kc}} .
\]
The test becomes $c-bz+kz^2\ge0$, or $0\le z\le z_0$ in the unit
interval. With $z=z_0 y$, the contribution from $U_*$ is the integral
over the unit cube in $v,t,y$ of
\[
 15\sqrt5\,v(1-v)z_0\,\frac{1-H}{R^4}
 \left(1-\frac{1-(1-v)^2/(5S)}{2H}\right).
\]
Here the radial Jacobian for $u,v,w$ is $\sqrt5/(2R^4)$, by the
determinant of $n$ and its three partials. There are $120$ orderings
and a factor $1/4$ in volume. For $J$ the contribution is exactly the
three-coordinate term of the calculation of Proposition~\ref{prop:plane-cut}. Indeed if the
positive pair has larger norm the curvature is singular, while the
reverse inequality gives the term denoted there by $M_3$.

\lead{Error bound.}
Vary one cube variable at a time on the filled Bernstein ellipse of
parameter $3/2$, within $.21$ of $[0,1]$. Then
$\Re b>7.13$, $|k|<5.47$, $|c|<1.47$ and $|4kc/b^2|<.64$.
Use $b\sqrt{1-4kc/b^2}$ for the radical, giving $|z_0|<.26$.
Consequently $|w|<.32$, $|\Im T|<.53$, $|\Im u|\le.21$,
$\Re R^2>.69$, $|R^2|<7$, $\Re S>.95$, $|S|<2.47$.
The integrand is analytic and bounded in modulus by $500$, using
separate square roots of $S$ and $R^2$. The error of order-$44$
tensor Gauss quadrature is at most
$12\cdot500(3/2)^{-87}/(.5)$ by the Chebyshev estimate in Proposition~\ref{prop:plane-cut}. The script \texttt{d9shell.py} imports \texttt{v7vol.py}
for its outward arithmetic, Legendre nodes and $M_3$ term.

\subsection{Volume forced by the width condition}
Let $K$ be any completion of $E$ and write $G=h_A-h_J$. Since $J\subset K$, the first variation along
$(1-\lambda)J+\lambda K$ (Minkowski interpolation) gives
\[
 V(K)-V(J)\ge \tfrac14\int (h_K-h_J)\det Q_J\,\dd\sigma .
\]
Indeed the determinant along the segment is at least
$(1-\lambda)^3\det Q_J$. The two opposite increments of support are
nonnegative and sum to $G$. Thus the last bound is at least the integral
over the thirty positive patches of
\[
 \tfrac14 G\,\min\{\det Q_{h_0},\det(I-Q_A)\}.
\]
We give a lower certificate $.00000017934$ for this quantity. Together
with the shell estimate this yields $b_4-b_1<.000001431$.

\lead{Coordinates and active centers.}
Use the raw normal
$n=(p,1-p,-q,-(h+z)/2,-(h-z)/2)$,
where $1/2<p<q<1$, $h=1-q$, $0<z<h$. Set
\[
 A_0=p^2+(1-p)^2,\quad B=q^2+(h^2+z^2)/2,\quad
 R^2=A_0+B,\quad r=R|_{z=0}.
\]
Let $Z\in(0,h)$ be the unique solution of
$8q^2 Z^2=(h+Z)^2(r^2-3Z^2/2)$.
Divide by $(h+Z)^2$ for monotonicity and use $A_0<q^2+h^2$
at the upper endpoint. Use subscript 1 for $z=Z$, set
$d=\sqrt2 Z/R_1$, $c=\sqrt{1-d^2}$.
Then $qd/c=(h+Z)/2$ and $0<d<c$.

For the lower estimate we use only $0<z<Z$ and $B>A_0$. Write $y=z/Z$.
The two active centers correspond on the negative indices to
$(c,d,0)$ and $(c,0,d)$. More explicitly let $m$ be their weight
vector average with probabilities $(1+y)/2,(1-y)/2$, extended by
zeros in the positive indices. Then
\[
 X_A(n/R)=Pm/\sqrt2+n/R_1 .
\]
Indeed both center distances equal one, since
$R^2/R_1^2=1-d^2(1-y^2)/4$.
After adding the common centering constant, the last two coordinates
equal $(Z-h)/(2R_1)<0$, and the preceding coordinate is $c/d$ times
that value. The minimizing placement and derivative test of the
active-center lemma therefore prove feasibility. The weighted sum of
the two active normals is $n/R_1$, giving the support claim.

\subsection{The two active centers}
On this branch the homogeneous support is
$r\alpha-(qc+hd/2)/\sqrt2$, with $c=\cos\theta$, $d=\sin\theta$,
$\alpha=\sqrt{1-d^2/4}$. Its partial derivative in $\theta$ vanishes.
For the Hessian project the normal to the subspace of equal last two
entries, writing that projection as $\ell\omega$ with $\ell=r/R$.
The support there is $\ell[\alpha+P(0,0,c,d/2,d/2)\cdot\omega/\sqrt2]$.
Implicit differentiation of the stationary value subtracts a rank-one
matrix from the two-dimensional tangential block $\alpha I/\ell$.
Thus $Q_A$ has eigenvalues $0,\mu,\mu-\kappa/\ell$, where
\[
 \mu=R/R_1,\quad
 \kappa=\frac{(1+d^2)/4-(c-d)^2/10-(\alpha')^2}
 {\alpha''+(qc+hd/2)/(\sqrt2 r)},\]\[
 \alpha'=-cd/(4\alpha),\quad
 \alpha''=-(1-2d^2)/(4\alpha)-(\alpha')^2/\alpha .
\]
The numerator is the squared projected mixed derivative, removing
the constant vector and $\omega$. The denominator is positive since
the second derivative in $d$ of $\sqrt2$ times the raw support
expression is $q/c^3-r/(2-d^2/2)^{3/2}>0$, using $q>1/2$, $r\le\sqrt2$.
Consequently the two determinants have respective lower bounds
\[
 \frac{B-A_0}{4B}\,\frac{3-1/B}{5},\qquad
 \frac{Z^2(1-y^2)}{4R_1^2}\,\kappa .
\]
The first uses the orthant formula $(1-g)(1-g(2+1/B)/5)$ with
$g=R/\sqrt{2B}$. For the second use $1-\mu\ge(1-\mu^2)/2$.
Finally $RG$ is a constant plus $\sqrt{B/2}-\sqrt{A_0+B}$.
At $Z$ it is the difference of two square roots from the single
active center. Rationalize this difference and integrate the derivative
from $B$ to $B_1$ to get
\[
 G\ge\frac1{R_1}\left[\frac{(h-Z)^2}{8\sqrt{2B_1}}
 +\frac{(B_1-B)(B_1+B-2A_0)}
 {4\sqrt{2B_1}R_1(\sqrt{2B_1}+R_1)}\right].
\]
The script \texttt{d9lower.py} integrates the lower bounds times
$15\sqrt5 Z/R_1^4$ in $p,q,y$ (120 orderings, radial Jacobian
$\sqrt5/(2R^4)$ and factor $1/4$). It uses cells of widths
$1/280,1/280,1/36$, discarding uncertified cells. Bisection bounds
$Z$ by opposite extrema of $q,h,r$ in its monotone equation.
In $\kappa$ the denominator is bounded above by dropping the negative
square and replacing $\alpha$ by one in the first term of $\alpha''$.
All operations use the outward integer arithmetic of the orthant script.

\subsection{The second volume difference}
We now certify
\[
 .000001578634<V(U_0)-V(J)<.000001578678 .
\]
The two enclosures imply
$3.1450\cdot10^{-8}<V(U_*)-V(U_0)<3.1507\cdot10^{-8}$.
Also $V(U_0)-b_1<.000001399378$ by the common lower bound.

Use $p,q,z,A_0,B,R,r$ from the forced-area calculation, now on the
whole ordered region
\[
 1/2<p<1,\quad 1/3<q<1,\quad 0<z<\min(3q-1,1-q).
\]
Only the negative side of these directions contributes to
$V(U_0)-V(J)$. Its $U_0$ contribution is exactly the $M_2$ term of the
orthant certificate, including both rows. For $J$ the integrand in
$dp\,dq\,dz$ is
$15\sqrt5(1-h_A)\det(I-Q_A)/R^4$ at the unit normal $n/R$.
We express it on three unit cubes $(x,t,y)$.

\lead{Two fixed regions.}
For $q<p$ use $p=(1+x)/2$ and the two rows
\[
 \begin{array}{c|c|c}
 q&z&\text{Jacobian}\\ \hline
 (2+t)/6&ty/2&t/24\\
 (1+xt)/2&(1-q)y&x(1-q)/4 .
 \end{array}
\]
Here $h_A=H=\sqrt{A_0/2}/R$ and the determinant is
$1-(3+1/A_0)/(10H)$.

\lead{The moving region.}
For $q>p$, only $z<Z$ contributes. Above $Z$ the full-rank branch
test of the first shell applies because
$8q^2 z^2>(1-q+z)^2(r^2-3z^2/2)$, precisely the single-center test
after rescaling. On that branch $I-Q_A$ has rank one.
Below $Z$ put $k=d/c$ as in the forced-area calculation. Its active
center formula uses no condition on $B-A_0$. It gives
\[
 (1+2k)q-1=mr=Z,\qquad U=\sqrt{2+3k^2/2},\qquad m=k/U.
\]
At fixed $p$ the parameter $k$ goes from $0$ to $(1-p)/p$ as $q$
decreases from $1$ to $p$. Indeed the left side minus $mr$ has
positive partial derivatives in $q$ and $k$, using
$\partial_q r=(3q-1)/(2r)\le1$ and
$q-r/U^3>0$. Both endpoints follow by substitution.

\subsection{Removing the angular parameter}
Take $p=1/(1+x)$, $k=xt$, $z=mry$. The following expressions solve
the positive quadratic for $r$ in the form
\begin{gather*}
 g=\frac1{1+2k},\quad v=mg,\quad w=(1-k)g,\quad b=1-3v^2/2,\\
 L=\sqrt{b[A_0+(1+2k^2)g^2]+w^2v^2},
\qquad r=\frac{wv+L}{b},\quad q=g+vr .
\end{gather*}
In particular $b>0$ since $v\le1/(3\sqrt2)$.
Set $D_0=q-r/U^3$, $c=1/\sqrt{1+k^2}$, $d=kc$ and
$N=(1+d^2)/4-(c-d)^2/10-(\alpha')^2$.
The differentiation identities
\[
 |\partial_k q|=2D_0gr/L,\qquad
 \alpha''+(qc+(1-q)d/2)/(\sqrt2 r)=D_0/(\sqrt2 r c)
\]
follow from the implicit equation and its angular derivative. Thus
the potentially small denominator in $\kappa$ cancels. Set
$\lambda=R/r=\sqrt{1+m^2y^2/2}$,
$e=1-\lambda/\sqrt{1+m^2/2}$ and
$a=\alpha-(qc+(1-q)d/2)/(\sqrt2 r)$.
The transformed integrand is
\[
 \frac{15\sqrt5\,x}{(1+x)^2}\,\frac{2mg}{Lr^2}
 (1-a/\lambda)\,\frac{e}{\lambda^4}
 \left(eD_0+\sqrt2 r c N\lambda\right).
\]

\lead{Verification.}
The script \texttt{d9neg.py} uses \texttt{v7vol.py} for the
orthant term and the real interval quadrature. The fixed rows use
orders $(52,52,52)$ with ellipse parameters $(1.5,1.5,1.5)$.
The moving row uses $(154,122,30)$ with $(1.14,1.18,2)$.
The code bounds each analytic continuation, one variable at a time,
by $10^5$ and pads each row by
$4\cdot10^5\sum_j\rho_j^{1-2n_j}/(\rho_j-1)$.

For this check subdivide the unit cube and enlarge the tested
coordinate disk by $(\rho_j-\rho_j^{-1})/4$, covering the scaled ellipse.
The disk arithmetic uses real centers and radii on the $10^{-20}$ grid.
Products use the triangle inequality. Quotients about $a/b$ have
radius $(r_a+|a/b|r_b)/(|b|-r_b)$, with the denominator positive.
Square roots about $\sqrt a$ have radius
$r_a/(\sqrt a+\sqrt{a-r_a})$ for $a>r_a$.
The code rounds centers down, includes their error in the radius
and uses integer square roots. Every disk test succeeds after
subdivision, proving the required analytic bounds without assumptions
about complex branch choices.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:patch}]
The estimate for the second volume difference and the positive
integral give
\begin{align*}
 b_1 &\ge V(J)+0.00000017934\\
     &>0.2218360542859239-0.000001578678+0.00000017934\\
     &>0.2218346549 .
\end{align*}
Using \(K(64/125)\) for \(b_4\) first gives \(b_4<0.2218352579\),
hence \(b_4-b_1<6.03\cdot10^{-7}\). The body \(K_*\) of
Theorem~\ref{th:fan} reduces this difference to less than
\(5.101\cdot10^{-7}\), and Theorem~\ref{th:endpoint} gives the stated
improvement.
The intermediate inequalities are by inclusion.
\end{proof}

\begin{remark}
The two volume differences also show \(V(U_*)>V(U_0)\).
Independent choices of the two endpoints in each of the thirty
regions give volume at least \(V(U_0)\), by additivity.
Allowing a separate Minkowski interpolation in each region does
not improve this value, by concavity of the fourth root of volume
in each parameter. The plane cut is outside this family.
\end{remark}

\section{Local comparison and global first variation under simplex symmetry}
\label{app:local}

Use the permutation action on $\mathbf1^\perp\subset\R^5$ and let
$\mathcal C=\{u\in\sph:u_1<\cdots<u_5\}$. A function is alternating
if $f(gu)=\operatorname{sgn}(g)f(u)$ for $g\in S_5$. Extend functions
on $\sph$ by positive homogeneity of degree one, with value zero at
the origin.

\begin{theorem}\label{thm:local}
Let $\mathcal F$ be compact in the uniform norm and consist of
continuous odd alternating functions of uniform norm one, each
$C^2$ on $\mathcal C$. There exist $\gamma,\epsilon,\delta>0$ with
the following property. For an $A_5$-invariant support function $h$
of width one and a transposition $\tau$, put
$w=(h-h\circ\tau)/2$ and $a=\norm{w}_\infty$. Then
\[
 0<a\le\epsilon,\qquad
 \operatorname{dist}_\infty(w/a,\mathcal F)\le\delta
 \quad\Longrightarrow\quad \Vol(K_h)\ge m_{S_5}+\gamma a,
\]
where $K_h$ is the body with support $h$.
\end{theorem}

The estimate imposes no regularity beyond width one on the invariant
part $s=h-w$. It leaves open the global equality $m_{A_5}=m_{S_5}$.
In particular the constants need not be uniform over all profiles.

Write $V(h)=\Vol(K_h)$, $X_h(u)=h(u)u+\nabla h(u)$,
$S_h=(\det Q_h)\,\dd\sigma$ and $\nu_h=(-I)_\#S_h$, with ordinary
spherical area $\sigma$. We use the surface area measure $S_h$,
its weak continuity, Minkowski's first inequality and the mixed
volume first variation \cite{schneider}. The density formula follows
as in \eqref{eq:support-integrals} by rotation smoothing, which
converges in $W^{2,p}$ for finite $p$ since $h$ is $C^{1,1}$.
Width one gives $X_h(u)-X_h(-u)=u$ and $Q_h(-u)=I-Q_h(u)$ a.e.
For either $A_5$ or $S_5$, the only fixed vector in $H_4$ is zero
by transitivity on the five labels. Hence every invariant body's
circumcenter is already zero, and both classes are compact by the
argument in Section~\ref{sec:main-results}.

\subsection{Saturation at a symmetric minimum}

Duan and Zhang \cite[Lemma~4.1]{duan-zhang} state the corresponding
necessary condition for an unrestricted minimizer in terms of the
radii of the Wigner caustic. At width one the centered curvature
matrix is $Q_h-\tfrac12 I$. An eigenvalue of absolute value $1/2$
therefore corresponds to an eigenvalue $0$ or $1$ of $Q_h$.
The symmetry constraint requires a variation that preserves the
group action. We give the argument here. The typical curvature
properties in \cite{barany-schneider} concern Baire category and
do not imply the assertion for a minimizer.

\begin{lemma}\label{lem:local-saturation}
If $h$ attains $m_{S_5}$, then $S_h\perp\nu_h$, equivalently
$\det Q_h\,\det(I-Q_h)=0$ almost everywhere.
\end{lemma}
\begin{proof}
Suppose the product is positive on a set of positive measure. Choose
$u$ there with $X_h$ differentiable at $u,-u$, both Lebesgue points
of the curvature matrices, and with $S_5u$ disjoint from $-S_5u$.
The last exclusion removes only finitely many proper subspaces
since no permutation acts as $-I$ on $\mathbf1^\perp$. Exchange
the antipodes if necessary so that $\det Q_h(u)\ge\det Q_h(-u)$.
Put $x=X_h(u)$ and $y=X_h(-u)=x-u$. Both boundary points have
unique normals, since a second normal would give a nonconstant
normal arc with constant $X_h$, contrary to invertibility of its
derivative. The unit ball about $y$ thus touches $K_h$ only at $x$,
since every unit chord from $y$ determines a normal at $y$.

For small $\rho>0$ cut $K_h$ by $z\cdot v\le h(v)-\rho$ for all
$v\in S_5u$, obtaining $F$. Let $A=\mathcal B(F)$, and use the
invariant completion $M=(A+\mathcal B(A))/2$ of Lemma~\ref{lem:completion}.
Put $b=h_A-h$ and $\psi=h_M-h=(b-b\circ(-I))/2$. Since $K_h\subset A$
and $(1-\rho/h(u))K_h\subset F$, we have
$0\le b(-v)\le\rho h(v)/h(u)$ for all $v$. Here the origin is
interior by averaging an interior point over the group.
If $b(-v)>0$ then $X_h(v)$ was cut away. For the cut at $u$,
$\abs{X_h(v)-y}\le1$ gives $\abs{X_h(v)-x}^2<2\rho$.
Uniqueness of the normal at $x$ first gives $v\to u$, then
invertibility of the derivative gives $\abs{v-u}=O(\sqrt\rho)$.
Thus $b(-\cdot)$ is supported in caps of radius $O(\sqrt\rho)$
about the orbit.

Choose $\lambda_{\max}(Q_h(u))<\mu<1$. The second order expansion at
$u$ gives $h(v)\le x\cdot v+\mu(1-u\cdot v)$ near $u$. Testing in
the direction of $z-x+\mu u$ puts $K_h$ near $x$ in the ball of
radius $\mu$ about $x-\mu u$. For $z\in F$ near $x$ this gives
$1-\abs{z-y}^2\ge2(1-\mu)\rho$. Away from $x$ there is a fixed
positive margin. Hence $y-c_0\rho u\in A$ for a constant $c_0>0$,
so $b(-v)\ge(1+c_0\rho)u\cdot v-1$. The opposite orbits are disjoint.
It follows that $\abs{\psi}\ge c_1\rho$ on a cap of radius
$c_2\sqrt\rho$ about $u$ for positive constants $c_1,c_2$.

Use a concentric cap $D$ of radius twice the localization radius.
Dirichlet Poincar\'e on $D$ gives
$\int_D\abs{\nabla\psi}^2\,\dd\sigma\ge c_3\rho^{5/2}$, while
$\int_{\sph}\psi^2\,\dd\sigma=O(\rho^{7/2})$. The amplitude and the
uniform Hessian bound give $\norm{\nabla\psi}_\infty=O(\sqrt\rho)$
by taking differences along geodesics of length $\sqrt\rho$.
For $V_t=V(h+t\psi)$, Lebesgue differentiation at the orbit gives
\[
 V'_0=\tfrac12\int b(-v)[\det Q_h(-v)-\det Q_h(v)]\,\dd\sigma(v)
 \le o(\rho^{5/2}).
\]
With $C_t=\operatorname{cof}Q_{h+t\psi}$ the second variation is
\[
 V''_t=\int\big(\psi^2\tr C_t-\ip{C_t\nabla\psi}{\nabla\psi}\big)
 \,\dd\sigma .
\]
Indeed differentiate the first variation and integrate by parts.
For smooth supports the cofactor is divergence free by the Codazzi
identity for $Q$ and $\operatorname{cof}Q=\sigma_2(Q)I-(\tr Q)Q+Q^2$,
where $\sigma_2$ is the second elementary symmetric function.
Simultaneous smoothing gives the formula by $W^{2,p}$ convergence
and polynomial dependence on $t$.

On $D$, $Q_h$ is bounded below by a fixed positive multiple of $I$
except on a set of area $o(\rho^{3/2})$, carrying $o(\rho^{5/2})$
gradient energy. For $0\le t\le1/2$, $Q_{h+t\psi}\ge Q_h/2$, so
$C_t$ also has a positive lower bound there off this set. Everywhere
$0\le C_t\le I$ a.e. Hence $V''_t\le-c_4\rho^{5/2}$ on this half
segment and $V_{1/2}<V_0$, contradicting minimality.
\end{proof}

\subsection{A measure on active diameter pairs}

For the three-dimensional equilibrium on diameters see
\cite[Proposition~3.1]{Liu2026}. For a tetrahedrally symmetric minimum,
\cite[Lemma~3]{Prymak2026} treats set-valued velocity fields.
Here we retain the normal labels and also estimate the defect away
from the minimum.

For an $S_5$-invariant support $s$ of width one put $m=m_{S_5}$.
Choose a width-one body $T$ maximizing $\int h_T\,\dd\nu_s$.
We may take $T$ invariant by group averaging and compactness.
Width one and Minkowski's first inequality give
\[
 0\le D_s:=\int(h_T-s)\,\dd\nu_s=\int(s-h_T)\,\dd S_s
 \le 4V(s)-4V(s)^{3/4}m^{1/4}.
\]
When $V(s)=m$, equality forces $T=K_s$ since width fixes the scale
and invariance fixes translation.

Write $X=X_{h_T}$. It maximizes $\ell(Z)=\int u\cdot Z(u)\,\dd\nu_s$
over continuous assignments $Z$ on $\sph$ satisfying
$q_Z(u,v)=(\abs{Z(u)-Z(v)}^2-1)/2\le0$. Indeed the image of any such
assignment has a width-one completion by Lemma~\ref{lem:completion}.
There is a symmetric positive measure $\pi$ on $\sph\times\sph$ such
that, writing $e=X(u)-X(v)$, we have
\begin{equation}\label{eq:local-stress}
 \abs{e}=1\quad\pi\text{-a.e.},\qquad
 \int b(u)\cdot e\,\dd\pi=\int b(u)\cdot u\,\dd\nu_s
\end{equation}
for every continuous vector field $b$ with values in $\mathbf1^\perp$.
To see this, separate the origin from the open convex set of pairs
$(q,r)\in C(\sph\times\sph)\times\R$ with $q>q_Z$ and
$r>\ell(X)-\ell(Z)$ for some $Z$. The separating functional is
nonnegative on positive pairs. Its scalar coefficient is positive
since $q_0<0$, so normalize it to one. By the Riesz representation
theorem the other coefficient is a positive measure $\eta$.
Then $\int q_Z\,\dd\eta+\ell(X)-\ell(Z)\ge0$ with equality at $X$.
This gives activity, and differentiation at $X$ gives
\eqref{eq:local-stress} with $\pi=\eta+\eta^\top$.

Since $\abs{e-u}\le1$ by $X(u)-u\in T$, we have $1/2\le u\cdot e\le1$
on active pairs. Thus $\nu_s\le\pi_1\le2\nu_s$ for the first marginal.
For $B_s(u,e)=s(e)-X_s(u)\cdot e\ge0$ we obtain
\begin{equation}\label{eq:local-gap}
 \int B_s(u,e)\,\dd\pi=D_s .
\end{equation}
Indeed $h_T(e)=X(u)\cdot e$ on active pairs and the law of $e$ is
even, so $s(e)$ and $h_T(e)$ have the same integral. Apply
\eqref{eq:local-stress} to $X$ and $X_s$.

At a minimum $s$, every such measure assigns zero mass to $e=u$.
For $\nu_s$-almost all $u$, $X_s(-u)$ has a unique normal by the
definition of surface area measure. Thus $e=u$ forces $v=-u$
almost everywhere. The restriction of $\pi$ to this graph is
symmetric, so its first marginal is dominated by both $2\nu_s$ and
$2S_s$. Lemma~\ref{lem:local-saturation} makes that marginal zero.

We also need that $S_s+\nu_s$ has full support. At almost every $u$
the derivatives at the two antipodes are $Q_s(u)$ and $I-Q_s(u)$.
If $X_s(u),X_s(-u)$ both had additional unit normals $p,r$,
respectively, constancy on the normal arcs would give
$Q_s(u)Pp=(I-Q_s(u))Pr=0$, where $P$ projects onto $u^\perp$.
Thus $Pp\cdot Pr=0$. Yet the two points $X_s(u)-p,X_s(-u)-r$
belong to the body, so $\abs{u-p+r}\le1$ gives
$Pp\cdot Pr\ge(1-u\cdot p)(1+u\cdot r)>0$. Hence one endpoint
has a unique normal. Such a normal lies in the support of the area
measure, since normals at nearby boundary points converge to it
and every relative boundary neighborhood has positive area.

\subsection{Passage to the limit}

\begin{proof}[Proof of Theorem~\ref{thm:local}]
If the conclusion fails, take all three constants equal to $1/j$
and choose violations $h_j=s_j+w_j$. Both $s_j\pm w_j$ are supports
of width one, being images of $h_j$, and $s_j$ is invariant under
$S_5$. Pass to subsequences with $s_j\to h_*$ and
$f_j=w_j/a_j\to f\in\mathcal F$ uniformly. The first variation
along the Minkowski segment gives
\[
 \frac{V(h_j)-V(s_j)}{a_j}
 =\int_0^1\int f_j\,\dd S_{s_j+t w_j}\,\dd t
 \longrightarrow\int f\,\dd S_{h_*}=0
\]
by weak continuity, bounded masses and alternation. Thus
$0\le V(s_j)-m=o(a_j)$, $V(h_*)=m$ and $D_{s_j}=o(a_j)$.
The maximizing invariant bodies $T_j$ converge to $K_{h_*}$ since
every subsequential limit maximizes at $h_*$ and is unique there.
Their support points converge uniformly by compactness and uniqueness.
The bounded measures $\pi_j$ have a weakly convergent subsequence.
Its limit $\pi$ obeys \eqref{eq:local-stress} at $h_*$, including
activity, and hence $e\ne u$ almost everywhere.

For $z=(1-t)u+te$ with $0\le t\le1$ the convexity of $s_j\pm w_j$
and the supporting plane of $s_j$ at $u$ imply
\[
 \abs{(1-t)w_j(u)+tw_j(e)-w_j(z)}
 \le(1-t)s_j(u)+ts_j(e)-s_j(z)\le tB_{s_j}(u,e).
\]
Integrate at $e=X_{h_{T_j}}(u)-X_{h_{T_j}}(v)$ and divide by $a_j$.
By \eqref{eq:local-gap} the result tends to zero. Uniform convergence
and weak convergence therefore give
$f((1-t)u+te)=(1-t)f(u)+tf(e)$ on the support of $\pi$ for every
$t$, by continuity. Oddness gives the same equality on negating
both endpoints.

Take the section $z_5-z_1=1$ of the cone on $\mathcal C$. Its closure
is compact and $f$ vanishes on its boundary by alternation.
After possibly changing sign, $f$ is positive somewhere inside.
For small $\eta>0$, $f(z)+\eta\abs{z}^2$ has an interior maximum,
so the affine Hessian of $f$ is negative definite on an open ball
in the section. By full support of $S_{h_*}+\nu_{h_*}$ and
$\pi_1\ge\nu_{h_*}$, a pair in the support of $\pi$ with $e\ne u$
starts in the cone over this ball, possibly after simultaneous
negation. Since $u\cdot e\ge1/2$, the two directions are independent.
By homogeneity the segment identity makes $f$ linear on their positive
span. Its intersection with the ball contains a nontrivial segment,
contradicting strict concavity there.
\end{proof}

\subsection{A global comparison of reflected area measures}
\label{sec:reflect}

Here the estimates have no profile or smallness restriction.
They concern a different quantity from the volume excess in
Theorem~\ref{thm:local}. For an $A_5$-invariant support $h$ of width
one let $\tilde h=h\circ\tau$ for a transposition $\tau$, and put
\[
 B(h)=\int_{\sph}\min\{\det Q_{\tilde h}(u),\det(I-Q_h(u))\}\,\dd\sigma(u).
\]
This is the common mass of the area measures of the reflected body
and of $-K_h$. All odd permutations give the same $\tilde h$.
The mass is unchanged on interchanging the two sheets, by a change
of variables.

\begin{proposition}\label{prop:overlap}
Let $D$ be the diameter of the closed section $z_5-z_1=1$ of the
sorted cone in $\mathbf1^\perp$. For $a=\|h-\tilde h\|_\infty$,
\[
 B(h)\ge\frac{\sqrt2\pi}{3D^3}a^3,\qquad
 m_{S_5}-V(h)\le \frac{\pi^2}{8}
 \left(\frac{3D^3B(h)}{\sqrt2\pi}\right)^{1/3}.
\]
In particular $m_{A_5}=m_{S_5}$ if and only if some $A_5$ minimizer
has $B(h)=0$.
\end{proposition}
\begin{proof}
The homogeneous difference $f=h-\tilde h$ is alternating, hence
vanishes on every wall. If $a>0$, choose the order of the sheets so
that at a point $x_0$ of the open section $f(x_0)\ge a/\sqrt2$.
Indeed one can first sort a unit maximizer of $|f|$ and then divide
by its coordinate range, which is at most $\sqrt2$.
For every slope $p$ tangent to the section with
$|p|<a/(\sqrt2D)$ the maximum of $f(x)-p\cdot x$ is interior.
The gradient on the section is Lipschitz. Its image of the exceptional
null set of failure of twice differentiability is null. Thus the area
formula \cite{evans} on the set where $D^2f\preceq0$ gives
\[
 \frac{4\pi}3\left(\frac{a}{\sqrt2D}\right)^3
 \le\int_{\{D^2 f\preceq0\}}\det(-D^2 f)\,\dd x .
\]
Write $u=x/|x|$, $\ell=1/\sqrt2$ for the distance of the plane from
zero, and $P$ for orthogonal projection of its tangent space to
$u^\perp$. Then $|\det P|=\ell/|x|$,
$D^2f=|x|^{-1}P^\top Q_f P$ and
$\dd\sigma=\ell|x|^{-4}\dd x$. On this set
$0\preceq-Q_f\preceq Q_{\tilde h}, I-Q_h$. The last integral is at
most $B(h)$ since $\ell/|x|\le1$.
The midpoint of the sheets has full symmetry. Integrating the first
variation to that midpoint costs at most $(a/2)(\pi^2/4)$ by the
area bound in Proposition~\ref{prop:early}. This proves both estimates.
If the minima agree, an $S_5$ minimizer is an $A_5$ minimizer with
zero overlap by Lemma~\ref{lem:local-saturation}. The converse follows
from the first estimate.
\end{proof}

At an $A_5$ minimum the saturation proof in
Lemma~\ref{lem:local-saturation} applies verbatim with $A_5$ in place
of $S_5$: this group also fixes only zero, and contains no antipodal
map. Consequently on the set contributing to $B(h)$ one has
$\det Q_h=\det(I-Q_{\tilde h})=0$ a.e. If the two minima differ,
every $A_5$ minimizer must exhibit this reversal on a set of positive
measure. The proposition does not rule out such a set.

\subsection{Strict first variation at a full-symmetry minimum}
\label{sec:strict-first}

We use the scalar developability theorem of Jerrard and Pakzad
\cite[Definitions~1.3--1.6 and Theorem~4]{jp}. The following consequence
explains why a single reflecting hyperplane is useful.

\begin{lemma}\label{lem:wall-rigid}
Suppose $f$ is odd, positively homogeneous of degree one and locally
$C^{1,1}$ off zero in $\R^4$. If $f$ vanishes on $n^\perp$ for a unit
vector $n$ and $\det Q_f=0$ a.e.\ on $\sph$, then $f$ is linear.
\end{lemma}
\begin{proof}
On $n^\perp\simeq\R^3$ set $g(x)=f(n+x)$. The projection formula in
the preceding proof gives $\operatorname{rank}D^2g\le2$ a.e.
Moreover $\nabla g(x)\to0$ uniformly as $|x|\to\infty$.
Indeed $Df$ is homogeneous of degree zero and its tangential component
along $n^\perp$ vanishes on the equator.

On any open ball $U$ the theorem cited above applies with dimension
three, rank bound two and $p=4$ since $g\in W^{2,4}_{\rm loc}$.
It partitions $U$ into $F_0,F_1,F_2$, with
$U_j=\bigcup_{i\le j}F_i$ open. Through each point of $F_j$ there is
a $(3-j)$-plane on whose connected slice in $U_j$ through that point
$\nabla g$ is constant. Follow a line in that plane to its first exit
from $U_j$. By continuity the same gradient occurs there. The exit
point is either on $\partial U$ or in a stratum of strictly larger
index. After at most three exits the gradient value occurs on
$\partial U$. Letting concentric balls exhaust the space shows that
$\nabla g=0$ everywhere. Thus $g$ is constant, and homogeneity and
oddness give $f(z)=g(0)n\cdot z$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:strict-global}]
Let $Z=P_{S_5}Y$. Invariance gives $D_X(Y)=D_X(Z)\ge0$.
If equality holds, concavity of $V^{1/4}$ bounds the volume all
along the segment from $X$ to $Z$ by $V(X)$. Minimality gives
equality. The equality case of Brunn--Minkowski gives $Z=X$ since
the group fixes no nonzero vector and width fixes scale.

Now $Q_X$ is the average of the curvature matrices of the 120
images of $Y$. Almost everywhere either $Q_X$ or $I-Q_X$ has a
kernel by Lemma~\ref{lem:local-saturation}. Positivity forces every
summand of the corresponding average to kill the same nonzero
vector. For each transposition $\tau$, the difference
$f=h_Y-h_Y\circ\tau$ therefore satisfies $\det Q_f=0$ a.e.
It vanishes on the reflecting hyperplane, so Lemma~\ref{lem:wall-rigid}
makes it linear. Since transpositions generate $S_5$, all the orbit
supports differ by linear functions. Hence $Y$ is a translate of
its average $X$. Conversely translations have zero derivative.

If the five standard vertices are prescribed, the same proof applies
to competitors containing them. The cut in the proof of
Lemma~\ref{lem:local-saturation} misses the vertices for small $\rho$:
each vertex has at least four distinct normals, whereas every cut
point on the orbit has a unique normal. The completion retains the
uncut set. Averaging also preserves the five vertices. A translate
containing them must have the same circumcenter, by equality in
Jung's bound.
\end{proof}

For example, fix any positive Hausdorff separation modulo translations.
Among pairs consisting of a full-symmetry minimum and a competitor at
least that far away, the initial derivative has a strictly positive
minimum if the set is nonempty. This follows by centering, compactness
and continuity of mixed volumes. There is no claim of a uniform
derivative bound as the separation tends to zero, or of a comparison
of the volumes of the two endpoints.

\subsection{Recovering the body from the diameter measure}
\label{sec:recover}

There is a global way to use the equilibrium on diameters of
Section~\ref{app:local}, in the spirit of \cite[Proposition~3.1]{Liu2026}.
Call a boundary point singular if it has more than one unit normal.

\begin{proposition}\label{prop:recover}
Let $H\le S_5$ and let $K$ attain $m_H$ with no prescribed points.
Put $s=h_K$, $\lambda=(X_s)_\#\nu_s$ and $Z=\operatorname{supp}\lambda$.
Then $K=\mathcal B(Z)$. For $\lambda$-almost every $p$, $p$ is singular
and has a singular partner at distance one. For every orthogonal $g$,
\[
 gK=K\quad\Longleftrightarrow\quad
                 \max_{p,r\in Z}|p-gr|\le1 .
\]
In particular for $H\le G\le S_5$, equality $m_H=m_G$ holds if and
only if one $H$ minimizer passes these tests for generators of $G$.
A single transposition suffices for $A_5\le S_5$.
\end{proposition}
\begin{proof}
Center $K$ at the circumcenter, fixed by $H$. The saturation proof
of Lemma~\ref{lem:local-saturation} applies to $H$. The origin is
interior by the concentric inball bound, and each of the finitely many
group elements has a proper $(-1)$-eigenspace. The cut, completion and
comparison segment all preserve $H$.

By the first variation at a group minimum, $D_K(Y)\ge0$ for all
width-one $Y$. Thus $K$ itself maximizes the functional against
$\nu_s$ used in \eqref{eq:local-stress}. Use $T=K$ in that
separation argument. The resulting symmetric measure $\pi$ satisfies
$\nu_s\le\pi_1\le2\nu_s$, and the proof excluding $e=u$ uses only
saturation and regularity almost everywhere for area measure.
Consequently at $\pi$-almost every pair, $X_s(u)$ has the two
distinct normals $u,e$ and, by symmetry, $X_s(v)$ has the two
distinct normals $v,-e$. This proves the assertion about partners.
It is an almost-everywhere assertion, not a claim that singular
points form a closed set.

For surface-almost every regular $x\in\partial K$ with normal $n$,
the mate $x-n=X_s(-n)$ belongs to $Z$, by definition of $\lambda$.
Thus $x$ lies on the boundary of $\mathcal B(Z)$, which contains
$K$. These $x$ are dense in $\partial K$ since every relative open
patch has positive area. Closedness of the boundary gives the same
conclusion everywhere. The two convex bodies coincide by taking rays
from an interior point.
The distance test says exactly $gZ\subset\mathcal B(Z)=K$.
Since $\mathcal B$ reverses inclusion this gives
$K=\mathcal B(K)\subset\mathcal B(gZ)=gK$. Volumes agree, and the
reverse implication follows by diameter one. Finally minima are
attained, so equality of minima is equivalent to a common minimizer.
\end{proof}

Two consequences clarify the remaining issues. First, put
$\delta=\max_{p,r\in Z}(|p-gr|-1)_+$, with circumcenter zero. Then
\[
 d_{\rm H}(K,gK)\le
 \frac{R\epsilon}{1-R+\epsilon},\qquad
 \epsilon=\frac{R\delta}{1-R+\delta}.
\]
Indeed for $z\in gZ$ the point $(1-t)z$ with
$t=\delta/(1-R+\delta)$ belongs to $K$ by testing against $Z$.
Thus $gZ\subset K+\epsilon B^4$. Testing points of $K$ against
$gZ$ and repeating the contraction gives the claimed one-sided
distance. The same $\delta$ works for $g^{-1}$, giving the other
side. For a transposition at an $A_5$ minimum, multiplication by
$\pi^2/8$ bounds the volume gap as in Proposition~\ref{prop:overlap}.

Second, $K$ contains a regular unit-edge four-simplex if and only if
$\lambda$ has five atoms at pairwise distance one. Indeed the four
edge normals at each vertex span a cone with interior. On its
spherical interior $X_s$ equals the vertex and $Q_s=0$, so $\nu_s$
has density one there. The converse is immediate. This is also
equivalent to $R=\sqrt{2/5}$ by equality in the weighted distance
argument of Lemma~\ref{lem:balanced}. The measure construction alone
does not force the five atoms. For example the common unit-distance
locus of two unit-separated sites in four dimensions is a two-sphere,
and the other three vertices of a regular four-simplex are already
three mutually unit-separated points on it. A circle argument for
two sites in three dimensions cannot simply be repeated.

\section{Numerical verification}\label{app:arithmetic}
The source archive includes scripts, parameters and run records in
\nolinkurl{anc/}. From the extracted source root run
\texttt{python -B anc/verify.py} to check the supplied records and
recompute the fixed-simplex bounds. Add \texttt{--full} to recompute
the numerical certificates with assertions enabled. The driver lists
the checks by result. Run individual scripts in their own directories. The run described here used
Python 3.12.16 \cite{python} and NumPy 2.4.6. It assumes ordinary IEEE binary64
arithmetic with rounding to nearest, no reassociation and correctly
rounded square roots. Only the comparisons specified below use
floating-point arithmetic in the acceptance tests.
The finite comparisons do not verify the analytic arguments.

Earlier certificates are documented in \cite{wang-certificate-repo}.
Some archived computations used Python-FLINT \cite{python-flint}
and Arb ball arithmetic \cite{johansson}. The arithmetic for the
present bounds is specified separately below.

\paragraph{Unrestricted volume.}
In \nolinkurl{anc/lower/}, \texttt{replay.py} checks both matrix
inequalities and both contact sums. The tests use integer and rational
arithmetic. The independent grid checks of \texttt{audit.py} complement
the full Bernstein subdivision.

\paragraph{Simplex lower bound.}
In \nolinkurl{anc/simplex/}, the harmonic basis is checked by
\nolinkurl{joint357_basis_exact.py}. The joint estimate in
\nolinkurl{joint357_degree5_certificate.py} combines
outward binary64 intervals with rational Bernstein coefficients.
Then run \texttt{replay\_simplex\_threshold.py} with one worker
and pass its output file to \texttt{simplex\_bridge.py}. This last
step applies the same rational target to all three radius ranges.
The geometric checks use binary64 for bounded integers as in
Appendix~\ref{app:simplex-mesh}. The two scripts in
\nolinkurl{anc/contact_orbits/} check the auxiliary configurations
and localization constants.

\paragraph{Upper bound and prescribed arcs.}
Run \texttt{v7vol.py} before \texttt{c9volume.py} in
\nolinkurl{anc/plane/}. The latter uses the first enclosure as input
and accounts for binary64 errors in the difference integral.
For Theorem~\ref{thm:patch} run \texttt{d9shell.py},
\texttt{d9lower.py} and \texttt{d9neg.py} in the same directory.
These three scripts use outward integer arithmetic, and share the
verified quadrature generator of \texttt{v7vol.py}.

\paragraph{Tetrahedral harmonic.}
The files \texttt{check\_axis.py} and \texttt{v6cert.py} under
\nolinkurl{anc/tetra/} use rational and integer calculations,
including NumPy arrays of Python integers. The printed decimals in
these checks are for orientation. Appendix~\ref{app:tetra} gives the
inequalities tested against rational thresholds.

\paragraph{Refined calculations.}
Within \nolinkurl{anc/refined/}, \texttt{check.py --full}
recomputes the small-radius bound, both geometric resolutions,
the new matrices and contact sums, the subgroup counts and the
first variation. The three geometric entry points in the
\nolinkurl{a5/} subdirectory are \nolinkurl{verify.py},
\nolinkurl{extra.py} and \nolinkurl{high.py}. Their intermediate
rational comparisons against \(0.22080\) are made by
\nolinkurl{check.py}. The optional \nolinkurl{a5/audit_integer.py}
repeats the two tight distance comparisons with integer dot products.
The last cover stage, \texttt{cover/replay.py --full}, rebuilds all 28
intervals with integer distance tests and compares the rational
bounds with \(0.22081\). The default audit of the cover reads the saved fractions.

\paragraph{Fixed simplex.}
Under \nolinkurl{anc/fixed/}, both modes recompute \texttt{core.py}
and \texttt{prism.py} using integers and rational numbers.
The full run also checks the prism estimate on a second partition
with \nolinkurl{audit_grid.py}. Both partitions use the same geometric
argument in Appendix~\ref{app:fixed-simplex}.

\section{Three independent height functions for a fixed projection}
\label{app:height}

We give a construction in the \(V_4\) class to illustrate how the
support constraints change when the ten arcs are released. It establishes feasibility and leaves the
comparison of group minima without prescribed arcs open.

\subsection{The horizontal body}

In \(H=\{x\in\R^4:\sum x_i=0\}\) let \(\Pi\) denote
orthogonal projection onto this subspace.
For \(q\ge0\), \(|q|=1\), with at most two nonzero entries, set
\(s(q)=\sum q_i,\ z(q)=\Pi q/\sqrt2\). Let \(E_3\) be the set of
these points, and \(D=\bigcap_{z\in E_3}\overline B_H(z,1)\).
One has
\begin{equation}\label{eq:horizontal-metric}
 |z(q)-z(r)|^2=1-q\cdot r-(s(q)-s(r))^2/8 .
\end{equation}
In particular \(E_3\subseteq D\).

We verify that \(D\) has width one. Up to a change of sign, any unit
normal \(v\in H\) satisfies \(\rho=|v_+|\ge |v_-|\).
Put \(a=v_+/\rho,\ b=v_-/\rho\). The two vectors have equal coordinate
sums and disjoint supports, with \(|a|=1,\ |b|\le1\).
If \(a\) has three nonzero entries, its sum exceeds one while \(b\)
has only one entry, a contradiction. Thus \(x=z(a)\in E_3\).
Write \(b\) as a convex combination of unit nonnegative vectors
\(b_j\) with the same sum and supported outside the support of \(a\).
For one positive entry of \(a\) use the coordinate vectors on the
other side. For two entries use the endpoints of the segment cut
out by the unit disk on the line of the prescribed sum in the two
remaining coordinates. These endpoints belong to the nonnegative
quadrant since the sum is at least one. The segment may degenerate
to a point.

The vector \(v\) is a nonnegative combination of the unit vectors
\(x-z(b_j)\). Each is a supporting normal at \(x\) of a defining
ball of \(D\), so \(x\) supports \(v\). For every \(z(q)\in E_3\),
\[
 2v\cdot(x-z(q))=\sqrt2\rho(1-a\cdot q+b\cdot q)
        \ge1-a\cdot q\ge |x-z(q)|^2.
\]
Thus \(x-v\in D\). Since \(D\subset\overline B_H(x,1)\), the
opposite support planes are one unit apart.

\subsection{The height data}

Index the three pairs of opposite edges by
\(12|34,13|24,14|23\). Write \(i(q)\) for the index of the pair
containing the support of \(q\) when it has two entries.

\begin{proposition}\label{prop:height}
Let a body of width one in \(H\times\R\) project onto \(D\).
Its fibers over \(E_3\) are singletons. After a common vertical
translation the possible heights there are exactly
\[
 a_{i(q)}(s(q)),\qquad
 a_i:[1,\sqrt2]\to\R,\quad a_i(1)=0,\quad
 \operatorname{Lip}(a_i)\le1/\sqrt8,\quad 1\le i\le3.
\]
The three functions may be chosen independently.
\end{proposition}
\begin{proof}
At equal sums on complementary edges the distance in
\eqref{eq:horizontal-metric} is one. Thus both fibers are singletons
at equal height. Interchanging entries on one edge leaves a common
opposite point available. All four vertices have one common height.
Comparison across complementary edges with different sums now gives
the Lipschitz bound.

Conversely, consider the lifted set \(T\) with these heights.
For disjoint supports the Lipschitz condition suffices, using the
common vertex value if necessary. For intersecting supports, with
\(s=s(q)\) and \(t=s(r)\), each shared coordinate is at least \(s-1\)
or \(t-1\) in the respective vector. Thus \(q\cdot r\ge(s-1)(t-1)\)
and
\[
 |a_i(s)-a_j(t)|^2\le(s+t-2)^2/8
   =(s-t)^2/8+(s-1)(t-1)/2\le(s-t)^2/8+q\cdot r.
\]
Hence \(T\) has diameter one. By Lemma~\ref{lem:completion} it has
a width-one completion. Its projection contains \(E_3\) and lies
in \(D\). Both horizontal support inequalities are equalities
because the two horizontal bodies have width one.
\end{proof}

The action of \(S_4\) on the three pairs has kernel \(V_4\).
For three distinct functions the horizontal permutation group
preserving the data is exactly \(V_4\). Invariance under the
horizontal \(A_4\) forces all three functions to agree.

\subsection{An explicit completion and its regular simplices}

Let \(c(x,y)=\sqrt{1-|x-y|^2}\) on \(D\times D\) and define
\[
 F(x)=\min_q\{a_{i(q)}(s(q))+c(x,z(q))\},\qquad
 L(y)=\max_{x\in D}\{F(x)-c(x,y)\}.
\]
At a vertex take the common height. With the notation of
Lemma~\ref{lem:completion} applied to \(T\), both
\(A=\mathcal B(T)\) and \(J=\mathcal B(A)\) project into \(D\).
Their horizontal support sums equal one, so they both project onto
\(D\). The upper envelope of \(A\) is \(F\), and the lower envelope
of \(J\) is \(L\), since only the highest point in each fiber of
\(A\) is needed for the latter constraint. Therefore
\[
 K_a=\{(x,p):x\in D,\ L(x)\le p\le F(x)\}
\]
is convex and lies between \(J\) and \(A\). Its upper supports are
those of \(A\) and its lower supports those of \(J\). It has width
one, preserves the symmetries of the data and has volume
\(\int_D(F-L)\,\dd x\).

\begin{proposition}\label{prop:linear-height}
For \(a_i(s)=t_i(s-1)/\sqrt8\), \(|t_i|\le1\), the body \(K_a\)
contains a regular four-simplex of edge one if and only if
\(\min_i t_i\ge-1/\sqrt5\).
\end{proposition}
\begin{proof}
The horizontal fixed space of \(V_4\) is zero. Averaging extreme
points of the vertical coordinate places both extrema on the axis,
so \(L(0)=F(0)-1\). For \(t=\min_i t_i\) one has
\[
 F(0)=\min_{1\le s\le\sqrt2}
  \{t(s-1)/\sqrt8+\sqrt{1/2+s^2/8}\}.
\]
The function is strictly convex, with left endpoint derivative
\((t+1/\sqrt5)/\sqrt8\). When \(t\ge-1/\sqrt5\) its minimum is
\(\sqrt{5/8}\), providing the fifth vertex above the four horizontal
vertices of height zero. Otherwise \(F(0)<\sqrt{5/8}\) and
\(L(0)\ge\sqrt{5/8}-(\sqrt2-1)/\sqrt8-1>-\sqrt{5/8}\).

To exclude other orientations, suppose a diameter-one body in
dimension \(n\) contains a regular simplex of edge one with centered
vertices \(p_i\) of radius \(R=\sqrt{n/(2(n+1))}\).
Its inradius is \(R/n\), so \(\min_i x\cdot p_i\le-|x|R/n\).
For a point \(x\) in the body this gives
\(|x|^2+2|x|R/n+R^2\le1\), hence \(|x|\le R\).
At equality \(x\cdot p_i\ge-R^2/n\) for all \(i\), so \(x\) lies
in the simplex and must be a vertex. These vertices are therefore
the entire contact set of the unique enclosing ball.

In dimension four \(V_4\) must permute the five contacts faithfully
by even permutations. Its three nonidentity elements are commuting
double transpositions and have the same unique fixed label.
The corresponding vertex is on the axis and the other four form
one orbit at the same height. Their projections constitute a regular
tetrahedron of edge one in \(D\). The three-dimensional case of the
contact argument identifies them with the original four vertices.
Their heights are zero. The axial vertex would have to be at
\(\pm\sqrt{5/8}\), which is impossible below the threshold.
\end{proof}

\section{A continuous family of cuts and a smaller endpoint}\label{app:many}
\subsection{The body and the two variations}

Write \(U=U_4^{(1)}\), \(k=64/125\) and \(K=K(k)\) as in
Proposition~\ref{prop:plane-cut}. For \(k\le t\le1\), let
\[
 r_t=\sqrt{1+2t^2},\quad c_t=\sqrt{1+t^2},\quad
 n_t=(1,t,t)/r_t,\quad a_t=c_t/r_t,\quad b_t=t/r_t.
\]
In each of the thirty regions replace the old parameter set by
\[
 C_*=\{m\in\R^3:m\ge0,\ |m|\le1,\quad
       m_0+t(m_1+m_2)\le c_t\ \text{for all }k\le t\le1\}.
\]
Use the same minimum \(F_{C_*}\) and the same antipodal extension.
We denote the resulting body by \(K_*\).

\begin{theorem}\label{th:fan}
The body \(K_*\) has width one, is \(S_5\)-invariant and contains \(E\).
For the affine variations of Section~\ref{sec:reach},
\[
 D_K(K_*)<-9.29059\cdot10^{-8},\qquad
 D_U(K_*)<-1.33\cdot10^{-8}.
\]
In particular
\[
  m_{S_5}\le V(K_*)<0.2218351650,\qquad
  V_4^*\le m_\downarrow(U)\le V(K_*).
\]
The endpoint can be reached in two strictly descending affine steps,
beginning with a sufficiently short prescribed symmetric departure.
\end{theorem}

\begin{proof}
Use \(x,q,z,A,B,R\) of Appendix~\ref{app:upper-search} and put
\[
 y=(q,(1-q+z)/2,(1-q-z)/2),\quad Q_t=n_t\cdot y,\quad
 M_t=Q_t^2/a_t^2,\quad G_t=\sqrt{A+Q_t^2}.
\]
An omitted subscript means \(t=k\). Write \(T=\sqrt{B-Q^2}\).
A change from the unconstrained minimum requires
\(\max_{k\le t\le1}M_t>\max(A,B)\). Indeed the old unconstrained
minimizer is \(y/\max(\sqrt A,\sqrt B)\).
As in Appendix~\ref{app:upper-search}, every \(M_t\le q^2+(1-q)^2\),
and \(M_t\le1/2\) for \(q\le1/2\). Consequently any change is inside
\(q>(1+x)/2,\ z<1-q\). The unconstrained minimizer persists at
each outer interface, so both values and gradients agree there.
The curvature argument for compact convex parameter sets applies
directly to \(C_*\), which contains zero. The construction commutes
with permutations and leaves the ten arcs fixed by the support-point
argument in Appendix~\ref{app:arcs}.

Let \(H_*,H\) be the new and old supports on the chosen side and put
\(\Delta=\sqrt2(H_*-H)\ge0\).
Pairing antipodes in the first variation, with the same chart count
as in Appendix~\ref{app:upper-search}, gives
\[
 D_K(K_*)=30\sqrt{5/2}\int R^{-4}\Delta
         [\det Q_H-\det(I-Q_H)]\,\dd x\,\dd q\,\dd z.
\]
Here \(Q_H\) denotes the curvature matrix, while \(Q_t\) above is a
scalar. The term in brackets is evaluated only at the old body.
This avoids determining where the active plane of \(C_*\) changes.

\subsection{The four contributions}

Call \(M>\max(A,B)\) the old active region. There the disk interior
has \(2T^2<b^2R^2\) and the rim has the reverse inequality.
Elsewhere the old support is that of \(U\). We ignore null boundaries.
For brevity put \(\beta=(1+2k)/r\). The compression formulas of
Appendix~\ref{app:upper-search} give the following factors.
\[
\begin{array}{c|c|c|l}
\text{region}&\text{sign}&\mu&\text{absolute density}\\ \hline
\text{disk interior}&-&\sqrt{(1+a^2)/2}\,R/G&
 (1-\mu)[1-\mu(1-S_1/5)]\\
\text{inactive},\ A>B&-&R/\sqrt{2A}&1-\mu(3+1/A)/5\\
\text{rim}&+& bR/(\sqrt2 T)&1-\mu(1-S_2/5)\\
\text{inactive},\ B>A&+&R/\sqrt{2B}&(1-\mu)[1-\mu(2+1/B)/5]
\end{array}
\]
Here \(S_1=2+\beta^2-(1-\beta Q)^2/G^2\) and
\(S_2=3-\beta^2-(1-\beta Q)^2/T^2\).
We denote the absolute contributions including the integration
factor by \(N_1,N_0,P_1,P_0\), in the displayed order.

\emph{Lower estimates for the two negative terms.}
Dropping every constraint except a single half-space gives
\[
 d_t=\frac{(Q_t-a_t\sqrt A)_+^2}
 {\sqrt{1+a_t^2}G_t+a_tQ_t+\sqrt A},\qquad
 \sqrt2 R H_*\ge\sqrt A+d_t .
\]
Indeed minimizing \(R\sqrt{1+|m|^2}-y\cdot m\) on this half-space
alone gives \(\sqrt A\) if \(Q_t\le a_t\sqrt A\), and otherwise
\(\sqrt{1+a_t^2}G_t-a_tQ_t\). Rationalization gives the formula.
On the disk interior the old value is \(\sqrt A+d_k\), and off the
old active region for \(A>B\) it is \(\sqrt A\).
Consequently lower bounds for \(\Delta\) in the first two rows are
\[
 R^{-1}\max_{t\in J}(d_t-d_k)_+,\qquad R^{-1}\max_{t\in J}d_t,
 \qquad J=\{j/100:52\le j\le80,\ j\in\mathbb Z\}.
\]
Only these lower bounds use a finite selection of the planes.

\emph{Upper estimates for the two positive terms.}
Let \(m\) be the old minimizer, \(s=m_1+m_2\), and put
\[
 e=\max_{k\le t\le1}\big((m_0+ts)/c_t-1\big)_+,\qquad
 \delta=e/(1+e).
\]
Then \((1-\delta)m\in C_*\). The second derivative of
\(\sqrt{1+(1-\delta)^2|m|^2}\) is at most one. Thus
\[
 0\le\Delta\le \delta\big(\lambda_++\delta/2\big),\qquad
 \lambda=y\cdot m/R-|m|^2/\sqrt{1+|m|^2}.
\]
On the old plane \(m_0=c-ks\). If \(cs\le k\), the normalized
linear expression decreases for \(t\ge k\). Otherwise its maximum
is at most \(\sqrt{m_0^2+s^2}=\sqrt{1+(cs-k)^2}\).
In particular \(e\le(cs-k)_+^2/2\). On the rim
\[
 m=an+(b/T)(y-Qn),\quad
 s=2ka/r+(b/T)(1-(1+2k)q)/r^2,\quad
 \lambda=(aQ+bT)/R-1/\sqrt2 .
\]
In the last row \(m=y/\sqrt B\), \(\lambda=\sqrt B/R-1/\sqrt2\).
There
\[
 e\le\min\left\{
 \frac{(1-q)^2-z^2}{4B},
 \frac{(1-(1+k)q)_+^2}{2(1+k^2)B}\right\}.
\]
For \(1-q\le kq\) the maximum occurs at \(k\), giving zero.
Otherwise use \(M_t\le q^2+(1-q)^2\), \(B\ge M\) and
\[
 q^2+(1-q)^2-M=\frac{(1-(1+k)q)^2}{1+k^2}.
\]
Subtracting \(B\) instead of \(M\) gives the first estimate after
using \(\sqrt{1+w}-1\le w/2\) for \(w\ge0\).
These upper estimates hold for every plane in the continuum.

\subsection{Finite checks and numerical conclusions}

All changed points lie in
\(1/2<q<4/5,\ 0\le x<3/5,\ 0\le z<1/2\).
For \(q\ge4/5\) the maximum of \(M_t\) is \(M\), and
\(q^2+(1-q)^2/2-M\) is positive at \(4/5\) and increasing thereafter.
Divide the displayed box into cubes of side \(1/2400\).
An interval wholly in a negative region contributes its lower estimate.
Every possible positive region contributes its upper estimate, even
when counted together with another possible region. For the last row
we may take the positive part of \((1-q)^2-z^2\) on extended boxes.
In the second row a positive lower estimate implies \(M_t>A\ge B\)
for some \(t\), which already forces the required chamber inequalities.
A slice with \(A\) or \(B\) above every \(M_t\) can be discarded.
For this test use \(M\) when \(1-q\le kq\) throughout the slice and
\(q^2+(1-q)^2\) otherwise.

The files \texttt{cuts.py} and \texttt{intervals.py} in
\nolinkurl{anc/family/} enclose each basic operation and square root
by extending the binary64 endpoints by one representable number
outwards, assuming IEEE round-to-nearest, gradual underflow and
correctly rounded square roots. Rational constants are bracketed by
exact comparisons. Sums use binary trees with outward rounding inside
each slice and rational addition between slices. The optional tighter
subtraction in \texttt{difference} uses \(v=Q-a\sqrt A\),
\(v_t=Q_t-a_t\sqrt A\) on the old active region and
\[
 v_t-v=\frac{(t-k)(1-q-(t+k)\sqrt A/(c_t+c))+(r-r_t)v}{r_t}.
\]
For \(v_t>0\), one subtracts the two quotients for \(d_t-d_k\)
using \(v_t^2-v^2=(v_t-v)(2v+v_t-v)\).
The outward comparisons give
\[
 10^9N_1>76.99850,\quad 10^9N_0>20.06839,\quad
 10^9P_1<3.95849,\quad 10^9P_0<0.20247 .
\]
Hence \(D_K(K_*)<-g\) for \(g=9.29059\cdot10^{-8}\).
The tangent inequality for the concave fourth root of volume yields
\[
 V(K_*)\le V(K)\left(1-\frac{g}{4V(K)}\right)^4
   < v\left(1-\frac{g}{4v}\right)^4<0.2218351650,
 \qquad v=0.2218352579.
\]
The expression increases for \(V(K)>g/4\).

For the direct first variation, the difference
\(D_U(K_*)-D_U(K)\) can be bounded above by retaining only \(B>A\)
and using the last density row throughout this region. Split the
region into old disk interior, old rim and old inactive part. The
same radial test applies, with \(\delta\le e\). On the disk interior
the formulas become
\[
 m=an+\frac{\sqrt{1+a^2}}G(y-Qn),\qquad
 \lambda=\frac aR\left(Q-\frac{aG}{\sqrt{1+a^2}}\right).
\]
Use \(s=m_1+m_2\) as before. On cubes of side \(1/600\)
\texttt{direct.py} gives upper contributions less than
\(10^{-9}\) times \(0.728,0.359,0.441\), respectively.
Corollary~\ref{cor:two-steps} therefore implies
\(D_U(K_*)<-1.33\cdot10^{-8}\).
For sufficiently small \(s>0\) the prescribed symmetric departure
to \(S_s\) still has \(D_{S_s}(K_*)<0\) by continuity.
Concavity gives strict descent along the whole second segment.
This proves the theorem.
\end{proof}

\section{Varying the endpoint of a cut interval}\label{app:endpoint}

For \(9/20\le l\le t\le1\), impose the planes of
Appendix~\ref{app:many} with parameter in \([l,t]\).
Write \(K[l,t]\) for the resulting body and \(V(l,t)\) for its volume.
Thus \(K[k,k]=K(k)\) and \(K[k,1]=K_*\) when \(k=64/125\).
All these bodies contain \(E\). The left endpoint can now be chosen
independently of the one-plane comparison.

\begin{theorem}\label{th:endpoint}
There is a continuous function \(p\) on \([9/20,1]\), independent
of \(l\), such that
\[
 V(l,t)=V(l,l)+\int_l^t p(w)\,\dd w,\qquad
 p(w)<0\quad(9/20\le w<1).
\]
Moreover
\[
 0.2218351127<V(229/500,1)<0.2218351131 .
\]
Thus the right endpoint \(1\) is optimal for each fixed \(l\) in
this family. We do not claim optimality in \(l\) or a prescribed
two-step descent to \(K[229/500,1]\).
\end{theorem}

\subsection{Differentiation at the moving plane}

\begin{proof}
Fix \(l<t<1\). In this appendix \(r,c,a,b,Q,M,G,T\) refer to the
single plane at \(t\) in Appendix~\ref{app:many}. Let \(m\) minimize
the single-plane objective, \(s=m_1+m_2\), and
\(\sigma=t/c\). A changing minimum occurs only on the active
single-plane region with \(s>\sigma\). In this case it agrees with
the single-plane minimum in a neighborhood of the given normal and
parameter, up to null sets of branch boundaries.

Indeed, for a point on the plane \(m_0+ts=c\), the derivative of
\((m_0+ws)/c_w\) at \(w=t\) has the sign of \(s-\sigma\).
For \(s>\sigma\) the quotient is strictly increasing up to \(t\).
Consequently all earlier inequalities hold and the single-plane
minimizer works. Conversely, if the interval minimizer lies on the
moving plane, it must have \(s\ge\sigma\), and no earlier plane is
active. The maximum of \(m_0+ws-c_w\) over \(l\le w\le t\) has a
unique maximizing parameter by strict concavity in \(w\). Its gradient
in \(m\) is the corresponding plane normal before normalization, by
testing the two maxima against one another. The convex multiplier
rule applies since a sufficiently small strictly positive triple
satisfies all inequalities strictly. It follows that the same point
minimizes for the single plane. If the moving plane is slack, compactness
gives slack in a neighborhood of the endpoint. The minimum then stays
unchanged under small extensions or shortenings, by the same multiplier
rule. Equality \(s=\sigma\) on the active region is a null interface,
as is also seen from the formulas below.

Write \(d=(1+2t)q-1\), \(\lambda=Q-aG/\sqrt{1+a^2}\) in the
disk interior and \(\lambda=Q-aT/b\) on the rim. These are the
multipliers of \(n_t\cdot m\le a_t\) for the objective
\(R\sqrt{1+|m|^2}-y\cdot m\), by the explicit minimizers.
Differentiating on each smooth branch gives
\[
 \partial_t H=\frac{\lambda(s-\sigma)_+}{\sqrt2 Rr}
\]
on the active single-plane region, and zero elsewhere.
Here \(H\) is the interval support on the chosen side.
The compressed density there is the single-plane density wherever
this derivative is nonzero.

For clarity, the moving support is uniformly Lipschitz in \(t\).
A new constraint has violation at most \(3|\Delta t|\), so division
of a feasible triple by \(1+3|\Delta t|\) gives a feasible comparison
triple. The objective is uniformly Lipschitz on the ball.
Apply the ordinary first variation along the Minkowski segment
joining the two endpoint bodies and integrate over that segment.
The support difference quotients converge in \(L^1\) by dominated
convergence. All interpolated area densities are bounded by one
since \(0\preceq Q_H\preceq I\). The measures converge weakly to the
initial area measure by continuity of mixed volumes. Thus one may
test them against the limiting quotient by approximating it in
\(L^1\) by continuous functions. This proves the derivative formula
for volume and the asserted independence of \(l\). Absolute continuity
then gives the integral identity.

\subsection{Removing one integration variable}

Use \(X^2=2M-1,\ Z^2=2M-2q^2-(1-q)^2\) and set
\[
 \ell=\frac{\sqrt{(1+t^2)/2}-t}{1-t},\quad e=\frac1{1+t},
 \quad \delta=\frac{t^2}{2+3t^2},\quad
 z_c(x)^2=Z^2-\delta(X^2-x^2).
\]
In the disk interior \(s-\sigma=(t/c-\sqrt{1+a^2}\,d/G)/r^2\).
On the rim replace \(\sqrt{1+a^2}/G\) by \(b/T\).
On the interface \(z=z_c(x)\), write
\[
 R_c^2=2G^2/(1+a^2),\qquad T_c=bR_c/\sqrt2 .
\]
Both formulas agree there. For \(q\ge\ell\) we have \(d>0\).
On the rim \(s>\sigma\) is equivalent to \(z>d\), since
\(2T^2=d^2/r^2+z^2\). On the disk this condition is \(z_c(x)>d\).
As \(Z^2-d^2=(e-q)[4t-(3+(1+2t)^2-2(1-t)^2/c^2)(e-q)]\),
only \(\ell<q<e\) contributes. The positivity of \(d\) and of
\(z_c(0)^2\) throughout this latter interval is checked below.
Thus when integrating the rim in the reverse order we can substitute
\(z=z_c(x)\), with the original first coordinate ranging from zero
to \(x\), and \(\dd z=\delta x\,\dd x/z_c\).
For the disk the original last coordinate ranges from zero to \(z_c\).

Put \(h_x=x^2/(2R_c^2),\ h_z=z_c^2/(2R_c^2)\). For
\(\nu=\sqrt{1-h(1-v^2)}\) define the four functions
\[
 (F_0,F_1,F_2,F_3)(h)=\int_0^1
 \left(\nu^{-4},(1-\nu)\nu^{-4},
       (1-\nu)^2\nu^{-5},(1-\nu)\nu^{-5}\right)\dd v .
\]
In the integral over the disk, \(R/R_c=\nu\) with \(h=h_z\);
over the rim the same holds with \(h=h_x\).
Use \(S_1\) of Appendix~\ref{app:many} and
\(S_2=2(1-t)^2z_c^2/(t^2R_c^2)\), the latter evaluated at \(z_c\).
Define
\[
 \mathcal N=z_c^2[F_2(h_z)+S_1F_1(h_z)/5],\qquad
 \mathcal P=\delta x^2[F_3(h_x)+S_2F_0(h_x)/5].
\]
The two density rows now give the common-factor formula
\begin{equation}\label{eq:increment}
 p(t)=\frac{15\sqrt{10}}r
 \iint_{\ell<q<e,\ 0<x<X,\ z_c(x)>d}
 \frac{\lambda(s-\sigma)}{R_c^5 z_c}
 (\mathcal P-\mathcal N)\,\dd x\,\dd q ,
\end{equation}
where \(\lambda=Q-aR_c/\sqrt2\) and \(s-\sigma=(t/c-\sqrt2 d/R_c)/r^2\).
Both factors are strictly positive inside this domain.
This reduction uses the common interface values of the multiplier
and of \(s\), each constant in the variable integrated out on its
own branch.

\subsection{Uniform sign and evaluation}

By \(1-\nu=h(1-v^2)/(1+\nu)\),
\[
 \mathcal N\ge z_c^2(2h_z^2+S_1h_z)/15,\qquad
 \mathcal P\le\delta x^2
 \left(\frac{h_x}{3(1-h_x)^3}+\frac{S_2}{5(1-h_x)^2}\right).
\]
The second estimate uses \(1+\nu\ge2\nu\).
In \texttt{rational\_sign.py} divide \(t\in[9/20,1]\) into
128 equal intervals, \(w=(q-\ell)/(e-\ell)\) into 128, and
\(x^2/X^2\) into four. Use the continuous limiting formulas below
at degenerate faces. On each of the \(65\,536\) boxes the
\(10^{-35}\) integer arithmetic of Appendix~\ref{app:upper-search}
checks \(d>0.12,\ z_c^2>0.08,\ 0\le h_x,h_z<1/4\).
The upper estimate for \(\mathcal P\) is less than \(0.94\) times
the positive lower estimate for \(\mathcal N\).
The domain has positive measure for \(t<1\), since at \(q=\ell\)
we have \(Z^2-d^2>0\) by the factorization above
(use \(D<0.12\) from the formula below, since \(c^2/E_0^2<0.58\) and \(J>1.5\)).
This proves strict negativity.

For reproducibility set \(f=1-t,\ E_0=1+t,\ P_e=c^2/E_0\),
\(J=P_e+c/\sqrt2\), and
\[
 D=e-\ell=\frac{fc^2}{2E_0^2J},\quad
 j_e=\frac{2fJ}{c^2},\quad j_1=\frac{2f^2D}{c^2},\quad y=1-w.
\]
Then \(q=e-Dy,\ d=t/E_0-(1+2t)Dy,\)
\(X^2=(f/E_0)^2(1-y)(1-fDy/J)\).
At \(x=0\) the difference \(z_c^2-d^2\) is
\(D(-\delta j_e+Cy-By^2)\), where
\[
 C=4t+\delta(j_e+j_1),\quad
 B=(3+(1+2t)^2-2f^2/c^2)D+\delta j_1,\quad
 \eta=\frac{2\delta j_e}{C+\sqrt{C^2-4B\delta j_e}}.
\]
Its root in \([0,1]\) is \(\eta\) for \(t<1\).
Use two charts on \(0\le u,v\le1\).
In the first, \(1-y=(1-\eta)u^2\) and \(x_0=0\).
In the second, \(y=\eta(1-u^2)\) and
\[
 x_0=(f/E_0)u\sqrt{1-By/(C-B\eta)} .
\]
In both charts \(x=x_0+(X-x_0)v\). The factor for \(q\) is
\(2D(1-\eta)u\) or \(2D\eta u\), respectively.
Factoring out \(u\) in the first square root for \(X\) removes
the endpoint singularity. These charts also give continuity of
\(p\) up to \(p(1)=0\).

To integrate over \(229/500\le t\le1\), the code in
\nolinkurl{anc/family/} uses \texttt{reduced.py} and \texttt{integrate.py}.
The binomial coefficients of the four kernels before integration
are \(B_2,\ B_2-B_{3/2},\ B_{5/2}-2B_2+B_{3/2},\
B_{5/2}-B_2\), respectively, where
\(B_\gamma(j)=(\gamma)_j/j!\).
They are nonnegative by the power series of \(1-\sqrt{1-x}\)
and bounded by \(B_3(j)\).
Integration multiplies each coefficient by
\(\prod_{i=1}^j2i/(2i+1)\). At real nodes use terms \(0\) through
\(17\) and bound the remaining series by
\(B_3(18)h^{18}/(1-21/(4\cdot19))\).
For complex arguments \(|h|<1\) the majorant is
\((1-|h|)^{-3}\).

The tube check of Appendix~\ref{app:upper-search} at ellipse
parameter \(2\) subdivides the two prisms into 133 boxes.
For each box \(B'\) it varies one coordinate at a time and takes
the largest modulus bound \(M_{B'}\), including both Jacobians.
The order-22 error is bounded by
\(12\cdot2^{-43}\sum |B'|M_{B'}<2.80\cdot10^{-14}\).
The one-plane anchor uses \texttt{anchor.py} with \(t=229/500\),
the same 42-point procedure and fresh panel and rounding checks.
The order relations for the two roots in the original charts hold
by substitution. The resulting enclosures are
\begin{align*}
 0.2218353114&<V(229/500,229/500)<0.22183531175,\\
 -1.986882\cdot10^{-7}&<\int_{229/500}^1p(t)\,\dd t
                     <-1.986880\cdot10^{-7}.
\end{align*}
Adding these bounds proves the volume claim.
\end{proof}

\section{A regular simplex without prescribed arcs}\label{app:fixed-simplex}

We prove Theorem~\ref{thm:fixed-simplex}. The use of a common inner
body and a mixed area measure is motivated by the three-dimensional
tetrahedron note curated and communicated by Andriy Prymak
\cite{tetrahedron-note}. Liu \cite{Liu2026} also compares boundary
patches with a fixed tetrahedron. Here the two
coordinate factors have dimensions one and two. We use neither
a three-dimensional minimality theorem nor an assumption that the
patches can be varied independently.

\subsection{The common inner body}

Let $p_i=(e_i-\mathbf1/5)/\sqrt2$, $T=\{p_i:1\le i\le5\}$,
$C=\mathcal B(T)$ and $J=\mathcal B(C)$. By Lemma~\ref{lem:completion},
$J\subset K\subset C$ and $h_J(u)=1-h_C(-u)$ for unit $u$.
The two complementary convex supports have locally bounded weak
Hessians off zero since their homogeneous sum after reflection is
the norm.

For $I$ of size $1\le k\le4$, put $c_I=k^{-1}\sum_{i\in I}p_i$,
$L_I=\operatorname{span}\{p_i-c_I:i\in I\}$ and $r_k^2=(k+1)/(2k)$.
The boundary points of $C$ with these active balls are $c_I+z$ with
\[
 z\in\Sigma_I=\{z\in L_I^\perp: |z|=r_k,\ 
 z\cdot(p_j-c_I)\ge1/(2k)\ (j\notin I)\}.
\]
All spaces here are in $\mathbf1^\perp$. This description follows by
expanding the five squared distances. All five balls cannot be active,
since their only equidistant point is zero. The outward normals are
$u=(z+w)/s_0$, where $w\in\Delta_I=\operatorname{conv}\{c_I-p_i:i\in I\}$
and $s_0=|z+w|$, by the normal cone rule (zero is strictly feasible).
Conversely, to evaluate $h_C(q)$ for nonzero $q$, let $\bar q_I$
be the mean on $I$ and $B_I$ the norm of $q$ with its entries in $I$
replaced by that mean. If
\[
 q_i\le \bar q_I+B_I/\sqrt{k(k+1)}\le q_j\quad(i\in I,\ j\notin I),
 \qquad B_I>0 ,
\]
then $h_C(q)=\bar q_I/\sqrt2+r_kB_I$. Indeed take $z$ to be
$r_k$ times the normalized averaged vector. The right inequalities
give feasibility and the left ones give the nonnegative barycentric
weights $1/k+\sqrt2 r_k(\bar q_I-q_i)/B_I$ of $w$.

Off the interfaces the support map $u\mapsto c_I+z$ has derivative
$s_0$ on the $(4-k)$ tangent directions of $\Sigma_I$ and zero on
the remaining directions, by differentiating the normalization.
The spherical Jacobian on $\Sigma_I\times\Delta_I$ is $r_k/s_0^4$,
since the unit normal to the product is $z/r_k$. The parametrization
is one-to-one on the open cells by uniqueness of the support point
and the barycentric coordinates. Their boundaries have zero spherical
measure. With $A_k$ the $(4-k)$-area of $\Sigma_I$ and
$C_k=\int_{\Sigma_I}(c_I\cdot z+r_k^2)\,\dd\mathcal H^{4-k}(z)$,
the support formula gives
\begin{equation}\label{eq:core-vol}
 V(J)=\tfrac14\sum_{k=2}^4\binom5k r_k
 \int_{\Delta_I}(1-s_0)^{4-k}
 (A_k s_0^{-4}-C_k s_0^{-5})\,\dd w.
\end{equation}
Indeed $\det Q_J(-u)=(1-s_0)^{4-k}$, with power zero interpreted
as one. For $k=1$ the determinant vanishes.

Write $\phi=\arccos(1/4)$ and $t_0=\tan(\phi/2)=\sqrt{3/5}$.
The constants are
\[
\begin{array}{c|cc}
 k&A_k&C_k\\ \hline
 4&1&1/2\\
 3&r_3\phi&r_3^2 A_3-r_3t_0/3\\
 2&r_2^2(2\pi-4\phi)&r_2^2 A_2-(3r_2^2/8)(8\phi/9-4t_0/9).
\end{array}
\]
The first two patches are a point and a circular arc. In the latter
case integrating the unit radial vector gives $t_0$ times the sum of
the unit endpoints. For $k=2$ put $n=z/r_2$, $a_j=(p_j-c_I)/r_2$
for the three outside labels. The pairwise inner products are
$\eta=1/3$ and the patch is $n\cdot a_j\ge\eta$.
On the $j$-th circle write $n=\eta a_j+\sqrt{1-\eta^2}\,t$.
The two other inequalities cut out the short arc between the normalized
projections $t_l,t_m$ of the other two vectors onto $a_j^\perp$.
Their inner product is $\eta/(1+\eta)=1/4$.
The three exterior angles are $\phi$ and each signed geodesic
curvature integral is $\eta\phi$, yielding the stated area by
Gauss--Bonnet. Integrating $\Delta_{\mathbb S^2}n=-2n$ gives
$\int n\,\dd\sigma=\frac12\sum_j\int(a_j-\eta n)\,\dd\theta$
in circle angle $\theta$ on the unit sphere. Use
$\int t\,\dd\theta=t_0(t_l+t_m)$ and $c_I\cdot a_j=-1/(4r_2)$
to obtain $C_2$.

For uniform barycentric coordinates $\lambda$ on $\Delta_I$,
$v=1-s_0^2=(1-\sum\lambda_i^2)/2\le(k-1)/(2k)$.
The script \nolinkurl{anc/fixed/core.py} bounds $C_k/A_k$ from above by
$0.443019,0.470782,1/2$ for $k=2,3,4$ using square-root brackets,
Machin's formula and $\phi=2\arctan t_0$. With these bounds $\gamma_k$
it expands $(1-v)^{-2}-\gamma_k(1-v)^{-5/2}$ through degree 18,
dropping the positive tail and bounding the subtracted tail by its
first term at the maximum $v$ divided by one minus the next ratio
(the ratios decrease). It multiplies by the degree-nine lower sum
of $1-\sqrt{1-v}$ raised to $4-k$. This is valid even for a negative
truncated lower bound since the exact bracket is nonnegative.
Use $\mathbb E\prod\lambda_i^{a_i}=(k-1)!\prod a_i!/(k-1+\sum a_i)!$
and $|\Delta_I|=\sqrt{k/2^{k-1}}/(k-1)!$.
The rational sum in \eqref{eq:core-vol} gives $V(J)>0.216834684626$.

\subsection{An integrated curvature contribution}

Telescope the four increments obtained by replacing one copy
of $J$ by $K$ at a time. Each increment is nonnegative by inclusion.
Keeping the first two gives, for $e=h_K-h_J$,
\[
 V(K)-V(J)\ge\tfrac14\int e\det Q_J\,\dd\sigma
       +\tfrac1{12}\int e\,\operatorname{cof}Q_J:Q_K\,\dd\sigma .
\]
Here the colon denotes the trace pairing. This follows by polarizing
the support formula, using smoothing as in Appendix~\ref{app:local}.

Take the negative pair of coordinates to be the first two and the
remaining three positive. Use the section
\[
 q=e_0+s e_1'+y,\qquad e_0=(-\sqrt{3/10},-\sqrt{3/10},
 \sqrt{2/15},\sqrt{2/15},\sqrt{2/15}),\quad e_1'=(e_1-e_2)/\sqrt2,
\]
where $|s|\le\sqrt{3/5}$ and $y$ is supported on the last three
coordinates with zero sum and entries at least $-\sqrt{2/15}$.
Set $B=\sqrt{1+|y|^2}$, $r=|q|$, $\rho=\sqrt3/2$,
$\rho_3=\sqrt{2/3}$, $b=B/\sqrt3$ and
\[
 \begin{gathered}
 U=h_C(q),\qquad H=h_C(-q),\qquad L=r-H,\\
 d=h_K(q)-L,\qquad g=U-h_K(q),\qquad W=d+g=U+H-r .
 \end{gathered}
\]
All supports here are homogeneous. In the chart the two Hessians
for $J$ are $P_+=D^2L$ and $P_-=D^2(r-U)$. For $K$ write
$F_+=D^2h_K(q)$, $F_-=D^2(r-h_K(q))$, using chart derivatives.
The chart determinant is $r^{-5}$ times the spherical determinant
as in Proposition~\ref{prop:overlap}. This also holds on polarizing.
Thus the paired integrands with respect to $\dd s\,\dd y$ are
$(d\det P_++g\det P_-)/4$ and
$(d\operatorname{cof}P_+:F_++g\operatorname{cof}P_-:F_-)/12$.

On $|s|\le b$ the active pair gives $U=-\sqrt{3/20}+\rho B$.
For $y_j\ge-1/\sqrt{12}$ the active triple gives
$H=-\sqrt{1/15}+\rho_3\sqrt{1+s^2}$ throughout that strip by the
threshold test above ($|y|^2\le1/2$). Hence
$W\le W(0,0)<0.0371$: it decreases in $s^2$ at fixed $y$ on
the strip and $W(0,y)$ decreases in $|y|^2$.
Write
\[
 w=\det P_-=r^{-5}(1-\rho r/B)^2,\qquad
 k=w/r_{ss},\qquad r_{ss}=B^2/r^3.
\]
For a.e.\ $y$, $\mu=-g_{ss}=(F_+)_{ss}\ge0$ there. The rank-one
bound $\operatorname{cof}P_-\succeq k e_s e_s^\top$ follows by
inversion since $(P_-)_{ss}=r_{ss}$. Consequently the minus part
of the second numerator is at least $gw-gk\mu$.

Let $A$ solve $-A''=w$ with zero endpoint values on $[-b,b]$.
Two integrations by parts and $g(\pm b)\ge0$ give
$\int A\mu\le\int gw$. To bound $gk$ set $z=s/B$, $\beta=1/\sqrt3$.
Direct differentiation gives
\[
 A=B^{-3}(E(\beta)-E(z)),\qquad
 E(z)=\tfrac{17}{12}\sqrt{1+z^2}-\tfrac1{3\sqrt{1+z^2}}
       -\rho z\arctan z .
\]
Here $A_0=E(\beta)-E(0)=7/(3\sqrt3)-\pi/12-13/12>0.002$.
For $t=|z|/\beta$ concavity yields $A\ge B^{-3}A_0(1-t)$, whereas
$k=B^{-4}((1+z^2)^{-1/2}-\rho)^2\le B^{-4}(1-\rho)^2(1-t^2)^2$
by rationalization. Since $\max_{0\le t\le1}(1-t)(1+t)^2=32/27$,
$gk\le(2/5)A$. After integration on the \emph{whole} strip we
may thus replace $g\det P_-$ in the first numerator by
$(6/5)g\det P_-$ and drop the second integral. Outside this triangle
of $y$ we retain the first integral alone. We can now restrict the
nonnegative lower integrand to smaller sets.

\subsection{An enlarged integration region}

In each of six sectors write the three entries of $y$ in some order as
\[
 \frac{t}{\sqrt{12}}\,(-1,(1-3z)/2,(1+3z)/2),
 \qquad 0\le t\le\sqrt{8/5},\quad 0\le z\le1.
\]
Then $T'=|y|^2=t^2(1+3z^2)/8$ and $\dd y=(\sqrt3/8)t\,\dd t\,\dd z$.
Keep $0\le |s|\le1/\sqrt3$ and $9t^2z^2\le8+t^2$.
With $X=s^2$ and $r^2=1+X+T'$, the threshold test at $-q$ gives
a triple for $t^2\le1+X$ and the pair of largest positive coordinates
of $q$ otherwise. Indeed in the second case the averaged squared
norm is $1+X+t^2/8$ and the pair test is
$9t^2z^2\le8(1+X)+t^2$. Thus
\[
 r^5\det P_+=
 \begin{cases}
 1-\rho_3 r/\sqrt{1+X},&t^2\le1+X,\\
 (1-\rho r/\sqrt{1+X+t^2/8})^2,&t^2>1+X .
 \end{cases}
\]
In both cases $H\ge-\sqrt{1/15}+\rho_3\sqrt{1+X}$:
the triple contact point is feasible even if some multipliers
would be negative, since the inactive inequalities follow from
$-\sqrt{2/15}+\sqrt{1+X}/\sqrt{12}<0$.
With $c(t)=6/5$ for $t\le1$ and $1$ otherwise, a lower integrand
before the factor $1/4$ is therefore
\[
 [\rho\sqrt{1+T'}+\rho_3\sqrt{1+X}-r-\sqrt{3/20}-\sqrt{1/15}]_+
 \min\{\det P_+,c(t)\det P_-\}.
\]
Here $[\,\cdot\,]_+$ denotes the positive part. This uses only
$d,g\ge0$ and $d+g=W$. The square bracket is nonincreasing in
$T'$ since $3X\le1$. Its derivative in $X$ has the sign of
$2T'-1-X$, so a minimum occurs at an endpoint.

The script \nolinkurl{anc/fixed/prism.py} uses boxes of side $1/120$
in $(|s|,t,z)$ fully inside the indicated region. For the bracket
use the largest $T'$ and the smaller value at the two endpoints
of $X$. Use the largest $r$ in $r^{-5}$.
For the minus factor use largest $X$ and smallest $T'$. For the
plus factor use smallest $X$ and largest $t,z$ on each possible
branch, taking the lesser lower bound across a switch. Square
roots are enclosed between consecutive multiples of $10^{-12}$
by integer square roots. Integrating $t$ exactly and summing both
signs, six sectors and ten choices of pair gives, including $1/4$,
\[
 V(K)-V(J)>0.000404382249+0.000070352950 .
\]
All sets counted have disjoint interiors up to antipodal pairing.
The estimates are applied separately, without identifying the
support functions on different patches. Adding the inner volume gives
$V(K)>0.2173094198>0.21730$, proving Theorem~\ref{thm:fixed-simplex}.

\section{Related methods and their scope}\label{app:background}

\paragraph{Diameter graphs and the choice of arcs.}
The arcs in Section~\ref{sec:arcs} are part of the prescribed data.
In three dimensions the analogous choice of edges can be studied
through Reuleaux polytopes \cite{sallee} and Meissner polyhedra
\cite{montejano-roldan}. The density theorem of Hynd \cite{hynd-density}
explains why the latter form a useful approximation class.
Bogosel studies volumes, dangling points and extremal diameter graphs
in this setting \cite{bogosel-volume,bogosel-dangling,bogosel-graphs}.
For the graphs of Reuleaux polyhedra and their enumeration see
\cite{reuleaux-graphs,reuleaux-code}, with graph terminology as in
\cite{diestel}. The conflicts in Section~\ref{sec:choice} concern
pairs of points at distance greater than one. They can occur in
continuous families, so an enumeration of finite diameter graphs
would require an additional approximation argument.

\paragraph{Choosing a search space.}
Oudet \cite{oudet} and Antunes and Bogosel \cite{antunes-bogosel}
study shape optimization using width or support constraints.
A candidate obtained by varying finitely many parameters still needs
a global convexity check. For piecewise-linear hypersurfaces there are
local tests \cite{rybnikov}. The curved pieces of
Appendix~\ref{app:upper-search} require control of the support
function where the formulas meet. Likewise, breaking symmetry in a
space of smooth bodies \cite{belegradek} does not by itself determine
the sign of a volume change at fixed width.

\paragraph{The chamber and the harmonic expansion.}
Away from repeated coordinates, sorting identifies a single
$S_5$-orbit with a point of the chamber. Each such orbit splits
into two $A_5$-orbits. For quotient spaces and smooth actions see
\cite{lee-topological,lee-smooth}. On the sphere in $H_4$ the first
two elementary symmetric polynomials are fixed. The remaining three
give the coefficients $a,b,c$ of
\[
 q(t)=t^5-\tfrac12t^3-at^2+bt-c.
\]
On the region where all roots are real, sorting them recovers the point. This gives a
semialgebraic description \cite{basu} in which one can consider
polynomial moment bounds \cite{lasserre}. Degree principles for
symmetric polynomials \cite{riener,timofte} may simplify individual
polynomial tests. The coefficients alone cannot distinguish the two
orientations in the comparison of $A_5$ with $S_5$.

For the cubic component, Fox \cite{fox-cubic} treats the additional
condition that the squared Hessian norm of a harmonic cubic is
proportional to the squared Euclidean norm. The joint estimate in
Appendix~\ref{app:simplex-small} also involves degrees five and seven.
An alternative description of products of spherical harmonics on
$S^3$ uses matrix elements of $SU(2)$ \cite{lachieze-caillerie} and
angular momentum coupling coefficients \cite{maximon}. A finite
product expansion by itself gives no estimate for the omitted degrees.

\paragraph{Two meanings of contact.}
The contacts in Section~\ref{app:improved-lower} are points where
the enclosing ball meets the body. In the Aleksandrov--Bakelman--Pucci
estimate \cite{caffarelli-cabre,ut-abp}, the contact set is defined by
a supporting envelope of a function. Applying that estimate here
would require an elliptic inequality relating the envelope to the
width constraint and the volume functional.

\phantomsection
\addcontentsline{toc}{section}{References}
\begingroup\small\linespread{0.975}\selectfont\raggedright

\endgroup
\end{document}